\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,margin=25mm,includeheadfoot]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{linktoc=all,pdftitle={Prime-Power Specht Cohomology and Multiplicity-Free Bieberbach Realizations of Symmetric Groups},pdfauthor={Skander Jeddi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Sym}{\mathfrak S}
\newcommand{\Sp}{\mathsf S}
\newcommand{\Perm}{\mathsf M}
\newcommand{\res}{\operatorname{res}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\one}{\mathbf 1}
\newcommand{\cyc}[1]{\mathbb Z/{#1}\mathbb Z}
\newcommand{\pcomp}[1]{[#1]_p}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\lenp}{len_p}
\numberwithin{equation}{section}
\title[Specht cohomology and symmetric Bieberbach holonomy]{Prime-Power Specht Cohomology and Multiplicity-Free Bieberbach Realizations of Symmetric Groups}
\author{Skander Jeddi}
\date{January 2, 2027 (Version 3)}
\begin{document}
\begin{abstract}
We give two constructions of Bieberbach groups with faithful
symmetric-group holonomy, finite outer automorphism group and first
Betti number one. The stronger construction uses a direct sum
of distinct integral Specht lattices and a single class detecting
every prime-order subgroup. This establishes the sufficient
selection condition posed in Weber's 2011 Conjecture 5.2.3.
The specified dimensions are \(O(3^n/n^{3/2})\), with limsup
exponential base three for our selection, not for minimal realizations.

The arithmetic inputs include primitive stacked James transfers,
exact prime-power groups for Weber's Conjecture 3.2.19, point-stabilizer
restriction, odd-prime speciality, and explicit dyadic detection
through integral edge, exterior and matching lattices. We determine
second integral cohomology for all hooks, two-row partitions and
three-row partitions with singleton last row, including actual
dyadic splitting. We also give a deterministic polynomial-bit
algorithm for every fixed cohomological degree and arbitrary
partitions, using strict marked-subset cochains and monic cancellation
of the characteristic-free permutation resolution. For dual Spechts
we obtain uniform annihilators, the exact first odd-primary degree
allowed by a tail bound, and a full next-degree classification on
the maximal tail, including an explicit triadic transgression.
All these statements distinguish ordinary and dual Specht
coefficients and actual integral torsion from field dimensions.
Established branching, stability, resolution and field-cohomology
theorems are cited as inputs. Historical statements are identified
precisely without asserting their present open status or priority;
the general finite-group holonomy conjecture remains outside scope.
Version 3 also studies actual integral extensions between
two ordinary Specht lattices: exact all-prime standard
self-extensions, hook computations and logarithmic
annihilators in bounded Durfee rank, and a sharp
eventual logarithmic exponent for all shapes at fixed
block weight, with an effective finite cutoff.
Character traces give lower bounds in arbitrarily high degrees.
The unrestricted all-degree logarithmic bound is not asserted.\end{abstract}
\maketitle
\enlargethispage{2\baselineskip}
\begingroup\small\tableofcontents\endgroup
\clearpage

\section{Introduction and main results}

A Bieberbach group is a torsion-free discrete cocompact group of Euclidean
isometries. Its translation lattice is a free finite-rank abelian group
\(L\), and its finite holonomy group \(G\) acts faithfully on \(L\).
Szczepański asked whether every finite group admits such a realization
with rationally multiplicity-free holonomy \cite{SzczHol,SzczProblems}.
The question is stronger than the classical existence of a
Bieberbach realization for every finite group. For symmetric groups,
the realifications of ordinary rational Specht irreducibles remain
irreducible. The finite-outer-automorphism criterion
\cite{HissSzcz,SzczOut} therefore makes rational multiplicity-freeness
particularly pertinent: it implies finiteness of the \emph{outer}
automorphism group, not of the entire affine symmetry group.

Weber \cite{Weber09,WeberThesis} developed a route to this question using
the second cohomology of integral Specht lattices. In the 2011 dissertation,
Section 3.4 relates the survival of a class on cyclic subgroups of prime
order to its propagation along a specified path in the principal block
of a symmetric group. Several statements of exact prime-power cohomology
and of restriction or speciality were posed there as conjectures.
We use Weber's proved branching and propagation diagrams as prior results,
and prove the relevant missing statements. We do not claim that all
problems mentioned in those sources remain open today, or assert priority
on the basis of their historical formulation.

Write \(C_d=\cyc{d}\), with \(C_1=0\), and write
\(\pcomp{d}\) for the highest power of \(p\) dividing \(d>0\).
For a partition \(\lambda\), let \(\Sp^\lambda_{\Z}\) denote its integral
Specht lattice. A subscript \(p\) on a finite abelian cohomology group
denotes its primary component; the coefficient ring \(\Zp\) denotes the
\(p\)-adic integers. These descriptions agree for positive-degree
cohomology of a finite group with a lattice coefficient, by flat base
change and finiteness (see also \cite[Corollary 2.2.3]{WeberThesis}).

Version 3 preserves the preceding statements and proofs from
Version 2 \cite{JeddiV2}. Section~\ref{sec:ext} develops
a separate extension theory for pairs of ordinary Specht
lattices, emphasizing actual primary torsion rather than
modular dimensions or associated graded groups.
Its main results are Theorems~\ref{thm:extstandard},
\ref{thm:extshape}, \ref{thm:extdurfee} and \ref{thm:exttail}.
We use the classical defect and Scopes machinery, ordinary
and super extremal projectors, integral permutation splits
and the Venkov--Evens finite-generation argument.
No claim of novelty or priority for the classical inputs is made.
The high-degree universal logarithmic annihilator leaves open
the possibility of larger low-degree exponents.

The principal statements are collected here; detailed versions and
proofs follow in the indicated sections.

\begin{theorem}[Symmetric Bieberbach realizations]\label{thm:main}
For every \(n\geq 1\) there is a Bieberbach group \(\Gamma_n\) with
holonomy \(\Sym_n\), rationally multiplicity-free holonomy representation,
finite \(\Out(\Gamma_n)\), and first Betti number one. For \(n\geq3\), the
translation lattice can be chosen to be the unsigned two-subset
permutation lattice together with at most two distinct path Specht
lattices per odd prime at most \(n\), after removing duplicates.
The dimension \(D_n\) of the stated construction satisfies
\[
 D_n=O(3^n/n^{3/2}),\qquad
 \limsup_{n\to\infty}D_n^{1/n}=3 .
\]
The latter equality is for the explicit selection rule of
Section~\ref{sec:dimension}, and makes no optimal-dimension claim.
\end{theorem}

\begin{theorem}[The prime-power pair]\label{thm:primepairintro}
Let \(p\) be an odd prime, \(N>0\), \(p^2\mid N\), and \(m=N+p-2\).
Then
\[
\begin{split}
 H^2(\Sym_m,\Sp^{(N-2,p-2,1^2)}_{\Z})_p&\cong C_p,\\
 H^2(\Sym_m,\Sp^{(N-2,p-1,1)}_{\Z})_p&\cong C_{\pcomp{N/p}}.
\end{split}
\]
Both corresponding \(H^1\) groups over \(\Fp\) are one-dimensional.
\end{theorem}
These are the statements of Weber's 2011 Conjecture 3.2.19.
The first field-level nonvanishing is supplied by the Donkin--Geranios
classification \cite{DG}; our scalar argument determines the exact
exponent at every prime-power precision. For the second shape we obtain
an exact integral harmonic image and lift all admissible scalars.

\begin{theorem}[Point-stabilizer restriction]\label{thm:restrictintro}
Let \(p\) be odd and \(\lambda\vdash m\) have at least four positive rows.
If \(\lambda\) is not \(p\)-James, restriction
\[
 H^2(\Sym_m,\Sp^\lambda_\Z)_p
 \longrightarrow
 H^2(\Sym_{m-1},\Sp^\lambda_\Z\!\downarrow_{\Sym_{m-1}})_p
\]
is injective.
\end{theorem}
Here not \(p\)-James means that at least one adjacent positive transfer
has a trivial-vector scalar prime to \(p\); the exact definition is given
in Section~\ref{sec:scalar}. The target is the full restricted module,
not an arbitrarily chosen predecessor Specht lattice. This proves the
critical injectivity statement of Weber's Conjecture 3.4.3 in its stated
path range.

\begin{theorem}[Simultaneous speciality]\label{thm:specialintro}
Let \(p\) be odd, \(p\mid N>0\), \(m=N+p-2\), and
\(\lambda=(N-2,p-2,1^2)\). The \(p\)-primary second cohomology is \(C_p\),
and restriction is injective on this factor to every order-\(p\)
cyclic subgroup of \(\Sym_m\).
\end{theorem}
In particular the statement of Weber's Conjecture 3.4.5, for \(p^2\mid N\)
and a product of \(N/p\) disjoint \(p\)-cycles, holds. Our assertion covers
all cycle counts for this shape simultaneously.

A further integral calculation, useful for the arithmetic scope of the
paper and in its own right, gives the following.

\begin{theorem}[Hook and three-row cohomology]\label{thm:hookintro}
All groups \(H^2(\Sym_n,\Sp^{(n-k,1^k)}_\Z)\), \(0\leq k<n\),
are cyclic, with orders specified in Theorem~\ref{thm:hooks}.
For \(n\geq5\),
\[
 H^2(\Sym_n,\Sp^{(n-3,2,1)}_\Z)\cong
 \begin{cases}
 C_{n-1}, &3\nmid n-1,\\
 C_{(n-1)/3},&3\mid n-1.
 \end{cases}
\]
\end{theorem}
The two-singleton hook case was conjectured by Weber in 2009 and proved
by Weber himself in 2011 \cite[Lemma 2.5.11]{WeberThesis}; the exterior
argument below is an alternative proof. The final formula is the
statement of the 2009 Conjecture 6.6; our proof removes the specific
remaining prime-\(2\) hypothesis of Weber's 2011 Lemma 5.1.2(c), in
conjunction with the \(p=3\) case of Theorem~\ref{thm:primepairintro}.

The original permutation-lattice realization in
Theorem~\ref{thm:main} is retained with its complete proof.
Section~\ref{sec:pure} proves the stronger integral Specht-only
realization (Theorem~\ref{thm:pure}), the dyadic speciality
statements and the associated dimension estimate.
Section~\ref{sec:harmonic} gives exact all-prime second cohomology
for two rows and for three rows with singleton last row.
Section~\ref{sec:fixeddegree} proves the fixed-degree computation
theorem without a row bound. Sections~\ref{sec:dual}
and~\ref{sec:next} establish the uniform dual-Specht arithmetic,
the first odd onset and the maximal-tail next-degree formula.
The quotient field cohomology appearing in the last formula is
explicitly identified, and the proof treats the spectral
transgression and integral extension rather than comparing ranks.
The reproducibility section and companion manifest distinguish
all these groups, dependencies and independent finite controls.

\section{Primitive stacked transfers and invariant lifts}\label{sec:scalar}

For a composition \(\lambda=(\lambda_1,\ldots,\lambda_\ell)\) of \(m\),
a tabloid is an ordered disjoint tuple of row sets of the prescribed
sizes with union \([m]\). Denote its permutation lattice by
\(\Perm^\lambda\); the Specht sublattice for a partition is
\(\Sp^\lambda\). If \(R\) is a coefficient ring, omit the subscript
\(\Z\) and append \(R\) by tensor product. For \(1\leq i<\ell\) and
\(1\leq r\leq\lambda_{i+1}\), let \(T_{i,r}\) move \(r\) entries from
row \(i+1\) into row \(i\), summing over all subsets of that size.
The target composition is \(\lambda+r(e_i-e_{i+1})\); a row of size
zero may be retained. The transfer of the constant coefficient
vector is the constant with scalar
\[
 c_{i,r}=\binom{\lambda_i+r}{r}.
\]
The term \emph{scalar data} means the list of constants in all target
modules obtained from one common source vector, not individually
attainable values with unrelated preimages. We call \(\lambda\)
\(p\)-James when \(p\mid c_{i,r}\) for every \(i,r\). This agrees with
the James pair condition
\(\lambda_{i+1}<p^{v_p(\lambda_i+1)}\) for each adjacent pair
\cite{James,DG}.

Let \(\Psi\) stack all these adjacent positive transfers into a
direct sum \(B\) of target permutation lattices and let \(A=\im\Psi\).
For a partition \(\lambda\) with at least two rows put
\[
 G_\lambda=\gcd_{i,r} c_{i,r}>0.
\]

\begin{lemma}[Primitive scalar model]\label{lem:scalar}
The sequence
\[
 0\longrightarrow\Sp^\lambda_\Z\longrightarrow
 \Perm^\lambda_\Z\xrightarrow{\Psi} A\longrightarrow0
\]
is exact, \(A\) is primitive in \(B\), and reduction over every
commutative ring preserves the stated kernel and realizes the actual
stacked-transfer image. Moreover
\[
 H^1(\Sym_m,\Sp^\lambda_\Z)\cong C_{G_\lambda}.
\]
For \(R=\Z/p^e\Z\), \(p\) odd, \(H^1(\Sym_m,\Sp^\lambda_R)\) identifies
with realizable scalar data modulo the \(R\)-line generated by
\((c_{i,r})\). If \(p\nmid G_\lambda\), the coefficient Bockstein
identifies this quotient with \(H^2(\Sym_m,\Sp^\lambda_\Z)[p^e]\).
\end{lemma}

\begin{proof}
James's kernel intersection theorem for the adjacent transfers
\cite[Corollary 17.18]{James} (see also \cite[Theorem 2.1]{Hemmer})
identifies the kernel of the stack with the Specht module over every
field. The standard polytabloid basis has the same size in all fields,
so the ranks of the integral matrix over \(\Q\) and every prime field
are equal. Consequently every nonzero Smith factor is \(1\).
The integral kernel is exactly the integral Specht lattice:
the standard polytabloid basis is primitive (its coefficient matrix
on the standard tabloids is unitriangular under lexicographic
row-reading order), and it spans the rational kernel. These facts
prove exactness and base-change assertions without an assumption about
any individual transfer's Smith factors.

For a permutation lattice, Shapiro identifies the first integral
cohomology with a sum of homomorphisms from finite stabilizers to
\(\Z\), hence it vanishes. The invariants of \(\Perm^\lambda_\Z\)
are the constant coefficient line. Over \(\Q\), invariants are an
exact functor by averaging, so the invariant part of \(A_\Q\)
is precisely the line spanned by the scalar vector \(c=(c_{i,r})\).
The primitive embedding \(A\subset B\) then gives
\(A^{\Sym_m}=\Z(c/G_\lambda)\), where the invariant target
coordinates are the constant vectors in the individual components.
The integral invariants sequence gives the displayed cyclic group.

Over \(R\), the Young stabilizers of the source permutation module
are products of symmetric groups. Their abelianizations are elementary
\(2\)-groups, so their homomorphisms to \(R\) vanish for odd \(p\).
Shapiro again gives \(H^1(\Sym_m,\Perm^\lambda_R)=0\).
The invariants sequence now identifies the first cohomology with the
stated scalar quotient. Finally the coefficient sequence for
multiplication by \(p^e\) on the Specht lattice gives
\[
 0\to H^1(\Sym_m,\Sp^\lambda_\Z)/p^e
 \to H^1(\Sym_m,\Sp^\lambda_R)
 \xrightarrow{\beta} H^2(\Sym_m,\Sp^\lambda_\Z)[p^e]\to0.
\]
If \(p\nmid G_\lambda\), the first term is zero.
\end{proof}

The field-level scalar quotient is the familiar Hemmer extension
criterion \cite{Hemmer}; see also Jolliffe's combinatorial approach
\cite{Jolliffe}. The primitive embedding is what allows us
to use the same common-vector data at all prime-power precisions.
The integral \(H^1\) support and cyclicity are also classical
(see \cite{WeberThesis}). Lemma~\ref{lem:scalar} includes the exact
gcd and makes its base-change role explicit.

We next isolate the restriction obstruction needed below.
Write \(G=\Sym_m\), \(S=\Sp^\lambda_\Z\), \(M=\Perm^\lambda_\Z\).
Let \(a\in(A/pA)^G\) be realizable invariant scalar data, and let
\(\delta_G(a)\in H^1(G,S/pS)\) be its connecting class. Let
\(\beta_G\) be the coefficient Bockstein.

\begin{lemma}[Invariant-lift criterion]\label{lem:lift}
For any subgroup \(H\leq G\),
the restriction of \(\beta_G\delta_G(a)\) to \(H\) vanishes if and
only if \(a\) has an integral \(H\)-invariant lift in \(A\).
\end{lemma}

\begin{proof}
If an invariant lift exists, naturality of the integral and reduced
connecting maps gives a lift of \(\delta_H(a)\) to \(H^1(H,S)\);
the Bockstein vanishes. Conversely a zero Bockstein means exactly
that \(\delta_H(a)\) is the reduction of an integral first
cohomology class. Since \(M\) remains a permutation lattice on
restriction to \(H\), Shapiro gives \(H^1(H,M)=0\). The integral
connecting map \(A^H\to H^1(H,S)\) is therefore surjective.
Choose \(b\in A^H\) whose connecting image reduces to \(\delta_H(a)\).
Exactness over \(\Fp\) gives \(a-\bar b=\Psi(v)\) for some
\(v\in(M/pM)^H\). Invariant vectors of a permutation module over
\(\Fp\) have coefficients constant along \(H\)-orbits, so every such
vector lifts to an integral invariant vector \(v_0\in M^H\).
Then \(b+\Psi(v_0)\) is the desired integral lift.
No division by the subgroup index is used. Primitiveness of \(A\)
in \(B\) ensures that its reduction has the specified literal
target coordinates.
\end{proof}

\section{Exact prime-power scalar obstructions}\label{sec:powers}

We now prove Theorem~\ref{thm:primepairintro}. Both shapes have first
single-deletion trivial scalar \(N-1\), a unit at \(p\), so
Lemma~\ref{lem:scalar} applies at every \(p^e\).
Write \(R=\Z/p^e\Z\), and normalize any scalar data by subtracting
the unique constant vector multiple making that first scalar zero.

\subsection{Two singleton rows}

Let \(b=p-2\). Write \(f(B,c,d)\) for the source coefficients of
\((N-2,b,1,1)\): the second row is \(B\), the following singleton
rows contain the distinct labels \(c,d\notin B\), and the large
row is the complement. Write \(x_r\) for moving \(r\) entries of
\(B\) into the large row, \(y\) for merging the first singleton
into \(B\), and \(z\) for the last singleton-singleton merge.
We have normalized \(x_1=0\). The same-direction divided-power
identity \(T^{(r-1)}T^{(1)}=rT^{(r)}\) gives \(x_r=0\) for all
\(1\leq r\leq b<p\). The first deletion and the last merge
act on disjoint rows and commute. Performing them in the reverse
order multiplies the constant \(z\) by \(N-1\), so \(z=0\).
In particular \(f(B,c,d)+f(B,d,c)=0\).

For every \(p\)-element set \(X\) the middle equations are
\[
 \sum_{c\in X\setminus\{d\}} f(X\setminus\{c,d\},c,d)=y
 \qquad(d\in X).
\]
Summing over \(d\) and pairing reversed ordered pairs yields
\begin{equation}\label{eq:py}
 p y=0\quad\text{in }R.
\end{equation}
The normalized cohomology class has the single remaining scalar
coordinate \(y\). Thus every \(H^2[p^e]\) embeds into \(R[p]\), an
order-\(p\) group. This proves an exponent bound at every precision.

Existence at characteristic \(p\) follows from the existing
classification of Donkin and Geranios \cite[Theorem 12.30(iv),
Theorem 0.1 and Proposition 0.2(ii)]{DG}. We record the precise
specialization to avoid a dependence on a classification of
integral cohomology that is not present in that work. In their
notation \(v_i=v_p(\lambda_i+1)\), \(l_i=\lenp(\lambda_i)\); the
first non-James pair is \(r=1\), with \(v_1=v_2=l_2=0\).
The four conditions of the quadruple case become
\[
\begin{array}{ll}
 \lambda_1=(p-1)-1+p(N/p-1)=N-2,&
 \lambda_2=(1-1)-1+(p-1)=p-2,\\
 \lambda_3=1-1+1=1,&
 \lambda_4=0+1=1 .
\end{array}
\]
The primed coefficients \(N/p-1,p-1\) are nonnegative, the relevant
units digit \(p-2\) of the second row is nonzero, the last remainder
is \(0<1\), and the trailing one-row partition is James vacuously.
Thus the classification gives one-dimensional \(H^1\) over an
algebraic closure of \(\Fp\). Finite-group cochain complexes commute
with flat scalar extension, so the dimension is one over \(\Fp\)
itself. We use this \emph{field-level} nonvanishing as a prior theorem.
By Lemma~\ref{lem:scalar} actual common normalized data with \(y=1\)
therefore exist over \(\Fp\). Choose any integral representative of
their common coefficient vector and multiply by \(p^{e-1}\).
This realizes \(y=p^{e-1}\) and all the zero scalars over \(R\),
hence every element of \(R[p]\). Together with \eqref{eq:py} this
proves \(H^2_p\cong C_p\).

In fact this argument requires only \(p\mid N>0\), not \(p^2\mid N\):
the shape is still a partition, \(N-1\) a unit, and the quadruple
specialization remains valid. We use this stronger input in the
speciality proof below.

\subsection{A singleton and a harmonic forget-color map}

We first give the integral image statement needed for the higher
exponent. For a finite label set of size \(M\) let \(V_t\) denote
the free coefficient module on its \(t\)-subsets. Write
\(D_{t,j}:V_t\to V_j\) for direct deletion (summing all
\(t\)-subsets containing each \(j\)-subset), and
\[
 H_t=\bigcap_{0\leq j<t}\ker D_{t,j},\qquad
 K_{<b}(t)=\bigcap_{0\leq j<b}\ker D_{t,j}.
\]
When \(M\geq2t\), the classical standard-subset Bier basis
\cite{Bier,Ducey} is the set of upward extensions
\(I_{s,t}e_C\) for standard \(s\)-subsets
\(C=\{c_1<\cdots<c_s\}\) with \(c_i\geq2i\), \(s\leq t\).
It is an integral unimodular basis. In its dual coordinates
the joint kernel \(K_{<b}(t)\) is exactly the submodule with
all coordinates of grades \(s<b\) zero: pairing \(D_{t,j}v\)
with the standard upward-extension basis in degree \(j\) gives
\(\binom{t-s}{j-s}\) times the dual coordinate of \(v\) at \(C\).
Necessity uses \(j=s\) and coefficient \(1\); sufficiency uses
\(s\leq j<b\). This proves joint-kernel base change over every
commutative ring, including \(H_t\) by taking \(b=t\).

A signed pair cube of degree \(b\) is the product of \(b\)
disjoint pair differences \((u_i-v_i)\): it is the signed sum of
the subsets obtained by selecting exactly one endpoint from each
pair. The fully harmonic lattice \(H_b\) in the stable range
is generated integrally by such cubes. This is the ordinary
two-row kernel intersection and standard polytabloid basis:
the two-box columns of the two-row tableau give the disjoint
pairs \cite{James}. A \(b\)-cube with fixed singleton completion
is the same signed sum on \((b+1)\)-subsets after adjoining one
fixed outside label.

\begin{proposition}[Exact forget-singleton image]\label{prop:forget}
Let \(m\geq2(b+1)\). Over every commutative ring, the map
\[
 F:\bigoplus_{c\in[m]}H_b([m]\setminus\{c\})
 \longrightarrow V_{b+1}([m]),\qquad
 (Ff)(X)=\sum_{c\in X} f_c(X\setminus\{c\})
\]
has image exactly \(K_{<b}(b+1)\).
\end{proposition}

\begin{proof}
First work over \(\Z\). In each summand the harmonic lattice is
generated by \(b\)-pair cubes avoiding \(c\), by the stable range.
Their images are exactly the \(b\)-pair cubes with a fixed singleton
completion \(c\). Each such cube has all lower marginals of orders
\(j<b\) zero: at least one pair is not represented in a fixed target,
so its two choices cancel.

Conversely, let \(v\in K_{<b}(b+1)\). Its deletion
\(h=D_{b+1,b}v\) is fully harmonic at degree \(b\), since
\[
 D_{b,j}D_{b+1,b}
 =\binom{b+1-j}{b-j} D_{b+1,j}.
\]
Expand \(h\) as an integral sum of \(b\)-pair cubes. Lift each by
adjoining a singleton outside its pair supports, possible by the
size hypothesis. Its deletion to grade \(b\) returns the cube:
a nonzero term must choose one endpoint of every pair, leaving
no selected completion slot. Subtract these lifts. The remainder
is fully harmonic of degree \(b+1\). Expand it in disjoint
\((b+1)\)-pair cubes; expanding the choices of the last pair
expresses each as a difference of two \(b\)-pair cubes with singleton
completions. This proves the integral image equality. The joint
kernels in source and target have exact base change by the dual
Bier-coordinate argument, so tensoring the surjective map onto
the target kernel preserves the image over any ring. There is no
implicit primality or purity assumption on an individual deletion.
\end{proof}

For \(\mu=(N-2,p-1,1)\) put \(b=p-1\).
As before \(x_1=0\) implies \(x_r=0\) for every \(r\leq b\).
For each fixed singleton \(c\), this says exactly that its coefficient
function \(B\mapsto f(B,c)\) on the other \(m-1\) labels is fully
harmonic at degree \(b\) over \(R\).
The remaining scalar \(y\), merging the singleton into \(B\),
must be the constant image \(y\one\) under \(F\).
The stable inequalities \(m\geq2p\), \(m-1\geq2b\) follow from
\(N\geq p^2\). Proposition~\ref{prop:forget} therefore proves
necessity \emph{and sufficiency} of
\[
 \binom{m-j}{b+1-j}y=0\quad(0\leq j<b)
\]
for a single common source coefficient vector; the other transfers
are zero on that source by construction.
Put \(t=p-j\), so \(2\leq t\leq p\) and \(m-j=N+t-2\).
The numerator of \(\binom{N+t-2}{t}\) has the consecutive
factors \(N-1,N,\ldots,N+t-2\); the only multiple of \(p\)
is \(N\). The denominator \(t!\) has valuation \(0\) when
\(t<p\) and \(1\) when \(t=p\). Therefore the joint scalar
condition is precisely \(p^{v_p(N)-1}y=0\), and every such
scalar is attained by Proposition~\ref{prop:forget}.
The normalized scalar quotient over \(R\) is
\(R[p^{v_p(N)-1}]\). Lemma~\ref{lem:scalar} gives the exact
primary group \(C_{\pcomp{N/p}}\).
Because \(v_p(N)\geq2\), the field quotient is one-dimensional.

This finishes Theorem~\ref{thm:primepairintro}. Its two cyclic
prime-power orders cannot be inferred merely from the known
field dimensions. For the second shape, the exact image proof
gives direct constructive lifts: expand the \(b\)-shadow into
standard polytabloids, lift each cube with a fixed completion,
then expand the residual top harmonic layer. The same proof
applies to \((A,b,1)\), \(1\leq b<p\), \(A+1\) a \(p\)-unit and
\(A+b+1\geq2(b+1)\), with normalized scalar quotient the common
annihilator of the corresponding binomial coefficients. We do
not use a general colored-inclusion purity assumption.

\section{Restriction and simultaneous speciality}\label{sec:res}

\subsection{The point-stabilizer theorem}

We prove Theorem~\ref{thm:restrictintro}, and in fact record the
following extension of its range. A pointwise stabilizer of \(t\)
specified labels also detects all odd-primary second cohomology if
\[
 0\leq t\leq m-\lambda_1-\lambda_2-\lambda_3
\]
under the same hypotheses. The point-stabilizer case is the one
needed later.

If a nonzero kernel of the claimed map on a primary group existed,
it would contain a nonzero order-\(p\) element, since the groups
are finite. Choose its scalar class \(a\) over \(\Fp\)
using Lemma~\ref{lem:scalar}.
Select an adjacent transfer coordinate \(u\) with \(p\)-unit trivial
scalar \(c_u\); subtract a constant coefficient vector multiple
to normalize \(a_u=0\). Some other coordinate \(a_v\ne0\) remains.
If their row supports were disjoint, the two transfers would
commute, and applying them to a common coefficient vector would give
\[
 c_u a_v=c_v a_u.
\]
Indeed the other pair's trivial scalar is unchanged when a disjoint
transfer is performed. This contradicts that \(c_u\) is a unit.
Thus their adjacent supports overlap, and their union occupies at
most three rows.

Let \(H\) fix one label \(q\). If its restriction of the Bockstein
class were zero, Lemma~\ref{lem:lift} would produce \(b\in A^H\)
lifting \(a\). Choose any \(f\in M\) with \(\Psi f=b\); we make
no invariance assertion about \(f\). Select a positive row \(k\)
outside the two supports, and restrict to the fiber of tabloids
with the fixed label \(q\) in row \(k\). Deleting \(q\)
identifies this fiber with the tabloid module of a composition
on the remaining \(m-1\) labels, allowing an empty row if
\(\lambda_k=1\). Both transfers preserve this fixed row assignment.
Consequently their outputs in the corresponding target fibers
are obtained solely from that source fiber. They are constant
integral vectors, of values \(B_u,B_v\), since \(b\) is invariant
and \(H\) acts transitively on each fiber.
They satisfy \(B_u\equiv0\), \(B_v\not\equiv0\bmod p\).

The two trivial scalar coefficients remain \(c_u,c_v\), because
their involved rows have not changed. Average the chosen source
fiber over \(H\), over \emph{the rational numbers}. Its average
is a rational constant vector of coefficient \(q_0\).
The invariant target values are unchanged by this averaging, so
\(B_u=c_u q_0\) and \(B_v=c_v q_0\). The exact integral equality
\[
 c_u B_v=c_v B_u
\]
reduces to a contradiction mod \(p\).
Notice that rational averaging was used to relate two already
integral target scalars, not to divide in a modular ring.
This proves injection on all order-\(p\) elements, hence on the
full primary group.

For the additional pointwise-stabilizer range, the two offending
supports have total row capacity at most
\(\lambda_1+\lambda_2+\lambda_3\). Assign all \(t\) fixed labels
among rows outside that union. The fiber with this fixed assignment
is again a transitive permutation module on the remaining labels;
both transfers preserve it, and the same rational comparison
gives the contradiction. The proof does not cover arbitrary
\(p\)-James partitions or \(p=2\), for which the scalar model of
Lemma~\ref{lem:scalar} can have additional first cohomology
of the permutation module.

\subsection{All order-\texorpdfstring{\(p\)}{p} subgroups for the four-row shape}

For Theorem~\ref{thm:specialintro}, let \(p\mid N\) and
\(\lambda=(N-2,p-2,1^2)\). The proof of the first shape in
Section~\ref{sec:powers} gives the cyclic primary group \(C_p\)
and common invariant data \(a\) with all first-row transfers
zero, middle scalar \(1\), last scalar \(0\).
The Bockstein class \(\alpha=\beta_G\delta_G(a)\) generates the
primary group. Let \(C=\langle g\rangle\leq G\) be any subgroup
of order \(p\). If its restriction vanished,
Lemma~\ref{lem:lift} would give an invariant integral
\(b\in A^C\) lifting \(a\). Write \(b=\Psi f\) for an integral
source, not necessarily invariant.

Choose the support \(X\) of \emph{one} \(p\)-cycle of \(g\).
For a middle transfer coordinate indexed by \(d\in X\) and a
last-merge coordinate indexed by an unordered pair \(\{c,d\}\subset X\),
the actual target values are
\[
\begin{split}
 Y_d&=\sum_{c\in X\setminus\{d\}}
 f(X\setminus\{c,d\},c,d),\\
 Z_{\{c,d\}}&= f(X\setminus\{c,d\},c,d)+
              f(X\setminus\{c,d\},d,c).
\end{split}
\]
All outside labels lie in the large row. The listed terms are
exactly the preimages of each target. For every integral \(f\)
there is the identity
\[
 \sum_{d\in X}Y_d=\sum_{\substack{\{c,d\}\subset X\\ c\ne d}}
                       Z_{\{c,d\}},
\]
because each ordered pair appears once on either side.
Invariance of \(b\) makes \(Y_d\) a common integer \(Y\) on the
\(p\)-cycle; the unordered-pair values are constant on each
\(C\)-orbit. Each such pair orbit has size \(p\), since
\(p>2\) is prime and no two-point subset is invariant under a
transitive \(p\)-cycle. The exact integer equality is consequently
\[
 pY=p\sum_{\mathcal O} Z_{\mathcal O},\qquad
 Y=\sum_{\mathcal O} Z_{\mathcal O}.
\]
Yet reduction of \(b\) to \(a\) gives \(Y\equiv1\bmod p\) and
\(Z_{\mathcal O}\equiv0\bmod p\) for all orbits, a contradiction.
This proves \(\res_C\alpha\ne0\).
Because its domain is \(C_p\), restriction is injective on the
primary factor and all nonzero elements are detected.

This argument does not require the whole permutation to be
fixed-point-free on the source labels, or the source tabloid
action to be free. It only uses the one chosen cycle and the
invariant-lift lemma for the literal permutation source.
The term \((p,\iota)\)-\emph{special} means nonzero restriction
to a cyclic subgroup generated by a product of \(\iota\) disjoint
\(p\)-cycles, as in \cite[Definition 2.1.20]{WeberThesis}.
Taking \(p^2\mid N\) and \(\iota=N/p\) establishes Weber's
Conjecture 3.4.5 in its stated range; our simultaneous result
covers all admissible counts for this shape.

\section{Integral hook cohomology and a branching map}\label{sec:hooks}

Write \(S_j=\Sp^{(n-j,1^j)}_\Z\) and let \(V=\Z^n\) be the
natural permutation lattice, \(\epsilon:V\to\Z\) its augmentation,
\(W=\ker\epsilon\). Use \(M_j=\bigwedge^jV\).
The standard integral hook realization is \(S_j=\bigwedge^jW\):
expand each wedge
\((e_{a_1}-e_1)\wedge\cdots\wedge(e_{a_j}-e_1)\),
\(2\leq a_1<\cdots<a_j\leq n\), as antisymmetrized ordered
singleton-row tabloids. Its terms are the column polytabloid
with first column \(\{1,a_1,\ldots,a_j\}\), up to a common
orientation. These are precisely a standard basis. Thus
there is no factorial index in this integral identification.
Exterior contraction \(\partial\) by \(\epsilon\) gives
\begin{equation}\label{eq:exteriorseq}
 0\longrightarrow S_j\longrightarrow M_j
 \xrightarrow{\partial} S_{j-1}\longrightarrow0 .
\end{equation}
It is exact and remains exact under base change, since
\(V=W+\Z e_1\) as abelian groups and
\(\partial(e_1\wedge z)=z\) for \(z\in\bigwedge^{j-1}W\).

\begin{theorem}[Integral hook table]\label{thm:hooks}
For \(n=1\), the sole hook is the trivial lattice for the trivial group, so its second cohomology is zero.
For \(n\geq2\), \(0\leq j<n\), all the groups \(H^2(\Sym_n,S_j)\)
are cyclic. Their exact orders are given by the following table.
A factor specified by a condition is omitted if it fails.
Here \(n_{\rm odd}=n/[n]_2\).
\[
\begin{array}{c|c|c}
 j & \text{two-primary factor} & \text{odd-primary part}\\ \hline
 0 & C_2&0\\
 1 & C_2\ \text{if } n\geq4 \text{ even}&0\\
 2,\ n=3&0&C_3\\
 2,\ n\geq5\text{ odd}& C_2&C_n\\
 2,\ n\geq4\text{ even}&C_{[n/2]_2}&C_{n_{\rm odd}}\\
 3 & C_2\ \text{if }n-j\geq3\text{ odd}&C_3\ \text{if }3\nmid n\\
 4 & C_2\ \text{if }n-j\geq3\text{ odd}&C_3\ \text{if }3\mid n\\
 j\geq5 & C_2\ \text{if }n-j\geq3\text{ odd}&0
\end{array}
\]
The complete group is the direct sum of the two columns.
\end{theorem}

\subsection{Odd-primary part by singleton scalar equations}

Let \(R=\Z/m_0\Z\) with \(m_0\) odd. For \(j\geq1\) a hook tabloid
is an ordered \(j\)-tuple \(x\) of distinct labels occupying the
singleton rows. Its coefficient is \(f(x)\).
The first transfer into the large row has scalar \(u\); its equation
at an ordered \((j-1)\)-tuple \(y\) is
\[
  \sum_{a\notin y}f(a,y)=u.
\]
Let \(s_i\) swap consecutive singleton positions \(i,i+1\),
and write \(v_i\) for the corresponding merge scalar:
\(f(s_i x)+f(x)=v_i\). For \(j\geq2\) subtract the constant
\(v_1/2\) so \(v_1=0\). The normalization is unique.
The affine involutions \(z\mapsto v_i-z\) satisfy the relations
for consecutive transpositions if and only if
\[
 3(v_i-v_{i+1})=0,\qquad v_i=v_k\text{ for }|i-k|\geq2 .
\]
The braid relation gives the first equality by comparing
\(2v_i-v_{i+1}-z\) with \(2v_{i+1}-v_i-z\); the commuting relation
gives \(2(v_i-v_k)=0\), equivalent to the second equality.
These conditions also suffice to extend any chosen value on the
increasing ordering of a fixed occupied set to all its orderings.

If \(j\geq5\), the distant-pair equality graph on \(j-1\) vertices
is connected (on the first four, the edges \(1\!-\!3,1\!-\!4,2\!-\!4\)
suffice). Thus all \(v_i=0\), and \(f\) is alternating. Swapping the
two entries of any consecutive positions of \(y\) in the first
equation then gives \(u=-u\), so \(u=0\). The normalized quotient
vanishes.

For \(j=2,3,4\), let \(F\) denote the wedge with coefficient on
each increasing \(j\)-set equal to the chosen value of \(f\) there.
For prescribed alternating target \(g\), the equation
\(\partial F=g\) is soluble precisely when \(\partial g=0\):
the integral contraction identity
\(\partial(e_1\wedge g)+e_1\wedge\partial g=g\)
gives the lift. The affine twists determine what \(g\) must be.

For \(j=2\), \(v_1=0\), so \(g\) is the degree-one vector with
every coefficient \(u\). Its boundary is \(nu\); hence the normalized
scalar quotient is \(R[n]\).

For \(j=3\), put \(t=v_2\), with \(3t=0\).
Swapping the remaining two singleton entries in the first-transfer
equation gives \(2u=(n-2)t\).
For \(b<c\), inserting \(a\) first produces \(F,-F,F-t\), respectively
as \(a<b,\ b<a<c,\ c<a\), with \(F\) on the corresponding ordered set.
Thus \(\partial F=g\) where \(g(b,c)=u+(n-c)t\).
The coefficient of \(\partial g\) at \(b\) is
\[
 (2b-n-1)u+
 \left((b-1)(n-b)-\frac{(n-b)(n-b-1)}2\right)t .
\]
Increasing \(b\) changes this by \(2u+(2n-3b-1)t
=(3n-3b-3)t=0\). Its value at \(b=n\) is \((n-1)u\),
which vanishes precisely when \((n-1)(n-2)t=0\).
This forces \(t=0\) if \(3\mid n\), and is automatic otherwise.
Conversely all these conditions suffice via the wedge lift:
the equation on other orderings of \(y\) follows from the
singleton relation and \(2u=(n-2)t\).
Thus the quotient is \(R[3]\) if \(3\nmid n\) and zero otherwise.

For \(j=4\), \(v_1=v_3=0\), \(v_2=t\), \(3t=0\).
Swapping either adjacent pair in \(y\) gives \(2u=(n-3)t\)
and \(2u=0\), hence \(u=0\), \((n-3)t=0\).
For sorted \(y=(b,c,d)\), insertion of \(a\) into first
position gives \(F,-F,F-t,-F-t\) in the four increasing intervals.
The last correction is \(-t\), from successively crossing positions
\(3,2,1\). Consequently
\(g(b,c,d)=(n-c-1)t\).
At \((b,c)\), \(b<c\), the boundary coefficient is \(t\) times
\[
 (b-1)(n-b-1)-\sum_{a=b+1}^{c-1}(n-a-1)
 +(n-c)(n-c-1).
\]
Its changes upon increasing \(b,c\) in the valid range are
\(2n-3b-3\) and \(-3(n-c-1)\), respectively.
If \(3\mid n\) both vanish after multiplication by \(t\);
the value at \((1,2)\) is \((n-2)(n-3)t=0\).
All valid pairs are connected by such increases and decreases.
If \(3\nmid n\), the equation \((n-3)t=0\) forces \(t=0\).
Thus the wedge lift proves sufficiency and the quotient is \(R[3]\)
if \(3\mid n\), zero otherwise.

For \(j\geq2\), \(G_\lambda\) divides \(2\), so
Lemma~\ref{lem:scalar} identifies these odd residue quotients
with the primary torsion of \(H^2\) at every modulus. This proves
all odd-primary assertions in the table for \(j\geq2\), including
the sign boundary \(n=j+1\). For \(j=1\),
\(0\to W\to V\to\Z\to0\) embeds \(H^2(W)\) in \(H^2(V)=
H^2(\Sym_{n-1},\Z)\) because \(H^1(\Z)=0\).
The latter group has only possible \(2\)-torsion. The trivial
module is similar. This proves the claimed odd factors.

\subsection{Exterior contraction and the prime two}

For \(j\geq2\) there is the signed permutation realization
\[
 M_j=\Ind_{\Sym_j\times\Sym_{n-j}}^{\Sym_n}
     (\Z_{\mathrm{sgn}}\boxtimes\Z).
\]
Shapiro gives \(H^1(\Sym_n,M_j)=C_2\):
an integral crossed homomorphism on this subgroup vanishes on
\(\mathfrak A_j\times\Sym_{n-j}\) (a homomorphism into \(\Z\));
its value on an odd transposition is arbitrary modulo even
integers from coboundaries. The invariant unsigned sum \(w_j\)
of all \(j\)-subsets mod \(2\) maps to this generator by the
coefficient Bockstein, since \(M_j\) has no integral invariants.

The primary part \(H^2(M_j)_2\) is \(C_2\) for \(n-j\geq2\)
and zero otherwise. To prove this, use the rational coefficient
sequence and Shapiro, reducing to crossed homomorphisms into
the \(2\)-primary component of \(\Q/\Z\), with the first
symmetric-group factor acting by sign and the second trivially.
Normalize the value on one odd transposition to zero because
multiplication by \(2\) is onto this divisible group. The
restriction to \(\mathfrak A_j\) vanishes: it is an ordinary
homomorphism into a \(2\)-primary group and the alternating
group is generated by \(3\)-cycles (including the trivial case).
The restriction to \(\Sym_{n-j}\) is an ordinary homomorphism
with values in the two-torsion group, by commutation with the
odd transposition. Conversely every such homomorphism extends
and coboundaries vanish on the second factor.
The generator, when present, is half the complementary
permutation parity. Its mod-\(2\) antecedent \(b_j\) is the
ordinary Shapiro cocycle on \(M_j/2\) given by complementary
parity and zero inside parity; its Bockstein is the stated
generator, as follows by embedding the mod-\(2\) module as
half-integral classes in \(M_j\otimes\Q/\Z\).

Since \(H^0(S_{j-1})=0\) for \(j\geq2\), \(H^1(S_j)\)
embeds in \(H^1(M_j)\).
For \(j\geq3\), \eqref{eq:exteriorseq} and
\[
 \partial(w_j)=(n-j+1)w_{j-1}\pmod2
\]
show that \(H^1(M_j)\to H^1(S_{j-1})\) is onto on the
\(2\)-primary part. Indeed the target injects into \(C_2\);
its two-torsion is the Bockstein of the actual invariant
space of \(S_{j-1}/2\) in the unsigned \(M_{j-1}/2\).
That space is the line of \(w_{j-1}\) exactly when
\(n-j+2\) is even. In that case the displayed boundary is
the nonzero invariant. Thus
\begin{equation}\label{eq:hookker}
 H^2(S_j)_2=\ker\bigl(H^2(M_j)_2\longrightarrow
                         H^2(S_{j-1})_2\bigr),\quad j\geq3,
\end{equation}
where the equality identifies the group via its natural injection.
This already bounds the order by two.

To compute the composite from \(M_j\) to \(M_{j-1}\),
fix a \((j-1)\)-subset \(F\) and a transposition \(g\) of
two complementary labels. The Shapiro coordinate of the
contracted complementary-parity cocycle on \(F\) is evaluated
by its preimages \(F\cup\{a\}\).
There are \(n-j-1\) fixed such subsets with the transposition
in the complement, each contributing \(1/2\) in \(\Q/\Z\).
The two interchanged subsets contribute zero in sum by
\(z(g)+g z(g)=z(g^2)=0\); wedge-orientation signs are immaterial
on these order-two values. This evaluation determines the
complementary-parity line of the target and is nonzero
exactly when \(n-j\) is even. One way to write the induced
cocycle explicitly is to choose transports \(t_E\) taking the
first \(j\) labels to \(E\) in increasing order and the
remaining labels to its complement in order. The coefficient
at \(gE\) is the subgroup cocycle evaluated at
\(t_{gE}^{-1}gt_E\), with the orientation action; this gives
the fixed-set and moving-pair calculation above.

When \(j\geq4\), the target injection
\(H^2(S_{j-1})_2\to H^2(M_{j-1})_2\) was already proved
in \eqref{eq:hookker}. Thus the kernel in \eqref{eq:hookker}
is zero for even \(n-j\geq2\), and all of \(C_2\) for
odd \(n-j\geq3\). The case \(n-j=1\) has zero source.
This also covers the near-sign case.

For \(j=3\) and odd \(n\) the same nonzero composite gives
zero kernel; \(n=4\) again has zero source. For even \(n\geq6\)
one needs the map into \(S_2\) itself, not just its composite
into \(M_2\). The invariant sum of all unordered edges in
\(M_2/2\) maps to \((n-1)\one=\one\) in \(W/2\), spanning
the invariant augmentation kernel. Thus the invariants map
is surjective and \(H^1(S_2/2)\to H^1(M_2/2)\) is injective.
Apply this to \(\partial b_3\). Its image under Shapiro
in \(H^1(M_2/2)\) is a homomorphism on
\(\Sym_2\times\Sym_{n-2}\).
A transposition inside the fixed target edge has zero
complementary contributions on each containing triple.
A complementary transposition gives \(n-4=0\bmod2\)
fixed contributions and two moving contributions cancel.
Thus both homomorphism values vanish; \(\partial b_3\)
is already zero in \(H^1(S_2/2)\).
Naturality of the Bockstein shows that the generator of
\(H^2(M_3)_2\) maps to zero in \(H^2(S_2)_2\).
Equation~\eqref{eq:hookker} gives \(C_2\) for even \(n\geq6\),
as claimed.

\subsection{The small exterior degrees}

For \(j=0\),
\(H^2(\Sym_n,\Z)=\Hom(\Sym_n,\Q/\Z)=C_2\) when \(n\geq2\).
For \(j=1\), the augmentation sequence gives an embedding
of \(H^2(W)\) into \(H^2(V)=H^2(\Sym_{n-1},\Z)\).
For \(n=2\) the latter is zero; otherwise it is \(C_2\).
Its map to \(H^2(\Z)=C_2\) evaluates on a transposition as
\((n-2)/2\) in \(\Q/\Z\): the fixed vertex coordinates
each contribute half parity and the interchanged pair
cancels. Thus \(H^2(W)\) is \(C_2\) for even \(n\geq4\)
and zero otherwise. Also \(H^1(W)=C_n\) by the invariants
augmentation sequence.

For \(j=2\) and \(n\geq4\), we have \(H^1(M_2)=C_2\)
and \(H^2(M_2)=C_2\). The latter follows from the same
twisted rational-quotient crossed-homomorphism computation:
here \(\mathfrak A_2=1\), and normalization on the sign
factor leaves just the order-two complementary parity
for all primary components.
The map \(H^1(M_2)\to H^1(W)=C_n\) sends the generator to
\(n/2\) for even \(n\) and to zero for odd \(n\).
Indeed \(\partial w_2=(n-1)\one\) mod \(2\), and the
nonzero invariant \(\one\) in \(W/2\) for even \(n\)
has nonzero order-two Bockstein since \(W^G=0\).
The map \(H^2(M_2)\to H^2(W)\) is injective for even \(n\)
and zero for odd \(n\). To see this, compose with the
injection \(H^2(W)\to H^2(V)\) and evaluate on a vertex
stabilizer transposition \((2\,3)\) fixing \(1\).
Each fixed incident edge \(\{1,a\}\), \(a\geq4\),
contributes half complementary parity, and the two
interchanged edges cancel. The evaluation is \((n-3)/2\),
nonzero exactly for even \(n\).
The exact sequence \eqref{eq:exteriorseq} now gives
\[
 H^2(S_2)\cong
 \begin{cases}
 C_{n/2},&n\geq4\text{ even},\\
 C_{2n},&n\geq5\text{ odd}.
 \end{cases}
\]
In the odd case the kernel subgroup \(C_n\) and quotient
\(C_2\) are coprime, so the extension of abelian groups
splits. The \(n=3\) sign case has odd part \(C_3\) as
above and zero two-primary part (the same sign crossed
homomorphism calculation has no complementary factor).
The full \(j=2\) formula is the known theorem of
\cite[Lemma 2.5.11]{WeberThesis}, which that source explicitly
identifies as the resolution of its earlier Conjecture 6.2.
This exterior proof is included both as an alternative and
to identify the actual connecting maps used next.
Combining the small degrees, odd-primary computations,
and \eqref{eq:hookker} proves Theorem~\ref{thm:hooks}.
All indicated two-primary and odd factors are cyclic of
coprime orders when both occur.

\subsection{The remaining branching map for \texorpdfstring{\((n-3,2,1)\)}{(n-3,2,1)}}

Weber \cite[Lemma 5.1.2(c), printed pp.~149--150]{WeberThesis} proves the integral
formula of Theorem~\ref{thm:hookintro} provided his
Conjecture 3.2.19 at \(p=3\) holds in the relevant range
and, for \(n\equiv1\bmod4\), the two-primary order is
not \([(n-1)/2]_2\). Theorem~\ref{thm:primepairintro}
supplies the former. We show the latter by determining
the integral map rather than estimating its mod-\(2\) rank.
Weber's remaining already proved prime computations give
\(C_{[n-1]_q}\) for odd \(q>3\), and at \(3\) give
\(C_{[(n-1)/3]_3}\) if \(3\mid n-1\) (using the just-supplied
case \(n\equiv1\bmod9\)), trivial otherwise. If \(n\) is
even, \((n-3,2,1)\) lies outside the principal \(2\)-block,
so its \(2\)-cohomology vanishes by the same lemma.

Let \(n\) be odd, \(n\geq5\), \(l=n-1\) even, and put
\[
 \theta=(n-3,2,1),\quad \gamma=(n-2,1^2),\quad
 \kappa=(n-3,1^3),\quad
 E=\Ind_{\Sym_l}^{\Sym_n}\bigwedge\nolimits^2W_{[l]}
   =\bigoplus_{c\in[n]}\bigwedge\nolimits^2 W_{[n]\setminus\{c\}}.
\]
Here \(W_I\) denotes the augmentation kernel on the label set \(I\).
The sum \(F:E\to\bigwedge^2W_{[n]}\) of the complementary
exterior inclusions is an integral surjection.
Each wedge basis element supported on \(\{1,i,j\}\) belongs to an
omitted-label summand avoiding that support.

Weber's branching filtration used in the proof of his
Lemma 5.1.2(c) (printed p.~150) gives, over \(\Z_2\),
a nonprincipal-block factor \(\Sp^\kappa\) and an exact
principal-block sequence
\[
 0\to\Sp^\theta_{\Z_2}\to E_0 \xrightarrow Q
        \Sp^\gamma_{\Z_2}\to0 .
\]
The target \(\gamma\) is in the principal block. Thus \(F\)
vanishes on the other block, and its restriction to \(E_0\)
is still surjective. Over \(\Q_2\) the branching constituents
are distinct with multiplicity one, so the rational comparison
between \(F|_{E_0}\) and \(Q\) is multiplication by a scalar.
Both surject onto the same integral exterior-realized target
lattice; hence this scalar is a \(2\)-adic unit.
The exact kernel and maps therefore agree up to a unit,
not merely on rational characters. The nonprincipal block
has zero cohomology with trivial source, also mod \(2\);
we may compute with the full \(E\).

The \(2\)-primary map \(H^2(E)\to H^2(\Sp^\gamma)\)
induced by \(F\) is zero. Indeed induce the exterior
sequence for the \(l\)-label set and compare it with
the \(n\)-label exterior sequence via the sums of
inclusions on all three terms. This is a commuting diagram.
For even \(l\) the preceding small-degree computation
shows that \(H^2(M_2([l]))_2\to H^2(W_{[l]})_2\)
is injective. Thus the whole \(H^2(\bigwedge^2 W_{[l]})_2\)
comes from the connecting \(H^1(W_{[l]})_2\).
By Shapiro and naturality, its image under the induced sum
comes from \(H^1(W_{[n]})_2=0\) since \(n\) is odd.
This proves the zero map. Also \(H^1(E)_2=0\) and
\(H^1(\Sp^\gamma)_2=C_2\) by the scalar gcd for hooks.
We get the exact sequence
\[
 0\to C_2\to H^2(\Sp^\theta_{\Z_2})
   \to C_{[l/2]_2}\to0 .
\]
In particular its order is \([l]_2=[n-1]_2\), not the
smaller order. For \(n\equiv3\bmod4\) the right term is
trivial. For \(n\equiv1\bmod4\) the group is cyclic
by Weber's calculation of the field rank; here is an
independent verification.

When \(4\mid l\), the unsigned sum of edges mod \(2\)
has boundary \((l-1)\one=\one\) in \(W_{[l]}/2\).
Thus the reduced hook has zero invariants and its
\(H^1\) injects to \(H^1(M_2([l])/2)\) by surjectivity
on preceding invariants. Its \(H^1\) is one-dimensional
by the integral hook formula just proved and the zero
integral \(H^1\) two-part. The edge module's \(H^1\)
has the inside and complementary parity lines by Shapiro.
Under the boundary composite into the vertex module,
a vertex-stabilizer transposition evaluates zero on
inside parity (fixed edges see only complement, and
moved edges cancel) and one on complementary parity
(\(l-3\) odd fixed contributions).
The nonzero image of the hook first cohomology must
therefore be precisely inside parity. Under the
induced inclusion and sum \(F\), evaluation on a
transposition inside one fixed target edge gives
\(n-2\) copies of one, one from each omitted label
outside that edge, hence is nonzero mod \(2\).
So \(H^1(E_0/2)\to H^1(\Sp^\gamma/2)\) is injective
(the source is one-dimensional by Shapiro).
The source has zero invariants, while the target hook
has the invariant edge sum since \(n\) is odd.
The reduced exact sequence thus gives
\[
 H^1(\Sym_n,\Sp^\theta_{\mathbb F_2})\cong\mathbb F_2.
\]
The integral \(H^1\) of \(\theta\) has no \(2\)-part by its
last merge trivial scalar \(3\). The coefficient sequence
therefore gives two-torsion rank one in the finite primary
second cohomology, proving cyclicity. This does not assume
that the earlier extension of primary groups splits.

The newly proved order removes Weber's remaining \(2\)-primary
hypothesis, so the stated formula in Theorem~\ref{thm:hookintro}
follows with all primes covered.

\section{Odd-prime paths in the symmetric group}\label{sec:paths}

We now use the proved path machinery in
\cite[Sections 3.2--3.4]{WeberThesis}. We state its scope
precisely, including the jump where the primary order changes.
Fix \(p\) odd and \(N=p\iota>0\). The path \(\mathcal P_p(N)\)
(Weber's Definition 1.5.5) has a unique partition at every degree
\(m\geq N\), denoted \(\lambda(p,N;m)\):
\[
\begin{array}{c|l}
 \text{degree }m & \text{partition}\\ \hline
 N+j-1 &(N-2,j,1),\quad 1\leq j\leq p-2\\
 N+p-2 &(N-2,p-2,1^2)\\
 N+p-2+x(p-1)+j &(N-1,(p-1)^x,p-2,j,1),\
                  x\geq0,\ 1\leq j\leq p-2\\
 N+2p-3+x(p-1)&(N-1,(p-1)^x,(p-2)^2,1^2),\quad x\geq0 .
\end{array}
\]
The last two lines are successive blocks indexed by \(x\).
These degrees are contiguous. All shapes have at least three
positive rows; each is non-James because the final singleton
merge has trivial scalar either \(j+1\leq p-1\) or \(2\),
prime to odd \(p\).

Here are the exact prior inputs, stated in the notation above.
Weber's Theorem 3.3.7 (printed p.~95) concerns the root
\(\gamma=(N-2,1^2)\), where \(p\mid N\) and
\(\iota=N/p\). It states
\[
 \res_{\langle g\rangle}^{\Sym_N}
 H^2(\Sym_N,\Sp^\gamma_{\Zp})\ne0,\qquad
 g=(1\,2\,\cdots\,N)^\iota.
\]
Thus the root detects the cycle type \(p^\iota\), including
\(p^2\mid N\). For \(N=p=3\) the same follows directly from
the sign lattice: its odd primary \(C_3\) comes from a nonzero
character of \(\mathfrak A_3\), with odd permutations acting
by inversion.

For any fixed \(p\mid N\), Weber's Corollary 3.2.18
(printed pp.~90--91) supplies the following two facts.
If \(p^2\nmid N\), all the path primary groups are \(C_p\).
If \(p^2\mid N\), the primary groups up to degree \(N+p-3\)
are \(C_{[N]_p}\), and those at degrees at least \(N+p-2\)
are isomorphic to that of the first quartet. In both cases
every off-path principal-block predecessor has zero primary
second cohomology; in the second case the assertion follows
once the quartet has nonzero first cohomology over \(\Fp\).
Precisely these hypotheses occur in parts (a)(ii)--(iii)
and (b)(ii)--(iii) of the corollary; the predecessor
vanishing itself is established using Lemma 3.2.17 (pp.~89--90)
and the non-James condition there.
Theorem~\ref{thm:primepairintro} supplies the missing quartet
nonvanishing and order \(p\). Consequently all the primary
groups on the latter segment are \(C_p\). We do not need
any vanishing for the competing \emph{successor} at the
exceptional jump.

\begin{lemma}[Integral branching map on the path]\label{lem:pathmap}
Let \(d=N+i\), \(i\geq0\), and let
\(\lambda=\lambda(p,N;d)\),
\(\mu=\lambda(p,N;d+1)\).
Assume either \(p^2\nmid N\), or \(i\ne p-3\).
There is a \(\Zp\Sym_d\)-module map
\[
 T_i:\Sp^\mu_{\Zp}\!\downarrow_{\Sym_d}
             \longrightarrow\Sp^\lambda_{\Zp}
\]
inducing an isomorphism on \(H^2(\Sym_d,-)\).
For every subgroup \(C\leq\Sym_d\), its induced maps give
the commutative square
\[
\begin{array}{ccc}
 H^2(\Sym_d,\Sp^\mu_{\Zp}\!\downarrow_{\Sym_d})
    &\xrightarrow{\ H^2(T_i)\ }&
 H^2(\Sym_d,\Sp^\lambda_{\Zp})\\
 \big\downarrow{\scriptstyle\res_C}&&
 \big\downarrow{\scriptstyle\res_C}\\
 H^2(C,\Sp^\mu_{\Zp}\!\downarrow_C)
    &\xrightarrow{\ H^2(T_i|_C)\ }&
 H^2(C,\Sp^\lambda_{\Zp}\!\downarrow_C).
\end{array}
\]
No isomorphism on the bottom row is asserted.
\end{lemma}

\begin{proof}
This is the integral construction in Weber's
Lemma 3.4.2(a),(c), printed pp.~97--98, with the
constant-order extension on p.~99. We give the map
and its order argument explicitly.
Let \(e_0\in\Zp\Sym_d\) be the principal-block idempotent.
For \(V=\Sp^\mu_{\Zp}\!\downarrow_{\Sym_d}\), put
\(H=e_0V\), \(K=(1-e_0)V\). Thus \(V=H\oplus K\)
integrally. Since the trivial lattice is in the principal
block, \(H^2(\Sym_d,K)=0\), and the projection
\(V\to H\) induces an isomorphism on this cohomology.
It remains a genuine module map after restriction to \(C\),
even though \(H^2(C,K)\) need not vanish.

The integral Specht restriction filtration has the
removable-node predecessors in increasing lexicographic
order, the largest factor being a quotient. Its
principal-block part has precisely the predecessors
which remain in that block. For this path, the predecessor
\(\lambda\) is the largest of these. To check the only
exceptional cases, use the standard residue criterion for
principal-block predecessors: a removable corner in row
\(a\) of \(\mu\) has content \(\mu_a-a\), and is selected
exactly when this is \(d\bmod p\). For transitions within the initial
three-row segment the path corner is in row two. At the
quartet step \(i=p-3\), the path corner is in row four;
the first-row content \(N-3\) also qualifies when it
is a separate removable corner, namely for \(N>p\). In the subsequent blocks the first-row
content is \(N-2\); a second principal-block predecessor
can occur when \(N>p\), \(i>p\), and \(i\equiv-2\bmod p\).
Indeed the final \(p-1\) row in a block has content
\(p-x-2\), the final \(p-2\) row and singleton row(s)
have contents obtained by subtracting their row indices,
and comparison with \(d\bmod p\) selects only the
corner just added by the path, apart from the first-row
corner just noted. Equal-length rows contribute only
their bottom corner. In particular for \(N=p\) the
coincident top rows produce no additional predecessor.
For example, when \(p=3\) the initial transition is
\((N-2,1^2)\to(N-2,1^3)\), with the extra predecessor
only for \(N>3\); afterwards the candidate extra first-row corner
can occur at \(i=4,7,10,\ldots\). The p-core criterion
also covers all coincidences at \(N=p=3\).
These are also the predecessor cases listed in Weber's
Lemma 3.2.17; the extra corner is above the path corner,
so removing it produces a lexicographically smaller
partition \(\xi\).

Thus either \(H\cong\Sp^\lambda_{\Zp}\), or
there is an integral exact sequence
\[
 0\longrightarrow\Sp^\xi_{\Zp}\longrightarrow H
       \xrightarrow{q}\Sp^\lambda_{\Zp}\longrightarrow0.
\]
In the latter case \(H^2(\Sym_d,\Sp^\xi_{\Zp})=0\)
by Corollary 3.2.18 as discussed above, so \(q_*\) on
\(H^2\) is injective. The extra-predecessor cases always
have \(p\nmid d+1\): at \(i=p-3\), \(d+1\equiv-2\bmod p\);
otherwise \(d+1\equiv-1\bmod p\). Consequently
restriction from \(\Sym_{d+1}\) into \(\Sym_d\) is injective
by restriction--corestriction. The resulting inclusions
\[
 H^2(\Sym_{d+1},\Sp^\mu_{\Zp})
 \lhook\joinrel\longrightarrow H^2(\Sym_d,V)
 \lhook\joinrel\longrightarrow H^2(\Sym_d,\Sp^\lambda_{\Zp})
\]
have finite end groups of the same order, by Corollary
3.2.18 and the hypothesis excluding the unique jump
when \(p^2\mid N\). Hence the second arrow is an
isomorphism. In the single-predecessor case this is
already true by the identification of \(H\).
Take \(T_i=q e_0\) (using the identification in the
single-predecessor case). The square follows from
naturality of cohomology with respect to the same module
map after further restriction. In particular it holds
for a cyclic subgroup generated by any number of
disjoint \(p\)-cycles on the first \(d\) labels, not only
for the root's cycle type.
\end{proof}

The remaining issue in Conjecture 3.4.3 is the
restriction-injectivity assertion on the full restricted module,
\[
 H^2(\Sym_{d+1},\Sp^\mu_{\Zp})
 \xrightarrow{\res}
 H^2(\Sym_d,\Sp^\mu_{\Zp}\!\downarrow_{\Sym_d}),
\]
when \(d+1>N\) is divisible by \(p\).
In this case \(\mu\) cannot be in the first three-row list:
those degrees after the root are strictly between \(N\) and
\(N+p\). Hence it has at least four rows and is non-James.
Theorem~\ref{thm:restrictintro} applies to the actual restricted
coefficient module and proves the required injection.
In the coprime-index case restriction/corestriction gives
injectivity as usual. On each range of constant primary order,
Lemma~\ref{lem:pathmap} and Corollary 3.2.18 give equality of
the source and target orders, so these maps are isomorphisms.
We do not claim isomorphism across the excluded change-of-order
step. This proves precisely the restriction assertion of
Conjecture 3.4.3, and also the critical maps in its later
\(p^2\mid N\) extension.

\begin{theorem}[All odd-prime cycle counts along the paths]\label{thm:paths}
For every odd \(p\), \(N=p\iota>0\) and \(m\geq N\),
the primary group \(H^2(\Sym_m,\Sp^{\lambda(p,N;m)}_\Z)_p\)
is nontrivial cyclic, and a generator has nonzero restriction
to a cyclic subgroup generated by \(\iota\) disjoint \(p\)-cycles.
If \(m\geq N+p-2\), the same generator has nonzero
restriction to every cycle count \(1\leq \iota'\leq\iota\).
\end{theorem}

\begin{proof}
First suppose \(p^2\nmid N\). Start at the root, special by
Weber's theorem. For each consecutive transition the restriction
and the actual branching projection above compose to an
isomorphism onto the preceding cohomology group. The commuting
square in Lemma~\ref{lem:pathmap} shows that a larger-group generator
has nonzero restriction to the chosen cyclic subgroup if the
preceding generator does: otherwise its image under the lower
map would vanish. This supplies the hypothesis of Weber's
Corollary 3.4.4 and proves speciality throughout this path.

If \(p^2\mid N\), propagate from the root up to degree
\(N+p-3\). All these primary groups have order \([N]_p\)
and the intermediate indices are prime to \(p\).
At the exceptional jump we do not use an isomorphism.
Instead Theorem~\ref{thm:specialintro} supplies speciality
directly at the first quartet, of degree \(N+p-2\)
and primary order \(p\). Thereafter the same commuting
maps propagate this generator through the constant-order
segment. This supplies the hypotheses of Weber's Corollary
3.4.6 in full. For \(p=3\) the initial segment consists
only of the root, which is covered.

Finally the first quartet is simultaneously special for all
cycle counts at its degree by Theorem~\ref{thm:specialintro},
which holds when either \(p\mid N\) or \(p^2\mid N\).
Fix any subgroup generated by \(\iota'\) \(p\)-cycles on the
first \(N\) labels, \(1\leq \iota'\leq\iota\); it is a
subgroup at every degree after the quartet.
Apply the same actual module-homomorphism diagram
to propagate its nonzero restriction. The cyclic group
generator detects every nonzero restriction homomorphism
from that primary cyclic group. The conclusion therefore
holds simultaneously, and conjugacy supplies every
subgroup of each prescribed type.
\end{proof}

This proves the complete path speciality statement while
retaining all of Weber's established branching inputs.
It does not assert unrestricted speciality for arbitrary
Specht modules.

\section{Multiplicity-free crystallographic extensions}\label{sec:bieberbach}

The odd-prime part of the construction will use the path
lattices of Theorem~\ref{thm:paths}. First we remove the
need to select a pure Specht lattice for each involution.

\begin{proposition}[One class for all involutions]\label{prop:edges}
For \(n\geq3\), let \(P_n=\Z\{E\subset[n]:|E|=2\}\) be the
unsigned two-subset permutation lattice. There is a class
\(\eta\in H^2(\Sym_n,P_n)\) of order \(2\) whose restriction
to every order-two subgroup is nonzero.
The lattice is faithful; for \(n\geq4\) its rational irreducibles
are, with multiplicity one, indexed by
\((n),(n-1,1),(n-2,2)\). For \(n=3\) the first two occur.
\end{proposition}

\begin{proof}
Fix \(E_0=\{1,2\}\) and its stabilizer
\(J=\Sym_2\times\Sym_{n-2}\).
Shapiro and the rational coefficient sequence give
\(H^2(\Sym_n,P_n)=\Hom(J,\Q/\Z)\).
Choose the homomorphism half the inside-edge parity,
zero on the complementary factor. Its induced crossed
homomorphism in \(P_n\otimes\Q/\Z\) can be written by using
transports \(t_E\) from \(E_0\) to \(E\):
the coefficient at \(gE\) is the homomorphism evaluated at
\(t_{gE}^{-1}gt_E\). Multiplication verifies the cocycle identity,
and evaluation at \(E_0\) recovers the chosen homomorphism on \(J\).
Let \(g\) be an arbitrary involution. Pick a pair \(E\) which
\(g\) transposes. It is fixed as an unordered pair, so
projection onto its basis coordinate is equivariant for
\(\langle g\rangle\). The restricted cocycle in that coordinate
takes the value \(1/2\) on \(g\), giving the nonzero class of
\(H^1(\langle g\rangle,\Q/\Z)\).
Naturality of the coefficient sequence proves the assertion in
\(H^2\). Faithfulness follows because every point is the
intersection of two distinct pairs for \(n\geq3\).
Young's rule gives the displayed rational decomposition;
for \(n=3\) pairs correspond to complementary singletons.
No integral decomposition of \(P_n\) into Specht lattices is used.
\end{proof}

Fix \(n\geq3\). For every odd prime \(p\leq n\) and each cycle count
\(1\leq\iota\leq\lfloor n/p\rfloor\), choose the path shape
\(\lambda(p,p\iota;n)\). Theorem~\ref{thm:paths} gives a cyclic
primary generator detecting that type.
Take the set \(\mathcal Q\) of distinct chosen partitions.
If the same shape serves several counts at one prime, one generator
of its cyclic primary group detects all these counts, since any
nonzero homomorphism on a cyclic group is nonzero on every generator.
For a shape serving different primes, add the chosen primary
generators to obtain a single integral cohomology class
\(\alpha_\lambda\in H^2(\Sym_n,\Sp^\lambda_\Z)\).
On a subgroup of order \(p\), all other-primary parts restrict
to zero, because positive-degree cohomology of this subgroup
is annihilated by \(p\).

Set
\[
 L=P_n\oplus\bigoplus_{\lambda\in\mathcal Q}\Sp^\lambda_\Z,\qquad
 \alpha=\eta\oplus\bigoplus_{\lambda\in\mathcal Q}\alpha_\lambda.
\]
Every selected shape has at least three rows, so none coincides
with the at-most-two-row constituents of \(P_n\).
Distinct rational Specht irreducibles are pairwise nonisomorphic
and absolutely irreducible; removing duplicates gives rational
multiplicity one, and their realifications are irreducible.
Faithfulness follows from \(P_n\).
Every order-two subgroup is detected by \(\eta\);
every odd prime-order subgroup is generated by a product
of disjoint prime cycles of some assigned count, so at least one
selected Specht coordinate detects it. Thus the restriction
of \(\alpha\) is nonzero on every prime-order subgroup.
This is the sufficient special-class condition for a
torsion-free extension (see \cite{Charlap} and
\cite[Section 5.2]{WeberThesis}).

For completeness, use the rational coefficient sequence to represent
\(\alpha\) by a crossed homomorphism
\(c:\Sym_n\to (L\otimes\Q)/L\), and set
\[
 \Gamma=\{(v,g)\in (L\otimes\R)\rtimes\Sym_n:
                      v\bmod L=c(g)\}.
\]
It is a group by the crossed-homomorphism equation and represents the
extension class up to the conventional sign, which does not affect
the nonzero restrictions. Average an inner product over the finite group
to make this an isometric affine action. For each of the finitely
many linear parts, the translation vectors form a lattice coset;
hence the group is discrete and cocompact. The action of the finite
quotient is faithful, so its translation subgroup is exactly \(L\)
and its holonomy is \(\Sym_n\). If it contained a nontrivial finite-order
element, a power would have prime order. Its projection to the finite
quotient is nontrivial because \(L\) is torsion-free; the resulting
cyclic subgroup would split the extension over its image, making
that particular restriction of \(\alpha\) zero. This contradicts
the speciality just proved. Thus \(\Gamma\) is a Bieberbach group.

The finite-out criterion of \cite{HissSzcz,SzczOut} now gives
finite \(\Out(\Gamma)\). Its first Betti number is
\(\dim_\Q(L\otimes\Q)^G=1\) because the only trivial constituent
is the one in \(P_n\) (use rational first cohomology of the
finite-index translation extension, or averaging).
For \(n=1\) take the infinite cyclic translation group;
for \(n=2\) take the Klein-bottle group with integer
square-lattice translations and glide reflection
\((x,y)\mapsto(x+1/2,-y)\); the linear holonomy is the
sum of the distinct trivial and sign representations.
For \(n=3\), the construction above gives the pair module
(trivial plus natural) and the sign representation for the
odd prime. Hence all small degrees are covered.

This establishes existence and the symmetric-group case of
the rational multiplicity-free conjecture of
\cite{SzczHol,SzczProblems}, but not its assertion for arbitrary
finite groups. In the terminology of \cite{SzczHol} every
\(\Sym_n\) belongs to the class \(R_1\).
We have not used a stronger Specht-only selection condition such as
\cite[Conjecture 5.2.3]{WeberThesis}; \(P_n\) need not split as the
sum of its rational constituents over \(\Z\).
The next section substantially reduces the translation rank
of this construction.

\section{Compression and an exponential dimension bound}\label{sec:dimension}

We replace the one-choice-per-count selection in the preceding
section by at most two path choices per odd prime.
Fix \(n\geq3\). For each odd prime \(p\leq n\) write
\[
 K=\lfloor n/p\rfloor,\quad r=n-pK,\quad N=pK .
\]
Always select \(\lambda(p,N;n)\), the primary choice.
If \(r\geq p-2\), the simultaneous segment of
Theorem~\ref{thm:paths} covers all counts \(1,\ldots,K\).
If \(r\leq p-3\), this shape detects at least the maximal
count \(K\). When also \(K\geq2\), select
\(\lambda(p,N-p;n)\), the secondary choice.
Since \(n\geq(N-p)+p-2\), its generator detects all counts
\(1,\ldots,K-1\) simultaneously. When \(K=1\) no
secondary choice is needed. Thus every odd prime-order cycle
type is covered by at most two shapes per prime.

Deduplicate the selected shapes, retaining one copy of each,
to form the deterministic set \(\mathcal Q_n\).
As before we combine the relevant primary generators on each
shape. The resulting lattice
\[
 L_n=P_n\oplus\bigoplus_{\lambda\in\mathcal Q_n}\Sp^\lambda_\Z
\]
is still faithful and rationally multiplicity-free, and the same
special class supplies a Bieberbach group. Its rank is
\begin{equation}\label{eq:dimdef}
 D_n=\binom n2+\sum_{\lambda\in\mathcal Q_n} f^\lambda,
 \qquad f^\lambda=\operatorname{rank}\Sp^\lambda_\Z.
\end{equation}
This is the selection rule in Theorem~\ref{thm:main}.
Every selected partition has at least three rows and at most
five; more precisely:
\begin{itemize}
\item the primary choice has form
\((N-2,r+1,1)\) if \(r\leq p-3\);
\((N-2,p-2,1^2)\) if \(r=p-2\);
and \((N-1,p-2,1^2)\) if \(r=p-1\);
\item the secondary choice, when made, has
\(N'=N-p\) and shape \((N'-1,p-2,r+2,1)\) for \(r\leq p-4\),
or \((N'-1,p-2,p-2,1^2)\) for \(r=p-3\).
\end{itemize}
All are partitions because \(N\geq p\) and, when needed,
\(N'\geq p\). These formulas include \(p=3\).
In particular they have at most three designated ordinary
rows and at most two designated singleton rows; the ordinary
rows may themselves have length one.

The number \(f^\lambda\) of standard tableaux is bounded by the
tabloid count. Placing the one or two distinguished singleton labels
and assigning the remaining labels to at most three rows gives,
for \(n\geq4\),
\[
 f^\lambda\leq
 \max\{n3^{n-1},\, n(n-1)3^{n-2}\}=n(n-1)3^{n-2}.
\]
Thus if \(\pi_{\rm odd}(n)\) denotes the number of odd primes
at most \(n\),
\begin{equation}\label{eq:crudedim}
 D_n\leq\binom n2+2\pi_{\rm odd}(n)n(n-1)3^{n-2}.
\end{equation}
No assumption on the distribution of primes is required.
A sharper estimate follows from the actual row sizes.

\subsection{Uniform asymptotic upper estimate}

We sum over all selected shapes with repetitions for an upper bound;
deduplication only decreases the sum. The two-subset term is
polynomial. Primary choices have at most two ordinary rows and
two singled rows, so their total is \(O(n^3 2^n)\).
Only secondary choices can have three ordinary rows.
Write these lengths as \(a,b,c\) and \(T=a+b+c\).
For \(q=(a,b,c)/T\) put \(H(q)=-\sum_i q_i\log q_i\).
The elementary entropy inequalities
\begin{equation}\label{eq:entropy}
 \binom T{a,b,c}\leq \exp(T H(q)),\qquad
 \log3-H(q)\geq\frac12\sum_i(q_i-1/3)^2.
\end{equation}
will be used. The first is obtained from the multinomial probability
of the vector \((a,b,c)\); the second follows by Taylor's integral
remainder for \(\sum_i x_i\log x_i\) at the uniform vector,
since its Hessian on the simplex interior has diagonal entries
\(1/x_i\geq1\), and the linear term vanishes on the zero-sum subspace.

If \(K\geq3\), the lengths satisfy
\(a=(K-1)p-1\geq2p-1>b+c\), with \(b=p-2\), \(c\leq p-2\).
Then \(a/T\geq1/2\), so the entropy loss in \eqref{eq:entropy}
is at least \(1/72\). There are at most \(n\) such choices and
at most two additional singleton rows. Their total is
\[
 O\bigl(n^3 3^n\exp(-(n-2)/72)\bigr).
\]

It remains to consider \(K=2\), hence \(N'=p\).
For \(r\leq p-4\) the shape is \((a,b,c,1)\), where
\[
 a=p-1,\qquad b=p-2,\qquad c=r+2,\qquad
 T=n-1,\qquad \delta=b-c=3p-n-4\geq0 .
\]
If \(c<T/6\), the entropy loss in \eqref{eq:entropy} is again
at least \(1/72\), so these terms are exponentially negligible.
Otherwise \(a,b,c\geq T/6\), and uniform Stirling estimates give
\[
 \binom T{a,b,c}\leq \frac{C}{T}\,
     3^T\exp\bigl(-\delta^2/(4T)\bigr).
\]
Here the entropy quadratic bound uses
\((q_b-1/3)^2+(q_c-1/3)^2\geq(q_b-q_c)^2/2\);
the factor \(C/T\) follows from the Stirling prefactor
\(O(\sqrt{T/(abc)})\), uniformly in this range.
The three-row hook formula reads
\[
 f^{(a,b,c)}=\binom T{a,b,c}
      \frac{(a-b+1)(a-c+2)(b-c+1)}{(a+2)(a+1)(b+1)} .
\]
In this case its numerator is \(2(\delta+3)(\delta+1)\)
and the denominator is bounded below by \((T/6)^3\).
Removing and standardizing the label of the final singleton
gives \(f^{(a,b,c,1)}\leq n f^{(a,b,c)}\). Thus
\[
 f^{(a,b,c,1)}
 \leq C'\frac{3^n}{n^3}(\delta+3)^2
                \exp(-\delta^2/(4n))
\]
with a uniform absolute constant.
Distinct primes give distinct nonnegative integer values of \(\delta\).
We may sum over all nonnegative integers, without using prime density:
\[
 \sum_{d\geq0}(d+3)^2\exp(-d^2/(4n))=O(n^{3/2}).
\]
For example, partition into intervals of length \(\lceil\sqrt n\rceil\);
each block contributes at most \(Cn^{3/2}(k+2)^2e^{-k^2/4}\),
up to an absolute constant, and the numerical series converges.
These one-singleton secondary choices therefore contribute
\(O(3^n/n^{3/2})\).

If \(K=2,r=p-3\), then \(n=3p-3\) and there is at most one
such prime for fixed \(n\). The shape is
\((a,b,c,1^2)=(p-1,p-2,p-2,1^2)\), \(T=n-2\).
The three bulk sizes differ by at most one.
Uniform Stirling gives \(\binom T{a,b,c}=\Theta(3^T/T)\);
the three-row hook numerator is the constant \(6\) and its
denominator has order \(T^3\). Hence
\(f^{(a,b,c)}=\Theta(3^T/T^4)\).
The two appended singletons give the upper bound
\(f^{(a,b,c,1^2)}\leq n(n-1)f^{(a,b,c)}=O(3^n/n^2)\).
Summing all cases in \eqref{eq:dimdef} proves the asserted
\(O(3^n/n^{3/2})\) bound with an absolute constant.

\subsection{Exponential base for this selection}

Take any odd prime \(p\geq5\) and set \(n=3p-3\).
Then \(K=2\), \(r=p-3\), and the secondary choice
\(\lambda=(p-1,p-2,p-2,1^2)\) is included even after
deduplication. Let \((a,b,c)\) be its three bulk rows.
Appending two singleton rows increases the three old
first-column hook lengths \(h_{i1}=\lambda_i+3-i\) each by \(2\),
leaves the other old hook lengths unchanged, and creates the
two new lengths \(2,1\). Hence exactly
\[
 f^{(a,b,c,1^2)}
 =\frac{n(n-1)}2 f^{(a,b,c)}
                 \prod_{i=1}^{3}\frac{h_{i1}}{h_{i1}+2}.
\]
The product tends to \(1\), so this selected summand has
dimension \(\Theta(3^n/n^2)\).
There are arbitrarily large primes; taking the limsup along
this sequence gives the lower exponential base \(3\).
The upper bound just proved gives the reverse inequality.
This proves the remaining statements of Theorem~\ref{thm:main}.
The assertion is about \eqref{eq:dimdef}, not an obstruction
to other rationally multiplicity-free lattices or to any
smaller flat manifold.

\section{Pure Specht holonomy and dyadic speciality}\label{sec:pure}

We strengthen Theorem~\ref{thm:main} to an integral direct sum of
ordinary Specht lattices. The exact sufficient condition stated in
Weber's dissertation \cite[Conjecture 5.2.3, p.~151]{WeberThesis}
asks for a set of partitions covering every prime and admissible
cycle count by a special class, compatible whenever two counts rely
on the same unique partition, with at least one faithful Specht.
It does not exclude the trivial Specht.

\begin{theorem}[Integral Specht-only realization]\label{thm:pure}
For every \(n\ge1\) there is a direct sum of distinct integral
Specht lattices for \(\Sym_n\) carrying a single second-cohomology
class whose restriction to every prime-order subgroup is nonzero.
The lattice is faithful and has one trivial constituent. Its
Bieberbach realization has finite outer automorphism group and first
Betti number one. The translation rank is \(O(3^n/n^{3/2})\).
In particular, the statement of Weber's Conjecture 5.2.3 holds.
\end{theorem}

We first construct the dyadic classes; the odd-prime inputs are the
already proved path results of Section~\ref{sec:paths}. Throughout,
sign is denoted by \(\epsilon\), and a prime denotes the conjugate
partition. Integral duality identifies \(\Sp^{\lambda'}\) with
\((\Sp^\lambda)^*\otimes\epsilon\).

\subsection{The edge incidence lattice}

For \(n\ge4\), put \(\beta=(n-2,2)\). Let \(V=\Z^n\),
let \(E\) be the unsigned pair permutation lattice, and let
\(D(e_{ab})=e_a+e_b\). Differences obtained from two edges sharing
a vertex show that its image is \(V_e=\{v:\sum v_i\equiv0\bmod2\}\).
The kernel is \(B=\Sp^\beta\) by the integral James kernel
theorem: the degree-zero shadow is already zero when \(D\) is zero.
Thus
\[
 0\to B\to E\to V_e\to0,\qquad
 0\to V_e\to V\to\mathbb F_2\to0.                     \tag{21}
\]
The two Shapiro coordinates for \(H^2(\Sym_n,E)\cong C_2^2\)
are the internal and complementary parity of a pair stabilizer;
call them \(A,B_0\). For an involution \(g\) with \(t\) transpositions
and \(f=n-2t\) fixed vertices, the restricted coordinates in
\(H^2(\langle g\rangle,E)\) are \(A=1,B_0=t-1\bmod2\) on moved
pairs and \(A=0,B_0=t\bmod2\) on fixed--fixed edges. Free edge orbits
contribute no cohomology. These are evaluations of the two parity
characters on fixed-edge stabilizers, followed by the rational
coefficient Bockstein.

By (21), \(H^1(\Sym_n,V_e)=C_2\) for even \(n\), zero for odd \(n\).
Locally this group is \(C_2\) exactly for \(f=0\). Both connecting
maps into the cohomology of \(B\) are injective, since permutation
lattices have zero first integral cohomology. Evaluating at a single
transposition, the further image of \(D(A)\) in \(H^2(\Sym_n,V)\)
is zero, whereas that of \(D(B_0)\) is \(n-3\bmod 2\).
But \(D(A)\ne0\) in \(H^2(\Sym_n,V_e)\): at \((12)\) its representative
\(e_1+e_2\) has norm preimages in \(V\) of odd coordinate sum,
and none in \(V_e\). If \(n\) is even the two classes therefore
have independent images. If \(n\) is odd, the map
\(H^2(\Sym_n,V)\to H^2(\Sym_n,\mathbb F_2)\) is nonzero
(as seen on a transposition, with \(n-2\) odd fixed vertices).
Consequently \(H^2(\Sym_n,V_e)\) is the copy of \(C_2\) from
\(H^1(\Sym_n,\mathbb F_2)\), detected by a transposition.
A norm preimage of the restricted \(D(B_0)\) then has coordinate
sum parity \((n-3)/2\bmod2\). It follows that \(H^2(\Sym_n,B)=C_2\)
and its unique nonzero class detects precisely
\[
\begin{array}{c|l}
n\ \text{even}& f=0\\
n\equiv1\bmod4&t\ \text{odd}\\
n\equiv3\bmod4&t<(n-1)/2.
\end{array}                                                    \tag{22}
\]
In the odd case its image in \(E\) is \(B_0+((n-3)/2)A\);
local injection into \(E\) holds because \(f>0\).
The cohomology formula for \(\beta\) is also covered by
Day--Nakamura \cite{DayNakamura}; (22) gives the actual
restriction calculation, in particular Weber 4.3.8(a).

\subsection{Dual edge lattice and a triangle obstruction}

Dualizing and twisting (21) gives the integral exact sequence
\[
 0\to W\to E\otimes\epsilon\to B'\to0,\quad
 W=V_e^*\otimes\epsilon,\quad
 V_e^*=\Z^n+\Z\tfrac12\one,\quad B'=B^*\otimes\epsilon.      \tag{23}
\]
The first map is \(w\mapsto(w_a+w_b)_{a<b}\). Twisted Shapiro
identifies \(H^2(\Sym_n,E\otimes\epsilon)\) with the crossed
homomorphisms into \((\Q/\Z)^\epsilon\) on the pair stabilizer,
modulo coboundaries. Normalize the value on the inner transposition
to zero; multiplication by 2 is onto in \(\Q/\Z\).
Commutation forces all complementary values to be 2-torsion;
residual coboundaries vanish. Hence this group is \(C_2\) represented
by complementary parity divided by 2.

For even \(t\), that class has fixed-edge coordinates 1 on moved
pairs and 0 on fixed--fixed edges. A preimage in \(H^2(\langle
g\rangle,W)\) must have invariant weights with \(2w_a\) odd on
moved pairs. All fractional parts are thus \(1/2\). Writing
\(w_i=z_i+1/2\) on the fixed vertices, the fixed-edge conditions
are \(z_i+z_j+1=0\bmod2\). Three fixed vertices contradict these
equations. Thus the quotient class simultaneously detects every
even \(t\) with \(f\ge3\). For \(f\le2\) it vanishes: take all
weights \(1/2\), changing one fixed weight to \(3/2\) when \(f=2\).
This last assertion concerns this particular class only.

\subsection{The maximal involution for odd degree}

For odd \(n\ge5\), write \(l=n-1\), \(\theta=(n-3,2,1)\).
The principal-block summand \(H\) of its restricted integral
\(\Z_2\)-Specht has exact branching sequence
\[
 0\to\Sp^{(l-2,1^2)}_{\Z_2}\to H
       \to \Sp^{(l-2,2)}_{\Z_2}\to0 .
\]
The two removable nodes are in rows two and three, with contents
\(0,-2\); the top corner, when removable, has odd content.
The section on hooks gives order \([l/2]_2\) for the left
second cohomology and (22) gives order 2 on the right.
Theorem~\ref{thm:hookintro} gives a cyclic group of order \([l]_2\)
globally for \(\theta\). Odd index restriction is injective, so
these order inequalities are equalities, and the actual quotient
map on \(H^2\) is onto. Its generator detects the maximal involution,
which is fixed-point-free in \(\Sym_l\).

For completeness, the negative half of this specialty statement
for odd \(n\) is proved using the same induced-exterior branching
map as in Section~\ref{sec:hooks}. Write \(W_X\) for the augmentation
kernel on a set \(X\) and
\[
 J=\bigoplus_c\bigwedge\nolimits^2 W_{[n]\setminus\{c\}},
 \qquad F:J\longrightarrow\bigwedge\nolimits^2 W_{[n]}
\]
for the sum of inclusions. The principal block gives the exact
kernel \(\Sp^\theta_{\Z_2}\). If \(g\) has \(f\ge3\) fixed labels,
the restriction of \(H^2(\Sym_n,J)\) to \(\langle g\rangle\)
is zero: on each fixed-label summand its hook generator comes
from the augmentation connecting map and vanishes on an
involution with a fixed label; moved summands are induced from
the trivial subgroup. The map \(H^1(\langle g\rangle,J)\to
H^1(\langle g\rangle,\bigwedge^2W_{[n]})\) is onto.
Indeed, based at one fixed label \(a\), \(W\) has a permuted
basis \(e_i-e_a\), and the signed pair orbits contributing to
\(H^1\) are exactly the swapped pairs. Each lies in the summand
omitting another fixed label \(c\ne a\); the nonprincipal block
maps to zero. The long exact sequence therefore injects local
\(H^2\) of the kernel into the local \(H^2\) of \(J\).
Naturality proves that all global classes vanish on these
involutions. For even \(n\), \(\theta\) has nonprincipal 2-core
and its integral 2-primary cohomology vanishes.
This proves both halves of Weber 4.3.8(b).

\subsection{Conjugate three-row Specht classes}

Let \(n\ge6\) be even and \(\Lambda=(n-4,2^2)\).
For a four-label set \(X\), the trade lattice \(B_X\) of
zero edge-vertex shadow is integrally represented by three
matching coefficients summing to zero: opposite edges have
equal coefficients, as follows by adding and subtracting the
four vertex equations. Put
\[
 K=\bigoplus_{|X|=4} B_X,\qquad F:K\to B_n
\]
where \(F\) sums edge inclusions. This is surjective because
four-cycle polytabloids span \(B_n\). Embed \(K\) in the ordered
pair-pair tabloid lattice, giving both orders of a matching the
same coefficient. Every \(\Lambda\)-polytabloid has this symmetry
(row exchange acts by two column transpositions); its full merge
of the bottom rows is zero and equals twice the sum of matching
coefficients. The upward nonadjacent merge to the top row also
vanishes, by swapping the two entries of a common original
column in the receiving row. This is precisely \(F\).
Hence \(\Sp^\Lambda\) is primitively embedded in \(\ker F\)
by the unitriangular standard-tabloid minor.
Rational Pieri gives exactly \(\beta,\theta,\Lambda\),
each once, in \(K_\Q\). For even \(n\), \(\theta\) is nonprincipal,
whereas \(\beta,\Lambda\) have empty 2-core. Projecting to the
principal block \(K_0\) over \(\Z_2\), \(F\) remains surjective
and its kernel is exactly \(\Sp^\Lambda_{\Z_2}\) by rank and
primitivity. In particular dualizing and twisting gives the
actual integral sequence
\[
 0\to\Sp^{\beta'}_{\Z_2}\xrightarrow{F^*}K_0^*\otimes\epsilon
        \to\Sp^{\Lambda'}_{\Z_2}\to0.                      \tag{24}
\]
This is not just a rational decomposition.

The induced dual-twisted lattice \(K^*\otimes\epsilon\) has
stabilizer coefficient \(\Sp^{(2,2)}_{\Z_2}\boxtimes
\epsilon_{n-4}\). In the direct-product Lyndon--Hochschild--Serre
sequence the first factor has \(H^0=H^1=0,H^2=C_2\);
thus degree two has exactly one term and edge restriction to
\(\Sym_4\) is an isomorphism. The same argument with alternating
complement gives inflation of the \(\Sym_4\) class. Let \(\alpha\)
be the Shapiro class, lying entirely in the principal block.
For any even involution \(g\) and any four-set \(X\) containing
two of its swapped pairs, Mackey restriction identifies the
coordinate of \(\alpha\) with the nonzero double-transposition
restriction in \(B_X^*/2\), by inflation (the complementary
permutation is even). Here \(g\) acts trivially on matchings.

Suppose \(t\ge4\) is even and \(f>0\), and the image of
\(\alpha\) in \(\Sp^{\Lambda'}\) vanishes locally. By (24)
it comes from local \(H^2(B')\). In (23), \(H^3(\langle
g\rangle,W)=0\): anti-invariant weights vanish at a fixed
vertex, hence are integral, and are all in \((g-1)V_e^*\).
Therefore the preimage comes from \(H^2(E\otimes\epsilon)\),
with coordinates \(w_i\in\mathbb F_2\) on the swapped pairs.
On the four-set formed by pairs \(i,j\), \(F^*\) gives exactly
\((w_i+w_j)\ell_X\), where \(\ell_X\) is the nonzero matching
coordinate functional modulo 2. Cross edges are free orbits
and norms contribute zero. Nonzero coordinates of \(\alpha\)
would force \(w_i+w_j=1\) for every \(i\ne j\), impossible by
adding the three equations on a triangle. Thus the one global
quotient class detects every indicated involution, including
\(n=2t+2\) in Weber 4.3.8(c).

\subsection{The small case and the simultaneous selection}

The case \(n=6,t=2\) uses \(\beta'=(2^2,1^2)\).
Label vertices \(0,\ldots,5\). The six pivot edges
\(01,02,12,03,04,05\) map under \(D\) to a basis of \(V_e\).
For each of the nine other edges subtract its unique pivot
lift; order these nine basis vectors lexicographically.
If \(P_i\) is the induced action of the \(i\)-th adjacent
transposition on \(B_6\), the dual-twist action is \(-P_i^t\).
The following mod-4 cocycle values are a finite exact certificate:
\[
\begin{pmatrix}
0&0&0&1&3&1&3&3&3\\
0&0&0&0&0&0&3&1&3\\
0&2&0&3&2&0&2&0&0\\
0&0&2&0&0&2&1&0&0\\
2&0&0&2&0&0&0&0&1
\end{pmatrix}.
\]
Applying the action matrices to the Coxeter square, braid and
commutation relations gives zero in all 135 scalar rows.
For \(g=s_0s_2\) the Bockstein representative
\((1+g)z(g)/4=(0,0,0,-1,1,1,1,1,2)\) is invariant.
The norm matrix modulo 2 has rank 4, rising to 5 upon adjoining
that vector, so it is not an integral norm. The reproduction
checker constructs the basis and verifies every relation, without
assuming the cohomology formula. Together with the preceding
proofs, this gives the specialty assertions of Weber 4.3.5
and 4.3.8(a)--(c).

To prove Theorem~\ref{thm:pure}, for \(n\ge5\) select only shapes
with nonempty assigned ranges:
\[
\begin{array}{c|l}
(n)&t\ \text{odd, parity class}\\
\beta'&t\ \text{even},\ f\ge3\\
\beta&t\ \text{even},\ f=0\\
\theta&t\ \text{even},\ f=1\\
\Lambda'&t\ \text{even},\ f=2,\ n\ge10 .
\end{array}
\]
For \(n=6\) use the explicit \(\beta'\) class instead.
A selected nontrivial constituent has dimension greater than
one and is faithful for \(n\ge5\). Small \(n=4\) uses
\((4),(2,2),(1^4),(3,1)\); \(n=3\) uses trivial, sign and
standard; \(n=2\) trivial and sign; \(n=1\) trivial.
The \(p=3\) sign class in the small cases follows from
inversion on \(A_3\) (or the hook table). Standard may carry
zero class when used for faithfulness.
Append the at most two odd path choices per prime from
Section~\ref{sec:paths}, deduplicating partitions. On each shape
sum the assigned prime-primary classes; at a cyclic subgroup of
order \(p\) all other components restrict to zero. Each dyadic
shape has one class working for all its assigned counts.
The extension criterion from Section~\ref{sec:bieberbach}
proves torsion-freeness and faithfulness, while rational
multiplicity-freeness and exactly one trivial constituent give
finite outer automorphism group and \(b_1=1\).

The dyadic portion before deduplication for \(n\ge7\) has rank
\[
 1+\frac{n(n-3)}2+
 \begin{cases}
 n(n-3)/2,&n\equiv0\bmod4,\\
 n(n-2)(n-4)/3,&n\equiv1\bmod4,\\
 n(n-1)(n-4)(n-5)/12,&n\equiv2\bmod4,\\
 0,&n\equiv3\bmod4 .
 \end{cases}
\]
These dimensions follow from the hook formula. Its polynomial
overhead leaves unchanged the bound and limsup base of the
odd-path construction (the three-bulk-row constituent on
\(n=3p-3\) remains after deduplication). Thus this is a
specified pure-Specht realization, not a dimension-minimization
result.

\subsection{The remaining two-row-plus-column nonvanishing family}

For \(m\ge1\) and \(q\ge0\), Weber's 2009 Conjecture 6.9 and
2011 Conjecture 4.3.7 concern nonzero 2-primary second integral
cohomology of \(\lambda=(2m,2,1^q)\). For \(q=0\), use (22).
For odd \(q\), induce \(\eta=(2m,1^{q+1})\) from degree one
less; the principal-block induction filtration is
\[
 0\to\Sp^\lambda_{\Z_2}\to I\to
             \Sp^{(2m+1,1^{q+1})}_{\Z_2}\to0 .
\]
The principal corners and order follow from integral one-box
branching (in increasing lexicographic order). The adjacent
transfer scalar gcd of \(\eta\) is odd, so \(H^1(I)=0\)
by Shapiro, whereas the quotient's scalar gcd has 2-part
2. Hence \(C_2\) injects into \(H^2(\Sp^\lambda_{\Z_2})\).
For even \(q\ge2\), restrict
\(\mu=(2m,2,1^{q+1})\) from the next odd degree; the principal
sequence is
\[
 0\to\Sp^{(2m,1^{q+2})}_{\Z_2}\to H\to
             \Sp^\lambda_{\Z_2}\to0 .
\]
The left hook has zero 2-primary \(H^2\), the odd-index
restriction injects the nonzero class just established for
\(\mu\), and the quotient map preserves its nonvanishing.
This proves the historical nonvanishing statements, without
claiming a full computation of their orders.

\section{Simultaneous harmonic shadows in two and three rows}\label{sec:harmonic}

We now determine integral prime-power groups rather than only the
odd-field dimensions of the classical James and pointed classifications
\cite{DG,Jolliffe}. The simultaneous shadow criterion below is
essential for integral exponents. Write \(v_p(0)=+\infty\).

\begin{theorem}[Two-row formula]\label{thm:two-row}
Let \(a\ge b\ge1\). Put \(v=v_p(a+1)\), \(h=\lfloor\log_p b\rfloor\)
and \(P_p=1\) if \(h>v\) and \(0\le b-p^h<p^v\), and zero otherwise.
Set \(Q=0\) for even \(a\) or \(a=1\); otherwise \(Q=1\) precisely if
\[
 (a\equiv1\bmod4,\ b<2^{v_2(a-1)})
 \quad\text{or}\quad
 (a\equiv3\bmod4,\ b<2^{v_2(a+1)}).
\]
Then
\[
 H^2(\Sym_{a+b},\Sp^{(a,b)}_\Z)
 =C_2^{P_2+Q}\oplus\bigoplus_{p\ \mathrm{odd}} C_p^{P_p}.
\]
\end{theorem}

\begin{proof}
Let \(D_j\) be the deletion shadow on \(b\)-subsets to \(j\)-subsets,
\(0\le j<b\). Bier's integral basis on \(k\)-subsets, \(k\le b\),
consists of the inclusion vectors \(\phi_{s,k}e_T\) for standard
\(s\)-subsets \(T=\{t_1<\cdots<t_s\}\), \(t_i\ge2i\), \(s\le k\).
Use the dual basis to prescribe a source vector \(f\).
If \(D_jf=c_j\one\), evaluation on the basis gives
\[
 \binom{b-s}{j-s}\langle f,\phi_{s,b}e_T\rangle
 =\binom{a+b-s}{j-s}c_j.
\]
At \(s=j\) the dual coordinate is \(c_j\). Conversely, prescribe
these dual coordinates and arbitrary top coordinates; the equations
then suffice over any coefficient ring because the test vectors
form a basis. For \(x_r=c_{b-r}\), the exact joint scalar system is
\begin{equation}\label{eq:binary-scalar}
 \binom rt x_r=\binom{a+r}{r-t}x_t,\qquad 1\le t<r\le b .
\end{equation}
The rational kernel is spanned by \(c_r^0=\binom{a+r}r\).
Primitivity of the stacked James image (Lemma~\ref{lem:scalar})
and its coefficient Bockstein show that the nonunit Smith factors
of this relation matrix give \(H^1(G,A)\), where \(A\) is the
actual stacked image. Indeed the integral invariant line reduces
to the free Smith coordinate, and the other kernel coordinates
modulo \(p^e\) give its \(p^e\)-torsion. Permutation Shapiro gives
\(H^1(G,M)=0\), so this embeds in \(H^2(G,\Sp)\) with quotient
the image in \(H^2(G,M)\). That quotient has only 2-primary part.

Here is the integral scalar calculation. Put \(v_r=v_p(c_r^0)\)
and \(w_{rt}=v_r+v_p\binom rt=v_t+v_p\binom{a+r}{r-t}\).
By rescaling columns and rows by units the relation rows become
\[
 p^{w_{rt}-v_r}e_r-p^{w_{rt}-v_t}e_t .
\]
An \(s\)-minor is nonzero only for an \(s\)-edge forest with
exactly one root column omitted in each nontrivial component;
then the incidence determinant is \(\pm1\), by leaf elimination.
Its valuation is the sum of edge weights minus the sum of selected
vertex weights. Equivalently process edges by increasing \(w\);
a merge of components rooted at the minimum-birth vertices
\(r,t\), \(v_r\le v_t\), contributes a Smith valuation \(w-v_t\).
For a proof replace a new edge by the difference of its two
component roots: the previous tree path rows multiplied by
\(p^{w-w_{\rm old}}\) telescope integrally. A unimodular basis
change isolates the younger root's pivot; future rows use only
surviving roots. Cycle rows become zero.

We spell out the Kummer analysis of these lifetimes. The vertex
birth \(v_r\) counts carries in \(a+r\). A digit subpower
\(p^j\) of \(r\) has unit binomial edge to \(r\), so costs
the birth of \(r\). For \(j<v\) the consecutive powers
\(p^j,p^{j+1}\) join at the birth of the former (the trailing
\(v\) digits of \(a\) are \(p-1\)); if \(v>h\) this
already joins all powers at birth. If \(v\le h\), the vertex
\(p^v\) has birth zero. For \(v<j\le h\) and
\(p^j+p^v\le b\), the combined index has the same carry
count as \(p^j\) and joins both at that birth, using unit
digit edges. Thus all powers except possibly the highest are
joined at birth; every nonpower below \(p^h\) joins by a
digit subpower. The highest power \(R=p^h\) is exceptional
exactly if \(h>v,b-R<p^v\). In this case every smaller
neighbor has \(\binom Rt\) divisible by \(p\); every larger
neighbor \(R+s\) has a separate lower carry chain raising
its birth by at least one. On the other hand the edge to
\(p^{h-1}\) has delay one, and nonpowers above \(R\)
join at birth by a lower digit power. Hence precisely one
positive lifetime, equal to one, occurs in the pointed case.
This proves the scalar \(C_p^{P_p}\) at every prime.

For the additional dyadic quotient, Shapiro identifies the
potential image in \(H^2(G,M)\) with the two parity characters
\(x,y\) of the \(b\)-set and its \(a\)-element complement
(omit a character for a singleton). On a fixed target in
a transposition restriction, the two types of fixed preimages
give the necessary conditions modulo 2
\[
 x\binom{a+r}{r}=0\quad(r<b),\qquad
 x\binom{a+r-2}{r-2}+y\binom{a+r-2}{r}=0\quad(1\le r\le b).
\]
The inside-target test is needed only when that target has
at least two entries. Taking \(r=1,2\), with missing cases
omitted, then applying Lucas's theorem shows: even \(a\)
forces zero; odd \(a\ge3\) permits only \((0,1)\) when
\(a\equiv1\bmod4\) and \(b<2^{v_2(a-1)}\), or \((1,1)\)
when \(a\equiv3\bmod4\) and \(b<2^{v_2(a+1)}\).
Indeed the \(x=0\) condition is that every
\(\binom{a+r-2}r\) be even, first failure the lowest
nonzero bit of \(a-1\); for \(x=y=1\) Pascal's formula
reduces the condition to the parity of \(\binom{a+r}r\),
first failure the lowest available carry-free bit of \(a\).
For \(a=b=1\) neither stabilizer has a parity character.
These conditions are sufficient with an actual order-two lift.
For \(a\equiv1\bmod4\) use the mod-2 cocycle assigning the sign
of the sorted complement bijection; on adjacent transpositions
it is 1 exactly when both labels occur in the complement.
In the other case use global parity times the constant tuple.
The displayed parity conditions make every shadow zero (it
suffices to check adjacent generators). These are cocycles
in the actual reduced Specht by James, and their Bocksteins
map to the indicated nonzero permutation Shapiro classes.
Thus the extra quotient is precisely \(C_2^Q\), split by this
order-two lift, and the theorem follows.
\end{proof}

\begin{theorem}[A singleton third row]\label{thm:singleton}
Let \(a\ge b\ge1\), \(n=a+b+1\), and use \(v,h,P_p,Q\)
from Theorem~\ref{thm:two-row}. Set \(R=p^h\), \(g=\max(v-h,0)\),
\(\beta_0=v_p(b+1)\), \(C_r=\binom{a+1+r}{r+1}\),
\(\delta=\min_{1\le r\le b}v_p(C_r)\).
Define \(T_p\) as follows.
If \(P_p=0\), then \(T_p=C_{p^d}\) with
\(d=\min(\delta,\delta+\beta_0-g)\).
If \(P_p=1\), put \(d_R=a+1+R,\ d_{R-1}=b-R+1\) and
all other \(d_r=0\), and set
\[
 u=\min(1,\delta,\min_r v_p(d_r)),\quad
 w=\min(\delta+1,\min_{r<t}v_p(C_rd_t-C_td_r)).
\]
Then \(T_p=C_{p^u}\oplus C_{p^{w-u}}\). In both cases
\[
 H^2(\Sym_n,\Sp^{(a,b,1)}_\Z)_p
 \cong\begin{cases}
 T_p,&p\text{ odd},\\
 T_2\oplus C_2^{Q[b\text{ odd}]},&p=2 .
 \end{cases}
\]
\end{theorem}
\begin{proof}
Index tabloids by \((B,j)\), \(j\notin B,|B|=b\).
For each \(j\) the first-row shadows are the binary system
\eqref{eq:binary-scalar}. Let their common scalars be \(x_r\),
and let \(y\) be the scalar of the last merge \(U\).
A deletion from the \((b+1)\)-subset target to a set of size
\(b-r\) counts \(j\) outside and inside the prescribed set:
\begin{equation}\label{eq:singleton-scalar}
 (a+1+r)x_r+(b-r)x_{r+1}=C_r y,\quad 1\le r\le b .
\end{equation}
These equations are also sufficient. Lift the first shadows
independently at each singleton using the dual Bier basis on
\(a+b\) labels. The deficit in the last merge is killed by
all deletions to degrees below \(b\). That joint kernel is
generated over any coefficient ring by signed products of
\(b\) disjoint pair choices with an additional singleton.
Indeed its deletion to degree \(b\) is harmonic and generated
by integral binary polytabloid pair products, by primitive
James intersection and base change. Each such pair product
lifts by adjoining an unused label, available since \(n\ge2b+1\).
Subtract these lifts. For \(n\ge2b+2\) the remaining vector
is fully harmonic of degree \(b+1\), and expanding the last
pair of each polytabloid expresses it as a difference of the
same completed cubes. When \(n=2b+1\) there is no remainder:
the incidence basis at degree \(b+1\) is indexed by standard
sets of sizes at most \(b\), since complement and inclusion--
exclusion change the degree-\(b\) Bier basis by an integral
unitriangular matrix. All its dual evaluations vanish.
Each completed cube is the image under \(U\) of a harmonic
fixed-singleton vector, so it corrects the deficit without
changing the first shadows. The joint all-ring criterion follows.

The primitive simultaneous image and Bockstein now identify
its \(H^1\) with the nonunit Smith factors of
\eqref{eq:binary-scalar}--\eqref{eq:singleton-scalar}, whose
rational kernel is one line. If nonpointed, the binary formula
gives \(x_r=(c_r^0/G)z\) on every residue ring, where \(G\)
is their gcd, of valuation \(g\). Then the remaining rows are
\(((b+1)C_r/G,-C_r)\); the coefficients are integral by
\eqref{eq:singleton-scalar} and the binomial identity, without
assuming \(G\mid b+1\). The rank-one Smith valuation is
\(\min(\delta,\delta+\beta_0-g)\).
If pointed, the graph proof gives more explicitly
\(x_r=c_r^0 z\) for \(r\ne R\), \(x_R=c_R^0z+t\),
with \(pt=0\): paths at each nonexceptional vertex birth
connect to \(p^v\) of birth zero, and the lowest incident
edge at \(R\) imposes precisely \(pt=0\). Thus replacing
\(y\) by \((b+1)z-y\) leaves a free coordinate and the
two-column matrix with rows \((0,p),(C_r,d_r)\).
Its first and second determinantal divisors give exactly
\(u,w\) above.

At odd primes the permutation cohomology in degree two
is zero. At 2 the candidate Shapiro parity classes are the
same as in the two-row proof, by fixing \(j\). The last merge
on a fixed target tests \((b+1)y_0\) for an outside transposition
and \((b-1)x_0\) for an inside transposition, where \(x_0,y_0\)
denote the two parity characters. Hence the nonzero candidate
requires \(b\) odd. The same cocycles (sorted first-row parity
or global parity times the constant) have all first shadows
zero, and their last shadow vanishes: the only nonzero sum
is a multiple of \(b+1\). Bockstein gives an actual order-two
lift, so the extension splits. These arguments include
the singleton and all-singleton boundary, with nonexistent
stabilizer characters omitted.
\end{proof}

The theorem is specific to one singleton in the third row:
for larger third rows all deletion deficits must be solved
simultaneously. It does not assert such harmonic completion
for every three-row shape or universal constant replication
in disjoint colored designs.

\section{Integral computation in fixed cohomological degree}\label{sec:fixeddegree}

The arithmetic formulas above avoid large tabloid enumeration,
but do not by themselves yield a general scalar completion
theorem. A different construction gives an exact algorithm for
all partitions. We use the established characteristic-free
Boltje--Hartmann and Santana--Yudin permutation resolution
\cite{BH,SY}, not a proposed resolution inferred from dimensions.

\begin{theorem}[Uniform fixed-degree computation]\label{thm:fixeddegree}
For fixed \(j\ge1\) and an arbitrary partition \(\lambda\vdash n\),
all integral invariant factors of \(H^j(\Sym_n,\Sp^\lambda_\Z)\)
are deterministically computable in polynomial bit complexity in
\(n\), without prime factorization and without fixing the number of
rows. The same holds for finite residue coefficients, polynomial
also in the bitlength of the modulus. The degree is fixed; this is
not a uniform polynomial-in-\(j\) or polynomial-in-\(\log n\)
assertion.
\end{theorem}

\subsection{A strict marked cochain model}

Pad all profiles \(\rho\) by zeros to \(d\) rows. Let
\(\mathcal G_\rho\) be the action groupoid on color words of
profile \(\rho\). Its normalized \(q\)-cochains over a coefficient
ring \(R\) take values on \((U;g_1,\ldots,g_q)\), a starting
word and chronological global arrow sequence. These are precisely
group bar cochains with the dual permutation coefficient.
For \(\alpha\le\rho\) define \(\tau_\alpha^\rho\) by summing
a local cochain over each initial marked subset of profile
\(\alpha\), tracking its labels through every arrow and identifying
each tracked subset with its consecutive numerical labels in
increasing order. This sorts by numeric labels, not colors.
Tracking commutes with every face and degeneracy, including
the deletion of the first vertex (a bijection of mark choices).
For nested profiles,
\[
 \tau_\gamma^\rho\tau_\alpha^\gamma
 =b(\rho,\gamma,\alpha)\tau_\alpha^\rho,\qquad
 b(\rho,\gamma,\alpha)=\prod_i
       \binom{\rho_i-\alpha_i}{\gamma_i-\alpha_i}.
\]
It counts larger marks containing a given smaller mark.

For a cutoff \(K\), form the finite presentation
\[
 \mathcal{D}_\rho^*=
 \bigoplus_{\substack{\alpha\le\rho\\|\alpha|\le K}}
 C^*(\mathcal G_\alpha;R)\ \Big/
 \bigl([\gamma,\tau_\alpha^\gamma f]
       -b(\rho,\gamma,\alpha)[\alpha,f]\bigr) .
                                                              \tag{25}
\]
It maps to full cochains by \([\alpha,f]\mapsto\tau_\alpha^\rho f\).
No independence assertion about arbitrary local cochains is needed.

An actual permutation incidence map from profile \(\mu\) to
\(\rho\), with nonnegative contingency matrix \(A\) (row sums
\(\rho\), column sums \(\mu\)), induces a strict cochain map
\[
 T_A[\alpha,f]=
 \sum_{\substack{F\le A\\\mathrm{row}(F)=\alpha}}
 N(A-F)[\mathrm{col}(F),F_F^* f],\qquad
 N(C)=\prod_i\binom{\sum_j C_{ji}}{(C_{ji})_j}.                \tag{26}
\]
Here \(F_F^*\) is the local actual dual incidence map.
To verify it, fix an initial input word, a marked subset and
its output colors; the local table is \(F\), and the complement
has \(N(A-F)\) possible assignments. Subsequent words are
determined by the same arrow sequence. Numeric sorting ensures
the two restricted arrow sequences agree.

To check the relations in (25), fix a smaller mark and
local table \(C\) of profile \(\alpha\). Count full output
assignments and a larger containing mark of profile \(\gamma\).
Choosing the assignment first gives \(N(A-C)b(\rho,\gamma,\alpha)\);
choosing the larger mark first and then assigning the two
complements gives
\[
 \sum_{\substack{C\le B\le A\\\mathrm{row}(B)=\gamma}}
 N(A-B)N(B-C)b(\mu,\mathrm{col}(B),\mathrm{col}(C)).
\]
These integers are equal, as they count the same labeled
choices. This proves descent through all relations. For
composition, fix the smaller mark and its final output
assignment. The two expansions count the same full final
and intermediate colorings, whether one chooses their local
subtables and then both complements, or chooses the full
composite contingency and then its intermediate coloring.
Thus (26) respects all three-dimensional contingency composition
coefficients already on summand generators before quotient.
In particular the resolution's alternating composition
identities hold as actual maps, not just after taking cohomology.

\subsection{Base retract and essential weights}

The base word has consecutive color intervals and stabilizer
\(H_\rho=\prod_i\Sym_{\rho_i}\). The increasing within-color
transporter \(q_U\) sends the base word to \(U\).
Retraction of a groupoid arrow is \(q_{gU}^{-1}gq_U\).
The inclusion and retraction give \(ir\to\operatorname{Id}\)
by the transporter arrows, hence a cochain homotopy by the
usual alternating prism.
This homotopy commutes with every marked subset sum: pull a
tracked subset back via \(q_U\) at each base vertex. Its
local word at these vertices has consecutive color intervals;
the induced transporter at insertion is exactly the local
increasing within-color transporter. All preceding arrows
are the corresponding local retractions, all following
arrows are the original restricted arrows. Thus each prism
term, with sign and multiplicity, restricts to the local
prism term. The inclusion and retraction themselves commute
with marked sums by the same bijection. They descend through
(25). We do not require these base retractions to commute
with the horizontal incidence maps: the full colored model
(25) already has those strict maps.

On base rowwise groups let \(\mathrm{res}_\beta^\rho\)
fix all positions above \(\beta_i\) in each row. Direct
subset counting gives the cochain identity
\[
 \mathrm{res}_\beta^\rho\tau_\alpha^\rho f=
 \sum_{\gamma\le\alpha,\beta}
 \prod_i\binom{\rho_i-\beta_i}{\alpha_i-\gamma_i}
 \tau_\gamma^\beta\mathrm{res}_\gamma^\alpha f .
\]
The selected active positions occur first, followed by
selected fixed positions, so no additional conjugations
appear. Put
\[
 E_\alpha=\bigcap_{i:\alpha_i>0}
 \ker\bigl(\mathrm{res}_{\alpha-e_i}^\alpha\bigr).
\]
On \(E_\alpha\) the displayed sum has only the term
\(\alpha\le\beta\), with coefficient one.
Eliminating restrictions in increasing total profile size
therefore gives a direct chain decomposition
\(C^*(H_\rho;R)=\bigoplus_{\alpha\le\rho}\tau_\alpha^\rho E_\alpha\).
At each step the residual restriction is zero on every
smaller profile, so belongs to the corresponding \(E_\alpha\);
a smallest occupied profile proves uniqueness.
In the formal base quotient (25) write each local cochain
using this decomposition, eliminating duplicates with
coefficient one. There are no additional relations:
the map to the resulting direct sum respects every nested
relation by
\[
 b(\gamma,\beta,\alpha)b(\rho,\gamma,\alpha)
 =b(\rho,\gamma,\beta)b(\rho,\beta,\alpha).
\]
Thus (25) is vertically homotopy equivalent to precisely
the sum of \(E_\alpha\) with \(|\alpha|\le K\).

Let \(Q_\alpha\) be the integral normalized product bar
chain complex modulo the sum of all row-decreased subgroup
complexes. The sum is spanned by a subset of the bar basis,
so the quotient is degreewise free, and \(E_\alpha=
\Hom_\Z(Q_\alpha,R)\). Natural Eilenberg--Zilber maps and
homotopies descend to this quotient because they preserve
each row-decreased subcomplex. Consequently
\[
 Q_\alpha\simeq\bigotimes_i Q_{\alpha_i},
 \quad Q_a=C_*(B\Sym_a)/C_*(B\Sym_{a-1}),\quad
 Q_0=C_*(B\Sym_0).
\]
By Nakaoka integral homological stability \cite{Nakaoka},
the relative homology \(H_q(Q_a)\) vanishes for
\(q<\lceil a/2\rceil\) when \(a>0\). Its positive homology
is finite. The integral chain K\"unneth formula (Tor
raises degree by one) now gives
\(H_q(Q_\alpha)=0\) for \(q<\sum_i\lceil\alpha_i/2\rceil\).
The universal coefficient sequence proves vanishing of
\(H^q(E_\alpha;R)\) for \(q<\lceil|\alpha|/2\rceil\);
for integral coefficients and \(\alpha\ne0\) it proves
vanishing already when \(q-1<\lceil|\alpha|/2\rceil\),
since positive homology is finite and \(H_0=0\).
Thus the cutoff \(K=2j-2\) for integral coefficients and
\(K=2j\) for arbitrary \(R\) gives vertical isomorphisms
through degree \(j\) and an injection in degree \(j+1\)
(the base inclusion is a chain direct summand).
The total mapping-cone filtration for a first-quadrant
resolution consequently gives an isomorphism through
total degree \(j\). There is no uncomputed higher correction
to horizontal maps.

\subsection{Monic root words compress the resolution}

The co-Specht permutation resolution of \cite{BH,SY}
has degree-\(k\) summands indexed by chains of \(k\)
strict upward monotone contingencies, with a terminal
permutation module. Its internal differential merges
two consecutive arrows by actual contingency composition
times the alternating sign, identity on terminal module;
the last face deletes the final arrow using its actual
dual incidence map. It augments onto the integral
co-Specht lattice, and is universally exact.

A root letter \((b\to a,r)\), \(a<b,\ r>0\), moves
\(r\) distinct labels from donor \(b\) into receiver \(a\).
Order roots by increasing donor then increasing receiver.
A normal word uses strictly increasing roots.
Each upward contingency has exactly one such word with
coefficient one: move the labels specified by its entries
in chronological root order. Donors processed earlier
cannot move received labels again; each final assignment
determines all move choices uniquely. The converse is
immediate. We need the following exact rewrites of
two letters. Same roots combine with coefficient
\(\binom{r+s}{r}\); same donor with distinct receivers
commutes with coefficient one. Different donors commute
unless the first receiver is the second donor in
decreasing donor order. In that case the composite
\((b\to d,r),(d\to c,s)\), \(c<d<b\), equals the sum
of normal words
\[
 (d\to c,s-t),(b\to c,t),(b\to d,r-t),
 \quad \max(0,s-\rho_d)\le t\le\min(r,s),
\]
omitting zero letters. The number \(t\) counts the
arrivals moved again; a final assignment determines
both original chosen subsets, hence each coefficient
is one. Every term is feasible. A nonnormal composition
strictly decreases the word order given successively
by total transferred mass, length, then lexicographic
root order (with counts). This order is well-founded
and preserved by adjoining common valid prefixes and
suffixes. Rewriting terminates and the final combination
is unique because the distinct contingency maps form a basis.
These are elementary divided-transfer relations, consistent
with the classical PBW presentations \cite{DotyGiaquinto}.

Represent each resolution chain as a concatenated root
word with cuts at its arrow boundaries. Every nonincreasing
adjacency must be cut. In a word having an increasing
adjacency, toggle the cut at its first increasing adjacency.
This pairs a higher and lower summand of identical terminal
module with differential coefficient \(\pm\operatorname{Id}\):
the merge of the two neighboring normal blocks is normal.
No other term contaminates the coefficient, since a
different normal merge removes another cut, a nonnormal
merge decreases the word and the last deletion decreases
mass. Reverse these matched edges. No directed cycle is
possible: word order never increases, and at a fixed word
the number of other normal cuts declines on every unmatched
edge, whereas reversal only adds the selected cut.
The unmatched critical words have all adjacencies
nonincreasing, so every block is a single letter.

For clarity this argument gives an integral equivariant
chain cancellation: an invertible block \(u\) of a
differential matrix replaces the remaining block \(c\)
by \(c-bu^{-1}a\), isolates an exact two-term summand,
and the chain condition makes adjoining maps into and
out of it zero. No correction to another matched identity
can occur, since that would produce a directed cycle
with its reverse edge. Thus cancel every pair, obtaining
the exact critical resolution and its unchanged augmentation.
The resulting differential is the sum of alternating
gradient paths, with factors \(-u^{-1}\) on reversed edges.
All cancellations are over \(\Z[\Sym_n]\), not just after
passing to a field.

\subsection{Complexity and invariant factors}

There are at most \((nd^2)^k\) critical degree-\(k\)
words. A critical source with \(k\) letters uses at most
\(2k\) rows. Along every gradient path all rows used
remain among those endpoints, because the only new root
in a rewrite joins two existing endpoints. Each normal
block has at most \(\binom{2k}{2}\) letters, amounts
are at most \(n\), and there are at most \(k\) blocks.
Hence for fixed \(k\) the reachable gradient graph has
polynomial size, even if \(d\) grows. Internal compositions
are computed by enumerating the three-dimensional
contingency table on these active rows (polynomially many
entries and possibilities for fixed \(k\)); outside them
entries are forced diagonal. Accumulate maps as linear
combinations of active contingencies by DAG dynamic
programming. Their number is polynomial, and all coefficients
have polynomial bitlength: original multinomial factors
are bounded by powers of \(n!\), and both path length and
logarithm of the number of paths are polynomial.
This computes genuine critical differentials, not just
a count of critical terms.

Dualize, apply (25)--(26) termwise, and totalize through
degree \(j+1\). Its local supports have bounded size \(K\),
and there are polynomially many profiles and subtables
of such size (at most \(\binom{d+K}{K}\) profiles,
and \(d^{O(K)}\) subtables). Local groups and simplices
are bounded constants. All relation and map presentations
have polynomial dimensions and coefficient bitlength.
For a differential represented by \(M\) with target
relation matrix \(B\), lift its kernel to the generator
lattice by projecting \(\ker[M,-B]\); divide by the
source relation lattice and image of the preceding
differential. Standard integer Hermite and Smith algorithms
compute this quotient exactly. Add modulus relations for
finite residues. This proves Theorem~\ref{thm:fixeddegree},
including actual integral torsion and extensions.

We stress the restriction-map scope. The model transfers
actual equivariant maps between permutation terms and
their complexes, and computes the resulting cohomology
maps. It does not infer a polynomial algorithm for general
cyclic restriction from ranks: restriction to a prime-order
subgroup can have a very large target, and replacing that
target by centralizer invariants can lose boundaries.

\section{Dual Specht cohomology and the odd onset}\label{sec:dual}

Write \(D^\lambda=(\Sp^\lambda_\Z)^*\cong
\Sp^{\nu}_\Z\otimes\epsilon\), where \(\nu=\lambda'\), and let
\(b=n-\lambda_1=n-\ell(\nu)\). The distinction between dual
and ordinary Spechts is important: the latter have unbounded
\(H^1(\Sym_n,\Sp^{(n-1,1)}_\Z)=C_n\).

\begin{theorem}[Uniform dual-Specht arithmetic]\label{thm:dual}
For every fixed \(j\ge1\) there is a uniform annihilator
\[
 ((3(j+1)+5)!)^{j+1}
\]
of \(H^j(\Sym_n,D^\lambda)\), independent of \(n,\lambda\).
Its full invariant factors are computable in polynomial bit
complexity in \(n\) for fixed \(j\). For odd \(p\),
\[
 H^j(\Sym_n,D^\lambda)_p=0
 \quad\text{if }p>j+1\text{ or }
 b>p\left\lfloor\frac{j-1}{p-2}\right\rfloor .
                                                               \tag{27}
\]
The sharp universal annihilators in degrees one and two are
2 and 12 respectively. We do not assert sharp dyadic exponents
in higher degree.
\end{theorem}

We explain the uniform computation and the substantially
sharper odd-support theorem. Apply the integral permutation
coresolution of Section~\ref{sec:fixeddegree} to \(\nu\),
twisted by sign. By Shapiro its vertical terms are sign
cohomology of products of symmetric groups. In positive
degree \(q\), sign cohomology of \(\Sym_m\) is killed by
\(p^{\lfloor\log_p m\rfloor}\) at \(p\).
For \(m=p^k\), the subgroup
\(\Sym_{p^{k-1}}^p\rtimes C_p\) has \(p\)-unit index.
Restriction to the base followed by corestriction
multiplies by \(p\); induction, integral homological
K\"unneth (including sign coinvariants in degree zero)
and dual UCT give the bound. For general \(m\), partition
into blocks of sizes its base-\(p\) digit expansion; the
resulting Young subgroup has \(p\)-unit index and the
same proof applies.

A degree-uniform bound, independent of \(m\), follows
from alternating-group homological stability
\cite{RWW}: for \(m\ge3q+6\), inclusion
\(A_{m-2}\to A_m\) is a homology isomorphism through
degree \(q\). Comparing the split index-two extensions
by the same transposition gives sign-cohomological stability
through degree \(q\). One may choose the transposition
on two disjoint unused labels in the larger group:
conjugation by it is inner on the whole group but acts
by minus one on the sign coefficient and trivially on
the smaller group. Thus restriction between the stable
groups is zero after multiplication by 2, so the stable
positive-degree group is killed by 2. At smaller \(m\)
the group order bounds the exponent. K\"unneth and UCT
give one common bound \((3(j+1)+5)!\) through degree
\(j+1\) for all Young products (degree zero may have
sign coinvariants of order 2, covered by the same bound).
A spectral filtration with at most \(j+1\) factors gives
the stated uniform annihilator.

For the exact computation with sign, odd coefficients
can use (27), proved below: the first-row tail of \(\lambda\)
is bounded in fixed degree. The following sign-layer construction deals
with the remaining dyadic coefficients without any fixed
row assumption. Work modulo \(2^e\). On the underlying
ordinary groupoid arrays sign changes only the initial face
of the bar differential. Exactly
\[
 \epsilon(g)=\prod_{\{i,k\}}(1-2 B_g(i,k)),
\]
where \(B_g\) is the inversion indicator for the relative
order of the pair. Modulo \(2^e\) only products of fewer
than \(e\) distinct pairs matter. Use symbols
\([\alpha,f]_s\), \(0\le s<e,|\alpha|\le K+2s\), representing
\(2^s\tau_\alpha^\rho f\), with the ordinary nested relations
at each level, \(2[\alpha,f]_s=[\alpha,f]_{s+1}\) and top
level killed by 2. Horizontal incidence maps remain (26).
To correct the first face, pull the mark back along the
first arrow, select \(r\) distinct inversion pairs,
take their union with this mark, and sum the local
restricted face times their inversion indicators at level
\(s+r\) with sign \((-1)^r\). The union grows by at most
\(2r\). Enlarged-mark relations descend by counting
extra mark labels inside the smaller union and outside,
then using Vandermonde for the completion coefficient.
The initial face identity holds already in the presentation:
the orientation flip of a tracked pair under composed
arrows is \(B+B'-2BB'\), so each pair contributes
\((1-2B)(1-2B')\); grouping terms by their unions and
levels proves cancellation without assuming injectivity
of the presented model. Horizontal strictness follows
by the same subtable count, since inversion flags are
independent of color. Thus this is a genuine sign-twisted
complex.

Filter by levels. The ordinary sorted-transporter
prism preserves levels and all relations. On base,
essential weight \(\alpha\) first appears at
\(s_\alpha=\max(0,\lceil(|\alpha|-K)/2\rceil)\);
cross-level relations give the free cochain group
\(E_\alpha\) modulo \(2^{e-s_\alpha}\).
Its level-\(s\) associated graded is \(E_\alpha\) mod 2
if \(s\ge s_\alpha\), zero otherwise. The correction
strictly raises levels, so comparison with actual
cochains on every associated graded is exactly the
ordinary marked comparison through degree \(j\), with
\(K=2j\). The filtration is finite; total comparison
therefore holds. This proves polynomial computation for
fixed \(e,j\), including actual transfers. At odd primes the bound on \(b\) instead allows the original
co-Specht \emph{resolution} at \(\lambda\), in negative
horizontal degrees: its length is at most \(b^2\), since
each strict upward arrow decreases \(\sum(i-1)\lambda_i\)
and initially this is at most \(b^2\). Shift the horizontal
degrees and use the ordinary marked model with cutoff
\(2(j+b^2+2)\), which computes the actual integral groups.
For dyadic recovery let \(2^L,2^{L'}\) be the uniform
annihilators in degrees \(j,j+1\). Reduction injects the
integral primary group into mod \(2^L\), and its image
equals the image of the strict reduction map from
mod \(2^{L+L'}\): the connecting homomorphism of the latter
reduction is \(2^{L'}\) times the larger-modulus connecting
homomorphism, hence zero. This uses actual maps, not just
orders. The sign-layer presentations respect reduction
and multiplication-by-two by dropping or shifting levels,
so this image is computed by integer lattice methods.
For the trivial signed Specht (\(\nu=(1^n)\)), ordinary
homological stability bounds the exponent as well.
UCT also yields all residue-ring group types from the
integral groups in consecutive degrees.

At 2, the sign homology of a nontrivial symmetric group
in degree zero is \(C_2\), and in degree one is zero:
use the alternating index-two extension, whose alternating
abelianization has no 2-part, and cyclic sign homology.
K\"unneth gives \(H^1\) sign cohomology \(C_2\) and
\(H^2=C_2^{r-1}\) for a Young group with \(r\) nontrivial
rows. Thus the spectral filtration bounds dual-Specht
\(H^1\) by 2 and \(H^2_2\) by 4. In degree one, the
coefficient Bockstein and James invariant criterion give
\(C_2\) iff \(\nu\) is 2-James and \(\nu\ne(1^n)\),
otherwise zero. In degree two an exact multiplicity
formula uses \(F=\Sp^\nu_{\mathbb F_2}\),
\(h=\dim H^1(G,F)\), \(a=\dim H^1(G,D^\lambda)/2\),
and \(c=\operatorname{rank}(\bar\beta_{\rm ord}+
w_1\smile-)\) on \(H^1(G,F)\), with \(w_1\) parity and
\(\bar\beta_{\rm ord}\) the ordinary reduced Bockstein.
The signed reduced Bockstein is this sum because the
twisted first face differs by minus twice the parity
times the remaining cochain. The integral coefficient
sequence and exponent bound then give exactly
\(C_2^c\oplus C_4^{h-a-c}\): reduction on the
order-two subgroup kills precisely the doubles of
order-four factors.

Here is an analytic sharp witness for order four, not
a table inference. Use the edge sequence (21) with
\(n=5\), twist by sign, and put \(v=\one\).
The sign \(H^1(V)\to H^1(\mathbb F_2)\) is an
isomorphism (five is odd), so \(H^1(V_e)=C_2\),
\(H^2(V_e)_2=0\) in the twisted sequence.
The edge sign generator sends odd elements to minus
the all-edge sum, with incidence \(-4v\), a coboundary
from \(2v\in V_e\). Hence \(H^1(B\otimes\epsilon)=C_2\)
and \(H^2(B\otimes\epsilon)_2\) has order four by the
exact sequence and the two-row sign Shapiro group \(C_2\).
Untwisted, \(H^1(B)=C_2\) from the invariant incidence
\(4v\) in \(\Z(2v)\), and \(H^2(B)_2=C_2\) by (22).
Therefore mod-2 first cohomology has dimension two,
also in the twisted case. Since twisted integral
\(H^1=C_2\), Bockstein forces the order-four group
to have rank one, hence \(C_4\). This is
\(D^{(2,2,1)}\), establishing sharpness at 2.
The sign lattice of \(\Sym_3\) witnesses order 3
and (27) excludes other odd primes in degree two.
The least universal annihilator is thus 12 (not a
claim that one lattice has order 12).
 
\subsection{First odd-primary degree: exact classification}

\begin{theorem}[Odd-tail onset]\label{thm:onset}
Let \(p\) be odd, \(b>0\), \(T=\lceil b/p\rceil\).
All degrees below \(j=T(p-2)+1\) vanish at \(p\).
In degree \(j\), the primary group is \(C_p\) precisely
when the positive rows of \(\nu\) have the form
\[
 \nu_i=p t_i+f_i,\quad f_i\in\{0,1\},\quad
 \sum_i t_i=T,\quad f_i\ge f_{i+1},\quad
 t_{i+1}<p^{v_p(t_i+1)} ;
\]
otherwise it is zero. In particular (27) is sharp
at \(b=pT\), attained by \(\nu=(pT+1,1^s)\).
\end{theorem}
\begin{proof}
Work over \(\Z_{(p)}\). For the sign of \(\Sym_p\),
restriction to a Sylow \(C_p\) identifies the first
positive cohomology with the first normalizer-fixed
cyclic class. The multiplier \(a\in\mathbb F_p^\times\)
acts in degree \(2k\) by \(a^{\pm k}\) and in the
coefficient by its Legendre symbol. The first fixed
degree is \(p-1\); the class survives by Mackey
(normalizer terms \(p-1\), other intersections trivial).
Dually the first homology degree is \(p-2\), group \(C_p\),
and the cyclic inclusion maps onto it. Coinvariants vanish.
For \(m=pt+f\), \(0\le f<p\), restrict to
\((\Sym_p\wr\Sym_t)\times\Sym_f\) of \(p\)-unit index.
If \(f\ge2\) its last sign factor is acyclic.
For \(f=0,1\) the bottom base homology of \(\Sym_p^t\)
is \(C_p\) in degree \(t(p-2)\), and top block permutations
act trivially: the sign of exchanging two odd homological
degrees cancels the coefficient sign. The LHS edge
identifies this with the bottom wreath homology.
Let \(E=C_p^t\) be the chosen disjoint cycles. Its external
bottom product maps onto that class. In restriction of
wreath transfer to \(E\), any proper stabilizer contributes
zero, since restriction from an elementary abelian group
to a proper subgroup is split onto, its positive integral
cohomology is killed by \(p\), and transfer times restriction
is the index. There is exactly one \(E\)-fixed block
partition: moving a \(p\)-block nontrivially by an
individual \(p\)-cycle would move \(p^2\) labels, impossible.
Hence the external product detects the transfer class.
This proves the bottom sign cohomology \(C_p\) in
degree \(t(p-2)+1\) and vanishing below.

A Young product with allowable residues has bottom degree
\(U(p-2)+1\), \(U=\sum t_i>0\), by K\"unneth and UCT
and is detected by the corresponding product of all \(U\)
cycles. Each terminal upward profile \(\rho\) has excess
\(n-\ell(\rho)\ge b\), and for an allowable profile that
excess is at most \(pU\). Thus every nonzero vertical term
has \(q\ge U(p-2)+1\), \(U\ge\lceil b/p\rceil\).
This gives (27) and the first vertical degree.
In total degree \(j\), only initial horizontal degree
zero can contribute, and all higher outgoing differentials
have zero target. The desired group is exactly the kernel
of its first horizontal map.

For a root moving \(ph+\eta\) labels from row \(i\) to
earlier row \(a\), evaluate the target class at a fixed
target tabloid and its \(T\) whole \(p\)-cycles.
Proper stabilizer preimages contribute zero by the
elementary transfer just proved. Fixed preimages choose
\(h\) whole cycles from the \(t_a+h\) target cycles,
and optionally the unique singleton (\(\eta=1\) only
when \(f_a=0,f_i=1\)). There are no other fixed preimages.
Reordering whole cycles preserves the oriented bottom
product with coefficient sign (the two signs cancel),
so contributions are equal. The actual scalar, up to
a unit choice of orientation, is
\(\binom{t_a+h}h\bmod p\). In particular a singleton
move kills the kernel unless residues are nonincreasing.
For whole-cycle roots the first positive \(h\) with
nonzero coefficient is \(p^{v_p(t_a+1)}\) by Lucas.
Thus all such arrows vanish exactly under the stated
digit inequalities (adjacent inequalities suffice
because \(t_i\) is nonincreasing). Every monotone
contingency factors into normal root words with
coefficient one, so roots test the full first map.
This proves the theorem.
\end{proof}

\section{The next odd-primary degree at maximal tail}\label{sec:next}

The preceding theorem classifies the first possible degree
for every positive tail. We now treat the next degree on
the sharp boundary \(b=pT\). The spectral-sequence maps
here are essential: a multiplicity count of the first
two vertical rows alone cannot decide the result or
exclude an extension of order \(p^2\).

\begin{theorem}[Maximal-tail next degree]\label{thm:next}
Let \(p\) be any odd prime, \(T\ge1\), and \(b=n-\lambda_1=pT\).
Write \(d=T(p-2)\) and \(\nu=\lambda'\).
Then \(H^{d+2}(\Sym_n,D^\lambda)_p\) is elementary abelian.
If every positive row has \(\nu_i=p t_i+1\), let \(t\vdash T\)
be the quotient partition (omit zeros), and put
\[
 h(t)=\dim_{\mathbb F_p}H^1(\Sym_T,\Sp^t_{\mathbb F_p}).
\]
Its rank is \(h(t)+\varepsilon(t)\), where \(\varepsilon=1\)
exactly when \(t\) has at least two rows,
\(p\mid t_1,\ t_2<p^{v_p(t_1)}\), and
\((t_2,t_3,\ldots)\) is \(p\)-James.
If not all residues are one, its rank is one exactly
when the unique exceptional pair is adjacent with earlier
residue zero and later residue two, all other residues one,
and the quotient after transferring one label from the later
row into the earlier row is \(p\)-James. Otherwise its rank
is zero. The statement concerns the maximal tail only.
\end{theorem}

\subsection{The second signed Young row and its actual maps}

Use \(R=\Z_{(p)}\). Over this PID the free sign chain
complex of \(\Sym_p\) splits in the relevant degree range
into contractible pairs and its elementary bottom Moore
pair \([R\xleftarrow{p}R]\), in degrees \(a=p-2,a+1\).
This follows by splitting cycles and taking Smith bases
of boundaries in them. Choose identical pair projections
for identical factors.
On the tensor of \(U\) such pairs, normalize the basis
indexed by upper positions \(J\) by
\((-1)^{\sum_{i\in J}(i-1)}\). Differential becomes
\(p\) times contraction by the all-ones covector.
The bottom is \(C_p\); next homology is
\(A_U=\ker(\mathbb F_p^U\to\mathbb F_p)\).
Block permutations act by ordinary exterior permutations:
the odd-degree Koszul sign cancels the external block
sign, and the normalization gives the usual sign on
exchanging upper indices.
For the wreath subgroup of \(\Sym_{pt+f}\), in the next
homological degree the LHS terms are \(H_1(\Sym_t,C_p)=0\)
and \((A_t)_{\Sym_t}=0\) (transpositions negate the
spanning differences and 2 is a unit). Hence the next
homology of the full symmetric group vanishes by transfer.
For a Young product with \(r\) nontrivial block rows the
next homology is instead \(A_r\), by tensoring those
row Moore pairs. Its cohomological dual in degree
\(U(p-2)+2\) is \(\mathbb F_p^r/\mathbb F_p\one\).
Restriction to the elementary cycle product is identified
on this sector with repeating each row coordinate on
its cycles. Indeed the bottom row inclusion is a unit
on its Moore generator by the previous detection proof;
commuting with multiplication by \(p\) forces the same
coefficient on each upper generator. The map on next
homology is therefore the surjective row-sum map
\(A_U\to A_r\).

In the high tensor cochain sector write \(v=\sum_i e_i\).
Its differential is \(p\,v\wedge-\); a next-degree class
has \(v\wedge w\) with \(w\) carrying the row coordinates
\(\ell_i\), modulo constants. For a root moving \(ph\)
labels from \(i\) to \(a\), the actual first-row transfer is
\[
 B=\binom{t_a+h}h,\quad
 C=\binom{t_a+h-1}{h-1},\qquad
 \ell_a\longmapsto B\ell_a+C(\ell_i-\ell_a),
 \quad \ell_k\longmapsto B\ell_k\ (k\ne a).                \tag{28}
\]
Include a zero-block row only when it acquires blocks
(the undefined coefficient cancels when \(t_a=0\)).
This counts fixed preimages as above: each recipient
cycle was moved in \(C\) of the \(B\) choices.
The restriction detector is injective on the sector,
so these are the actual maps. Over \(\mathbb F_p\)
the bottom modular vertical degree is \(U(p-2)\),
with next row \(\mathbb F_p^r\) before the quotient
by constants, by UCT and the same Moore model.

When \(p\ge5\), on total degree \(d+2\) only profiles
with \(U=T\) contribute. Their excess forces every
original row to stay positive and every residue to be
one. The only possible integral filtration pieces are
horizontal degree one in the bottom vertical row,
and horizontal degree zero of the next row, with the
sole higher differential \(d_2\) from the latter to
horizontal degree two of the bottom row.
For eligible initial profile, the bottom horizontal
\(H^1\) is exactly \(H^1(\Sym_T,\Sp^t_{\mathbb F_p})\).
Here is a chain-level justification, rather than a
comparison of ranks. In the monic critical resolution
the degree-one generators are single roots. A longer
normal word's cocycle value is determined by first root
followed by suffix maps. For a two-root path ending in
residue one in every row, distinct roots have independent
incidence vectors (a two-edge forest) over \(\mathbb F_p\);
both counts must be multiples of \(p\).
For a repeated root whose two counts are nonmultiples
but sum to a multiple of \(p\), the first prefix is
ineligible and its divided power coefficient vanishes
by Lucas. For two whole-cycle moves, the rewrites in
Section~\ref{sec:fixeddegree} reduce precisely to the
quotient root rewrites: Lucas on repeated roots, and
in the interacting rewrite the terms with parameter
not divisible by \(p\) have absent first prefix.
Thus the actual degree-one scalar complex is the
ordinary quotient horizontal invariant complex.
Young stabilizers have zero \(H^1\) on trivial odd-field
coefficients, so its horizontal \(H^1\) is exactly
the stated ordinary field group. No higher differential
hits or leaves this bottom piece. In the upper row (28)
identifies the first kernel with invariants of
\(\Sp^t_{\mathbb F_p}\otimes
(\mathbb F_p^T/\mathbb F_p\one)\): row invariants
of the quotient are precisely row constants modulo
constants, since the same Young \(H^1\) vanishes.
The modular upper kernel uses \(\mathbb F_p^T\) before
quotient. These identifications are only required in
the indicated horizontal degrees.

\subsection{Invalid initial profile}

Any first root reaching an allowable target is killed
in a degree-one cocycle unless it moves exactly one
label. If its count \(r>1\) is not divisible by \(p\),
split off 1 first when \(r\bmod p\ne1\), otherwise
split off \(r-1\) first. The first prefix is invalid,
and the composite binomial coefficient \(r\) is a unit.
Thus only the one-label repair, from the later residue
two to the earlier residue zero, can survive. All
other residues must already be one, and its quotient
\(t\) is a partition by the original row ordering.

Any whole-cycle root of the repaired quotient with
nonzero scalar kills the repair variable. On the same
root, combine the two counts; the full root has
already been killed. On noninteracting distinct
roots or the same donor, reverse their order:
the first prefix is invalid and the composite table
is identical. In the interacting case, a whole-cycle
move \(ph\) out of the recipient, preceded by the
repair, rewrites into the two normal words with
counts \(ph,1\) or \(ph-1,1\), according as the just
arrived singleton is not moved again or moved again;
both first prefixes remain invalid. Likewise for a
whole-cycle move into the repair donor, reverse the
path and rewrite: the alternative exchanged
singleton word has invalid first prefix. These are
the two possible interactions in the exact root rewrite.
Hence the repaired quotient must be James by Lucas.
If the exceptional rows are nonadjacent, move the
singleton through an intervening row; the interacting
rewrite consists of a word starting at an invalid
prefix and the direct one-label repair, with unit
coefficient. The cocycle relation kills the latter.
Conversely an adjacent repair with James quotient
gives a literal cocycle assigning one to that root
and zero to all other tables. Every strict suffix
map out of the repaired profile vanishes (first
root either invalid or a James whole-cycle move).
A composite of two strict upward assignments cannot
move just one label between adjacent rows, so no
composition term contributes. Initial bottom row
is zero, thus no boundary. This proves the claimed
invalid case whenever there is no additional higher
vertical layer.

\subsection{Ghost paths and the possible extra upper line}

For eligible initial \(t\), consider an upper
vector \(\ell\) in the first kernel (28).
When a later row has \(t_i\ge2\), the move of one
cycle retaining its donor gives
\(t_a(\ell_a-\ell_i)=0\). The same constraint for
\(t_i=1\) follows from the actual two-step ghost path
moving one label then \(p-1\) labels from that donor
to \(a\). The direct arrow has coefficient \(p\)
and the first prefix is invalid, so every bottom
horizontal boundary vanishes on this path.

Explicitly, restrict to the cycle product at its fixed
terminal tabloid, and use the cyclic positive Moore
cochain pair in degrees \(p-2,p-1\). On a regular
orbit, the differentials are \(g-1,N\), \(N=\sum g^i\).
A homotopy on the fixed-to-free norm map is
\[
 H(x)=-\sum_{i=0}^{p-1} i g^i,\qquad H(y)=1 .
\]
Indeed \((g-1)H(x)=N-p\) and \(NH(y)=N\).
Augmentation of \(H(x)\) is zero mod \(p\);
augmentation of \(H(y)\) is one. Extend on regular
orbits by splitting the augmentation kernel and
norm line, or tensor with identity on the other
cyclic factors. The resulting high projection is
interior contraction \(\iota_k\) at the split cycle.
Every intermediate ancestor of a fixed target in
this path has a proper cycle stabilizer, since
\(p-1\) labels cannot be an invariant subset of whole
cycles and one singleton. Changing primitives by
cochains closed there contributes proper-stabilizer
transfer in positive degree, hence zero. Other
source orbit contributions to the high pair vanish:
a missing regular factor can contribute only its
degree-zero invariant norm, and augmentation of an
uncanceled norm is divisible by \(p\). Thus the
actual ghost evaluation in the bottom target sector,
modulo \(p\), is the sum over possible returned cycles
\(k\) of \(\iota_k(v\wedge w_k)=w_k-\ell_i v\).
The first sum is the actual upper root transfer,
constant modulo the diagonal since \(\ell\) is in
the kernel. Its recipient value is
\(t_a\ell_a+\ell_i\), so the boundary-insensitive
ghost value is \(t_a(\ell_a-\ell_i)v\), as asserted.

It follows for every pair \(a<i\) with different
coordinates that \(p\mid t_a\). The \(h=1\) map in
(28) then has \(B=C=1\); its recipient is \(\ell_i\)
and all other surviving rows must have that value.
Therefore a nonconstant vector modulo constants can
only be the first-row indicator \(w=(1,0,\ldots,0)\).
For \(r\ge3\), an exceptional later coordinate
would give a contradiction on applying the same
argument to the earlier unequal pair and a third
row. For two rows the normalization is automatic.
Writing \(H=p^{v_p(t_1)}\), the coefficient \(B-C=
\binom{t_1+h-1}{h}\) first becomes a unit at \(h=H\).
Thus the upper line can survive only if
\(t_2<H\), the tail is James, \(p\mid t_1\)
(the strict candidate), or in the two-row equality
case \(t_2=H\). In the strict candidate the first
row indicator is an actual modular upper kernel
vector before quotient; in equality it is not,
as seen by the full-donor \(h=H\) map. All other
upper candidates are killed by roots or ghosts.

\subsection{Strict case: an actual class and no extension}

Remove \(p\) labels from the first row of \(\nu\).
The smaller partition has maximal tail \(p(T-1)\);
its quotient \((t_1-1,t_2,\ldots)\) is James by
the strict inequalities. The onset theorem and
coefficient Bockstein give a nonzero modular
class of degree \((T-1)(p-2)\), detected by the
product of its cycles. External product with the
modular sign class of \(\Sym_p\) in degree \(p-1\),
followed by Shapiro, gives a class in degree \(d+1\)
with induced coefficient. Map this coefficient to
the new signed Specht by appending the extra
\(p\)-set to the first row. The actual tabloid map
preserves the adjacent James kernels: no upward
transfer has first row as donor. Thus it is a
genuine map of modular Spechts, followed by sign.
On the fixed target the extra set must be a whole
cycle in the first row. Proper stabilizer terms
transfer to zero. The high modular projection
is the sum of the upper basis vectors on all
first-row cycles (one equal nonzero unit each),
not their scalar count. It is the nonzero strict
candidate \(w\). Hence the modular class survives.
The first integral onset of the original profile
is zero (the first quotient pair is non-James).
UCT identifies the modular group of degree \(d+1\)
with the order-\(p\) subgroup in degree \(d+2\).
Its rank is at least \(h(t)+1\), while the integral
filtration has order at most \(p^{h(t)+1}\).
This proves equality and elementary exponent,
not just existence of a second filtration piece.

\subsection{Equality case: a wreath-equivariant transgression}

Let \(t=(A,B)\), \(B=p^v,\ v=v_p(A)\ge1\).
All first-kernel upper classes are multiples of
\(\ell=(1,0)\) modulo constants. The bottom
\(h(t)=1\): quotient same-root relations connect
all counts \(1,\ldots,B-1\) to \(B-1\) by unit
binomials; the count \(B\) is independent because
both coefficients on a proper split of \(B\)
vanish. The initial scalar image removes one line.
We must kill the upper line, since absence of a
modular lift alone would allow an order-\(p^2\)
extension.

Use the actual group \(W=\Sym_p\wr\Sym_T\) on
whole blocks and fix the designated singleton
labels. Project paths to first-two-row moves and
fix all trailing singleton contents; these are
strict maps because every face of a retained path
also has those properties. Keep both distributions
of the two active singletons. At each profile
the split-block assignment span and unsplit span
are \(W\)-invariant separately (not asserted
horizontally invariant). A split block has
stabilizer \(\Sym_s\times\Sym_{p-s}\) with
\(0<s<p\), of \(p\)-unit order and nontrivial sign.
Thus its base \(\Sym_p^T\)-cohomology, and then its
wreath cohomology, are acyclic. Use the actual
semidirect-product free double resolution, tensor
identical base bar resolutions with the top
bar resolution; block permutations act with
Koszul signs and the regular leading coordinates
give a free \(W\)-resolution. Restriction to the
base is top degree zero. Identical factor splitting
maps commute with top block permutations on
the high Moore sector. On the initial unsplit
span the upper class is detected at the base:
the only other possible LHS term,
\(H^1(\Sym_T,H^{d+1}(\Sym_p^T,-))\), vanishes
by permutation Shapiro on block assignments.
Thus the actual upper restriction has a top-invariant
representative \(u_{\sigma}v\wedge w\) on the unsplit
assignments with active singleton distribution \(\sigma\),
where \(w\) is the first-row block indicator. For each of
the two possible distributions the common scalar
\(u_\sigma\in R^\times\) is determined modulo \(p\) by
the elementary-cycle detector of the originating class;
choose an integral unit lift separately for each distribution.
The representative is zero on split orbits. No equality
between the units for the two distributions is needed.
This is necessary to control the fixed intermediate
primitive, not an arbitrary choice on the elementary
abelian restriction.

Take \(h=p^{v-1}\), \(k=B-h\); path counts \(ph,pk\).
On unsplit intermediate assignments with the same
singleton distribution \(\sigma\), its first image
is \(u_\sigma D_h v\wedge w_{\rm mid}\), where
\(D_h=\binom{A+h-1}{h}\). Indeed each unsplit antecedent
of a whole-block move has the same singleton distribution
and the whole-cycle count is (28) before reduction. The valuation of \(D_h\)
is exactly one, since \(D_h=(A/h)\binom{A+h-1}{h-1}\)
and the second factor is a unit. The explicit
top-invariant primitive is
\(u_\sigma(D_h/p)w_{\rm mid}\), with the very same unit
on this distribution.
For split intermediate modules choose a base
primitive and extend it through top degrees,
solving each obstruction by the base acyclicity
(including \(H^0=0\)); thus an actual wreath
primitive exists. Evaluate the suffix on a fixed
terminal tabloid \(y\) with all \(T\) blocks in row one
and prescribed singleton distribution \(\sigma_y\).
Upward moves cannot exchange the two singleton labels:
both initial and terminal eligible assignments have exactly
one in each active row. Consequently only the initial
and unsplit intermediate distribution \(\sigma_y\)
can reach \(y\); the unit on the other distribution
cannot enter this evaluation or cancel it.
Unsplit contributions give
\[
 u_{\sigma_y}(D_h/p)\binom{A+B-1}{k}\,v\ne0\bmod p.
\]
Here the binomial is a unit by Lucas, since \(A+B-1\)
has its lowest \(v\) digits all \(p-1\) and \(0<k<B\).
At least two blocks must split in a split path:
one partial block alone cannot give a moved count
divisible by \(p\), and the singleton distribution
cannot change then return by upward moves.
On restriction to the elementary cycle product,
apply the cyclic norm homotopy on one such split
factor. Every remaining split factor supplies an
augmented norm \(p\), killing its high contribution.
Changes from the chosen wreath primitive differ
by local closed cochains, whose proper-stabilizer
transfer is zero. Top-degree corrections vanish
upon restriction to the base. The direct composite
primitive has coefficient \(\binom{pB}{ph}\equiv0\).
Finally, every horizontal bottom boundary on this
path vanishes: the suffix coefficient on a fixed
target is \(\binom{A+B}{k}\equiv0\), and the
composition coefficient is the same zero divided
power. Wrong singleton distribution cannot reach
this target. Hence the displayed nonzero evaluation
is a genuine nonzero \(d_2\) on the upper line.
The equality case therefore has precisely \(C_p\),
not \(C_{p^2}\).

\subsection{The extra triadic layer}

At \(p=3\) the same vertical calculation and all
preceding root/ghost arguments apply to \(U=T\).
There is just one possible extra term on the
diagonal, initial \(U=T+1\) bottom cohomology,
requiring precisely three positive residue-zero
rows and every other residue one. No single root
can repair three rows; the bottom horizontal
\(H^1\) is therefore zero by normal-word first-root
determination. For eligible \(U=T\) profiles no
single root reaches \(U=T+1\) allowable rows
(a nonmultiple of 3 creates residue two).
Every upward contingency factors chronologically into
root maps. Thus additional terminal terms with \(U=T+1\)
impose no further first-kernel conditions once all first
root maps vanish. In modular total degree \(T+1\), the
extra bottom vertical row \(U=T+1\) could contribute only
at the initial horizontal position zero, which is absent
for an eligible initial \(U=T\) profile. Accordingly the
modular block-addition and order argument above is
unchanged. It remains only to kill the additional
initial line by \(d_2\).

Take the three exceptional rows \(a<b<c\), of sizes
\(3A,3B,3C\), and the two orders of the path moving
one label \(c\to a\) and one \(c\to b\).
The paths have the same composite table with
coefficient one. In the final profile choose
\(T\) triples and three designated active singleton
labels; restrict to \(K=\Sym_3^T\times L\), with
\(L=\Sym_3\) on the triple of singleton labels.
Retain only paths whose arrows are the moves
\(c\to a\) or \(c\to b\), including monotone tables
using either or both of these roots. This path projection
is strict: each face obtained by composing adjacent arrows
or deleting the last arrow is again retained. In each
permutation term fix the contents of all other rows
to the prescribed union of whole blocks and fixed singleton
labels. This is \(K\)-equivariant, and retained arrows
preserve those row contents. No projection by the placement
of the three active singleton labels is made at intermediate
stages. At the target retain the regular
\(L\)-orbit giving one singleton to each active row,
with all \(T\) blocks whole in their prescribed
rows. This target projection is equivariant; do
not assume it commutes with earlier transfers.
Its ancestors are explicit: if a moved-back
label belongs to a block, that block splits \(2+1\)
and its sign stabilizer is acyclic. The only other
initial ancestor regroups the three singleton labels
in \(c\), with whole blocks. Every intermediary
ancestor is acyclic, either by such a split or
the nontrivial sign of an \(L\)-stabilizer \(\Sym_2\).
The assignment modules decompose as direct sums over
\(K\)-orbits. Choose a representative of the restricted
source cocycle equal to zero on every acyclic ancestor
orbit, and arbitrary representatives on nonancestor orbits:
acyclicity permits subtracting a coboundary independently
on each direct summand. No nonancestor can contribute
along either of the two indicated paths, since any
antecedent of an intermediate ancestor is itself an
ancestor. Every intermediate ancestor is acyclic, so
the first images there admit integral primitives, with
any two choices differing by a vertical coboundary.
These coboundaries remain coboundaries at the target
under the actual suffix incidence maps.
Restriction of the originating bottom class to the
unique nonacyclic initial ancestor is nonzero
by the product-of-cycles detector for \(T+1\)
cycles.

Here is the integral primitive on the last triple.
Write \(L=\langle u,s\rangle\) with \(u\) translation
on \(\mathbb F_3\), \(s\) negation. On its sign line
take \(x(u^i s^j)=i\), \(y=\delta x/3\).
The mod-3 cocycle \(x\) is nonzero on the 3-cycle,
so \(y\) is the bottom sign generator.
The intermediate permutation module records the
chosen singleton label \(l\), twisted by sign.
Writing \(q_l=-l\) as integer lifts, one has
\(\delta q\equiv x\one\bmod3\) (check translation
and reflection, which generate \(L\)).
For the coefficient map \(f\) sending the sign
line to the all-ones vector define
\[
 H(x)=q,\qquad H(y)=(fx-\delta q)/3.
\]
This gives \(\delta H(x)+3H(y)=fx,\ \delta H(y)=fy\).
Tensor with the other \(T\) identical Moore pairs.
In normalized high degree the source bottom
cocycle is \(v_T\otimes x\ \pm x_T\otimes y\),
where \(x_T\) is the all-lower tensor.
The two ordered paths have the same composite
primitive; it cancels in their signed difference.
In \(L\)-degree zero that difference is
\[
 \text{unit}\cdot v_T\otimes(q_{l_a}-q_{l_b})
 \pmod3 .
\]
The second source term with \(y\) has positive
\(L\)-degree after the homotopy and does not
affect this projection. The difference \(l_b-l_a\)
is a nonzero invariant in the sign-twisted regular
orbit mod 3. Its lift in the invariant line is a
unit reduction (the orbit is free), and \(v_T\)
generates bottom Moore cohomology, so this is a
nonzero integral torsion class detected by reduction.
All other initial ancestor contributions were set to
zero in the chosen actual representative. The intermediate
ancestor summands are acyclic, so closed changes of
primitives contribute vertical boundaries and do not alter
the detected target cohomology class.
Every bottom horizontal boundary has zero
difference on these paths: the first-prefix vertical
terms are acyclic on all their ancestors of this
target orbit and the composite faces agree exactly.
This proves the actual \(d_2\) is nonzero, eliminating
the extra triadic line.

The other arguments carry over with \(p=3\):
the split stabilizers are \(p\)-unit with nontrivial
sign, the cyclic lower degree \(p-2\) is positive,
and the ghost count \(p-1\) cannot be a singleton.
In the strict modular construction no extra initial
\(U=T+1\) term exists for an eligible profile.
Thus the same elementary-rank argument applies.
Combining the eligible, invalid and triadic cases
proves Theorem~\ref{thm:next}. The quotient input
\(h(t)\) is an ordinary field Specht group, computable
by Theorem~\ref{thm:fixeddegree} or the known odd-field
classification; it is not claimed to be a new digit
formula. No extension of this next-degree statement
to \(b<pT\) or arbitrary subsequent degrees follows.

\section{Actual integral extensions between Specht lattices}\label{sec:ext}
The cohomology above is cohomology with a single coefficient
lattice. We now address the different problem of extensions of
two ordinary Specht lattices, in arbitrary positive degree.
Put \(R=\mathbb Z_{(p)}\), \(G=\Sym_n\),
and abbreviate \(S_\lambda=\Sp^\lambda_R\).
Throughout this section, \(\operatorname{Ext}\) means actual
\(\operatorname{Ext}_{RG}\), not an associated graded group.
Since \(S_\lambda\) is \(R\)-free,
\[
 \operatorname{Ext}^j(S_\lambda,S_\mu)
 =H^j(G,\Hom_R(S_\lambda,S_\mu)).
\]
Write \(a_p(t)=\lfloor\log_p t\rfloor\) for \(t\ge1\)
and \(a_p(0)=0\). Distinct blocks give zero extensions;
in a block of weight zero all positive extensions vanish.
For a common positive weight \(w\), put \(q=pw\) and
\(r=a_p(q)=1+\lfloor\log_p w\rfloor\).
The block defect group \(D\) is a Sylow \(p\)-subgroup
of the symmetric group on \(q\) letters. We use the
classical defect and relative projectivity theorems
\cite{JamesKerber,Benson}.

\subsection{The permutation exponent and defect restriction}
\begin{lemma}\label{lem:extperm}
For \(j>0\), \(H^j(\Sym_t,R)\) and
\(H^j(\Sym_t,R_\epsilon)\) are annihilated
by \(p^{a_p(t)}\), where \(R_\epsilon\) is the
sign lattice. The same bound holds on a product of symmetric
groups of sizes at most \(t\), with any factorwise sign.
It also kills extensions between signed Young permutation
lattices on \(t\) letters and their \(R\)-local direct summands.
\end{lemma}
\begin{proof}
A Sylow subgroup on \(p^a\) letters is
\(P_a=P_{a-1}^{\,p}\rtimes C_p\).
For \(a=1\) transfer to the identity gives the claim.
For larger \(a\), integral K\"unneth (split as \(R\)-modules)
on the base product gives the \(p^{a-1}\) annihilator
in positive degree. At odd \(p\) sign is trivial on a
\(p\)-group; at two its restriction on the base is the
tensor product of the signs on the factors. One can use
homological K\"unneth including degree-zero coinvariants,
then the \(R\)-dual universal coefficient sequence;
positive cohomology is torsion and is identified with
\(\operatorname{Ext}^1_R\) of the preceding homology.
The sign coinvariants in degree zero are either \(R\)
or \(R/2\), so the same induction applies.
Transfer from the base has index \(p\), proving the claim.
The base-\(p\) expansion of \(t\) gives a Sylow subgroup
as a product of these groups; restriction is injective
at \(p\). This proves the product assertion as well.

For two signed Young lattices the coefficient
\(\Hom_R(-,-)\) has a signed orbit basis: each pair of
color words has stabilizer the product of symmetric groups
on the intersection cells, with factorwise sign.
Shapiro and the preceding calculation apply to every orbit.
Direct summands retain the annihilator.
\end{proof}
The scalar bound for trivial coefficients is sharp. If \(p^a\le
t<p^{a+1}\) and \(a>0\), restrict the natural permutation
representation to a cycle of length \(p^a\).
Its nonzero weights modulo \(p\) are the
\(\varphi(p^a)\) units. Thus its Chern class
\(c_{\varphi(p^a)}\) restricts to a unit times the corresponding
power of the cyclic generator in \(H^2(C_{p^a},R)\).
Every positive power has order \(p^a\).
This is a classical transfer and Chern-class argument, not
a claim of novelty about the exponent of symmetric-group
cohomology.

For later use the permutation bound can be applied on \(q=pw\)
rather than \(n\). Let \(J=\Sym_q\) contain \(D\).
Relative projectivity (if necessary after faithfully flat base change
 to a complete splitting DVR) gives
\(u\in\operatorname{End}_{RD}(S_\lambda)\) with
\(\operatorname{Tr}_D^G u=1\). Setting
\(v=\operatorname{Tr}_D^J u\) gives
\(\operatorname{Tr}_J^G v=1\).
Hence restriction on extensions is split injective by
corestriction composed with the appropriate coefficient
map \(v\). In particular no division by the index of
\(J\) is needed. A signed Young permutation lattice
restricted to \(J\) is a sum of signed Young lattices:
fix the letters outside \(J\) and partition the remaining
letters by their colors. This proves that any scalar
splitting of the two arguments through signed Young
permutation lattices with respective scalars \(p^b,p^c\)
gives the annihilator
\begin{equation}\label{eq:extscalar}
                        p^{r+b+c}.
\end{equation}
Indeed, composing the induced maps on the two arguments
multiplies the actual extension class by \(p^{b+c}\).
On \(J\) the intervening group is killed by \(p^r\),
and split injectivity returns the assertion to \(G\).
The defect order \(p^{w+v_p(w!)}\) is also always an
annihilator, by the same restriction argument on \(D\).

\subsection{Exact standard lattice and hook extensions}
\begin{theorem}\label{thm:extstandard}
Let \(n\ge2\), \(V=S_{(n-1,1)}\), and \(j>0\). Then,
as \(R\)-modules,
\[
 \operatorname{Ext}^j(V,V)\cong
 \begin{cases}
 H^j(\Sym_n,R),&p\nmid n-1,\\
 H^j(\Sym_{n-2},R),&p\mid n-1.
 \end{cases}
\]
Take \(\Sym_0\) to be trivial. If \(w>0\) is the
weight of \(V\), the maximum exponent over all positive
degrees is exactly \(p^r\).
The same assertions hold for the conjugate shape.
\end{theorem}
\begin{proof}
Let \(M=R^n\), with sum map to \(R\).
For \(p\nmid n\), \(M=R\oplus V\) orthogonally.
The two double cosets of \(\Sym_{n-1}\) in \(\Sym_n\)
give, by Mackey, corestriction followed by restriction
on the smaller group's trivial cohomology equal to
\(1+\operatorname{cor}_{\Sym_{n-2}}\operatorname{res}_{\Sym_{n-2}}
=n\). The other composite is also \(n\).
Thus the constant inclusion into \(M\), under Shapiro,
induces an isomorphism in cohomology and \(H^j(G,V)=0\).
The same holds for \(V^*\). The ordered-pair orbit decomposition
of \(\operatorname{End}M\), followed by cancellation of
finite \(R\)-modules in
\[
 \operatorname{End}M=R\oplus V\oplus V^*\oplus\operatorname{End}V,
\]
gives the second formula whenever \(p\nmid n\).

For the first formula no splitting of \(M\) is necessary.
Identify \(V^*=M/R\one\) and use the exact sequence
\(0\to\operatorname{End}V\to M\otimes V^*\to V^*\to0\).
The middle lattice has the permuted basis
\(e_i\otimes[e_j]\) with \(i\ne j\): for fixed \(i\)
the displayed \(n-1\) classes are an integral basis.
The last map sends this basis element to \([e_j]\).
It factors through the permutation map sending each ordered
pair to \(e_j\). Therefore the inverse image of the constant
line is \(\operatorname{End}V\) and gives an exact sequence
\[
 0\longrightarrow
 \Ind_{\Sym_{n-1}}^{\Sym_n}V_{n-1}
 \longrightarrow \operatorname{End}V\longrightarrow R
 \longrightarrow0.
\]
If \(p\nmid n-1\) it splits by the sum of all ordered
pairs divided by \(n-1\).
The induced term has vanishing positive cohomology by
the preceding \(p\)-unit calculation on \(n-1\) letters.
For \(n=2\), \(V_1=0\) gives the same conclusion.

The two-bead abacus \((n,1)\) compresses to core size
\(p+1\) if \(n\equiv1\bmod p\) and \(n\bmod p\) otherwise.
Consequently the symmetric-group size in the asserted
formula has largest \(p\)-power at most its size equal to
\(p^r\) when the weight is positive. Lemma~\ref{lem:extperm}
and the scalar Chern powers prove the exact exponent.
Integral conjugate-duality
\(S_{\lambda'}\simeq S_\lambda^*\otimes\epsilon\)
identifies the endomorphism coefficients.
\end{proof}

Put \(H_k=\bigwedge^k V=S_{(n-k,1^k)}\).
If \(p\nmid n\), \(B_i=\bigwedge^iM=H_i\oplus H_{i-1}\),
with \(H_{-1}=0\). These are actual split identities;
each \(B_i\) is a signed Young lattice. For a finite
\(p\)-primary module \(A\), let \(m_b(A)\) be the number
of elementary divisors \(p^b\), for \(b\ge1\).
The identities imply the exact formula
\begin{align*}
 m_b(\operatorname{Ext}^j(H_k,H_l))
 &=\sum_{i=0}^k\sum_{h=0}^l(-1)^{k-i+l-h}\\
 &\quad\cdot
 \sum_{s=\max(0,i+h-n)}^{\min(i,h)}
 m_b\bigl(H^j(G_s,R_{1,\epsilon,\epsilon,1})\bigr),
\end{align*}
where \(G_s=\Sym_s\times\Sym_{i-s}\times
\Sym_{h-s}\times\Sym_{n-i-h+s}\).
This comes from cancellation in split sums, followed by
Shapiro on the ordered pairs of oriented subsets, not
an Euler characteristic of an extension spectral sequence.
In particular the bound \(p^r\) holds for every same-block pair.

For all \(p\), restricting to a point stabilizer gives
\(V|_{\Sym_{n-1}}\) the permuted basis \(e_i-e_n\).
Consequently for any \(k,l\) the largest possible cell size
in the ordered-subset intersections is
\[
 m=\min\{\max(k,n-1-k),\max(l,n-1-l)\}.
\]
Transfer of index \(n\) gives the all-degree bound
\(p^{a_p(m)+v_p(n)}\). A hook core has size at most \(2p-1\)
by removal of horizontal and vertical \(p\)-strips.
Thus at common weight \(w\) this exponent valuation
is at most \(2(1+a_p(w+1))\).
If \(p\mid n\), the proof of Theorem~\ref{thm:extstandard}
also shows that \(\operatorname{End}V\) is an actual
summand of an ordinary Young permutation sum: the smaller
standard module splits off the smaller point permutation
module. Tensor powers of these sums are Young permutation
sums by the cell intersection construction.
For \(k<p\) the exterior antisymmetrizer on \(V^{\otimes k}\)
is an integral idempotent over \(R\), since \(k!\) is a unit.
The endomorphism coefficient of \(H_k\) therefore splits
off a Young permutation sum. Defect restriction and
duality give the sharper self-pair bound \(p^r\) whenever
\(\min(k,n-1-k)<p\), without claiming it for every
exterior degree or for arbitrary cross-pairs at \(p\mid n\).

\subsection{Scalar splittings for general shapes}
For a partition \(\lambda=(\lambda_1,\ldots,\lambda_d)\)
define
\[
 b_p(\lambda)=
 \sum_{i<j}\max_{0\le h\le\lambda_j}
 v_p\binom{\lambda_i-\lambda_j+j-i+h}{h}.
\]
The following bound holds even when the shape is not a
permutation summand.
\begin{theorem}\label{thm:extshape}
Every pair in a common positive-weight block has all its
positive extensions annihilated by
\[
 p^{r+\min(b_p(\lambda),b_p(\lambda'))
       +\min(b_p(\mu),b_p(\mu'))}.
\]
In particular, for both row-or-column counts at most \(d\)
the valuation of the exponent is at most
\[
 (1+d(d-1))\bigl(1+a_p(w+d(d+1)/2-1)\bigr).
\]
\end{theorem}
\begin{proof}
Use the tensor word model of \(M^\lambda\) with the
\(\mathfrak{gl}_d\) action changing one letter.
Its divided powers \(E_{ij}^{(h)}\) are integral:
they sum over \(h\)-subsets of eligible letters.
On the dominant weight \(\lambda\), the rational
extremal projector \cite{Tolstoy} is the normal-ordered
product of the root factors
\[
 \sum_{h=0}^{\lambda_j}
 \frac{(-1)^h E_{ji}^{(h)}E_{ij}^{(h)}}
 {\binom{\lambda_i-\lambda_j+j-i+h}{h}} .
\]
Each factor preserves the weight space; the product
is finite there. The shift \(j-i\) is the half-sum
of positive roots paired with the root.
The denominators are positive, so no pole occurs.
The extremal projector identity annihilates all positive
simple raising operators and fixes their joint kernel
(the latter also follows by applying each factor to a
highest vector). The rational kernel is \(S_\lambda\)
by the James kernel theorem. The integral Specht has
primitive inclusion in its tabloid lattice, by the
unitriangular leading tabloids of standard polytabloids.
Thus the denominator-cleared projector
\(p^{b_p(\lambda)}P\) has image in the actual \(S_\lambda\),
and its composite with inclusion is multiplication by
that scalar. Integral conjugate-duality gives the
alternative \(b_p(\lambda')\), with a signed Young lattice.
Equation~\eqref{eq:extscalar} proves the assertion.

Every binomial top here is at most \(n\), since
\(\lambda_i+j-i\le n\); the carry formula bounds its
valuation by \(a_p(n)\).
For a shape with \(d\) rows the \(d\)-bead core obtained
by compression has size at most
\((p-1)d(d+1)/2\): with \(c_j\) beads on runner \(j\),
its compressed bead sum is
\(\sum_j(jc_j+pc_j(c_j-1)/2)\), from which one
subtracts \(d(d-1)/2\). The same holds for \(d\) columns
by transpose. Thus
\(n<p(w+d(d+1)/2)\), giving the stated weight bound.
\end{proof}
\subsection{Mixed scalar splittings and bounded Durfee rank}
The row bound need not be applied to a long thin tail.
Let \(d(\lambda)=\max\{i:\lambda_i\ge i\}\).
Choose integers \(m,s\) with \(m\ge1\), \(m\ne s\),
\(\lambda_m>0\), and \(\lambda_{m+1}\le s\le\lambda_m\).
Write \(A=(\lambda_1,\ldots,\lambda_m)\),
\(\tau=(\lambda_{m+1},\ldots)\), and \(B=\tau'\), padded by zeros.
In terms of ordinary hook lengths \(h_\lambda(i,a)\), put
\[
 c_p(\lambda;m,s)=b_p(A)+b_p(\tau')+
 \sum_{\substack{i\le m,\ a\le s\\B_a>0}}v_p(h_\lambda(i,a)).
\]
Let \(c_p(\lambda)\) be the minimum over these costs,
their conjugate-shape counterparts and the two ordinary
costs in Theorem~\ref{thm:extshape}.

\begin{theorem}\label{thm:extdurfee}
The all-degree annihilator improves to
\(p^{r+c_p(\lambda)+c_p(\mu)}\).
If both Durfee ranks are at most \(d\), its valuation is at most
\[
 \left(1+2\binom{2d+1}{2}\right)
 \left(1+a_p(w+d(d+1)-1)\right).
\]
\end{theorem}
\begin{proof}
We give the mixed projector argument over \(\mathbb Q\)
first, so no characteristic-two superalgebra identity
is being imported into an integral lattice.
The signed word weight space of type \((A|B)\) is
\[
 Y=\Ind_{\Sym_{|A|}\times\Sym_{|\tau|}}^G
       \bigl(M^A\boxtimes(M^{\tau'})^*\otimes\epsilon_\tau\bigr),
\]
where the sign is on the tail factor.
The rational Schur--Sergeev decomposition
\cite{BereleRegev,Molev} identifies the joint highest
weight space at this dominant hook weight with one copy
of the ordinary \(S_\lambda\). In the
\(\mathfrak{gl}(m|s)\) extremal projector
\cite{Tolstoy}, put the two even root families first
and the odd roots afterwards in the order \(i\) increasing,
\(a\) decreasing. This is a normal order: an intermediate
root obtained as a sum of an even and an odd root lies
between its summands; the odd roots have no mutual root sums.
The even parts are the ordinary projectors on \(A,B\).
The odd factors have the form
\[
  1-\frac{F_{ai}E_{ia}}{A_i+B_a+m-i-a+1}.
\]
The denominator is the hook length in row \(i\), column \(a\),
since that column extends through all \(m\) upper rows and
has \(B_a\) further boxes. It is positive and at most \(n\).
When \(B_a=0\) the raising operator is zero on this weight
and the factor is the identity. Both even and odd factors
preserve the weight and are finite there. For the even roots in the second parity, the invariant
form has root square length \(-2\); the lowering normalization
and denominator signs cancel, giving the ordinary even factor.
The odd raising and lowering maps are signed one-letter moves
on the graded tensor word basis (their signs are determined
by the preceding odd letters), so are integral.
The even roots have integral divided powers as above.
The super half-sum shift at an odd root is
\(m-i-a+1\), as used in the formula. Thus the rational
projector factors as \(P=P_AP_B Q\), with \(Q\)
the ordered odd factors.

To identify the required integral maps, set
\(W=\Ind(S^A\boxtimes S^\tau)\subset M^\lambda\).
The ordinary Specht \(S_\lambda\) is contained in \(W\):
in the tabloid model every adjacent raising map within
the two sectors annihilates it, and those sector kernels
are precisely the two Specht lattices by the James
kernel theorem and integral saturation.
Use the ordinary scalar splits of the preceding theorem
on the upper shape and the conjugate of the tail,
dualizing the latter and twisting by sign.
They give maps \(i:W\to Y\) and \(u:Y\to W\)
with \(ui=p^{b_p(A)+b_p(\tau')}1\) and
\(uP_AP_B=u\) over \(\mathbb Q\)
(the ordinary rational projectors are orthogonal).
The map \(i\) is injective over \(\mathbb Q\).
The \(S_\lambda\)-isotypic component of \(Y_\mathbb Q\)
is exactly one copy: Schur--Sergeev identifies its
multiplicity with the one-dimensional highest weight
space of the covariant factor of highest weight
\((A|B)\). Thus \(i(S_\lambda)\) is precisely the
rational highest space, without any integral highest
weight identification.
The rational image of \(uP\) is consequently in the
unique ordinary \(S_\lambda\) inside \(W_\mathbb Q\).
Moreover \(uP=uQ\).
Multiplying \(Q\) by the product of the \(p\)-parts of
the charged hook denominators clears all its denominators
over \(R\). Since the ordinary \(S_\lambda\) is saturated
in \(M^\lambda\), the resulting map has image in the
actual integral \(S_\lambda\). Its composite on \(i(S_\lambda)\)
is the scalar \(p^{c_p(\lambda;m,s)}\).
This avoids any assumption that an integral super highest
weight lattice equals an ordinary Specht lattice.
Equation~\eqref{eq:extscalar} now applies.

For a Durfee rank \(d\), take \(m=d,s=d-1\) if
\(\lambda_{d+1}<d\), and \(m=d+1,s=d\) otherwise.
Then \(m+s\le2d+1\); the cost is at most
\(\binom{2d+1}{2}a_p(n)\).
If the core has Durfee rank \(e\le d\), its nonnegative
infinite beta numbers (Frobenius arms) are compressed
on each runner, so their sum is at most
\((p-1)e+pe(e-1)/2\).
The same bound for the legs follows by conjugation.
Summing arms, legs and diagonal boxes gives
\[
 |\kappa|\le pe(e+1)-e\le pd(d+1)-d .
\]
This yields \(n<p(w+d(d+1))\) and the displayed
weight estimate. Empty tails are covered by the
ordinary argument.
\end{proof}

\subsection{Large degrees: a uniform sharp exponent}
The shape-specific bounds apply to every positive degree.
There is a different bound for all shapes when the
cohomological degree is sufficiently large, and this
bound has the smaller exponent \(p^r\).

\begin{theorem}\label{thm:exttail}
For every prime \(p\) and positive integral weight \(w\)
there is an effectively computable integer \(T(p,w)\)
such that for all partitions in all blocks of weight \(w\),
\[
 p^{1+\lfloor\log_p w\rfloor}
 \operatorname{Ext}^j(S_\lambda,S_\mu)=0
 \qquad(j>T(p,w)).
\]
The bound is sharp across these blocks in arbitrarily
large degrees. At fixed \(p,w\), the exact worst
annihilator over all shapes and all positive degrees
is computable by a terminating algorithm.
We do not claim that it always equals this eventual bound.
\end{theorem}

\begin{proof}
Consider \(D\subset\Sym_q\subset U(q)\) and the fibration
\[
 U(q)/D\longrightarrow BD\longrightarrow BU(q).
\]
For a finite-rank \(R\)-free \(D\)-lattice \(L\) or
a finite coefficient module, the Serre spectral sequence
with local coefficients has
\(E_2=R[c_1,\ldots,c_q]\otimes_R H^*(U(q)/D,L)\)
(with the coefficient ring reduced for finite coefficients).
The base is simply connected and has free even-dimensional
cellular chains. The fiber is compact of dimension \(q^2\)
and finite CW type. All pages are modules over the Chern
polynomial ring; differentials are linear over it.
The ring is Noetherian and the rows are bounded, so the
terminal page is finitely generated. Homogeneous generators
lift to generators of the actual total cohomology by
the Serre filtration, starting in each degree with the
lowest filtration and inducting through the finitely many
remaining steps. This is the standard Venkov--Evens finite-generation
argument for finite-group cohomology \cite{Evens}, here with the
specific natural permutation Chern classes.
Every positive Chern class on \(D\) is killed by \(p^r\):
use restriction to its Sylow wreath structure exactly
as in Lemma~\ref{lem:extperm}. Thus every homogeneous
cohomology class above the degrees of the finite
generating set is a sum of multiples by positive
Chern monomials, and is killed by \(p^r\).
Apply this to \(L=\Hom_R(S_\lambda,S_\mu)|_D\)
and the split restriction to \(D\).
This already proves the assertion with a threshold
depending on the particular pair.

For uniformity and effectivity, use strict-gap Scopes
equivalences for blocks of symmetric groups
\cite{Scopes,Eisele}. On the abacus, whenever the
difference between adjacent runner bead counts is greater
than \(w\), swap the runners, lowering the core.
Here is the integral Specht compatibility in this strict
case. On the adjacent runners let the adjusted charges be
\(C,C+k\), \(k>w\). If at level \(z\) a left bead faced a
right gap, the quotient weight would be at least
\[
 \max(0,z-C+1)+\max(0,C+k-z)\ge k+1>w,
\]
an impossibility. Thus the \(k\) right-only beads are
exactly the removable corners of that residue. Swapping
the runners lowers the ground size by \(k\) and preserves
the weight. At the wrap edge the usual vacuum-bead shift
gives the same inequality. The strict-gap integral
Scopes functor over a complete splitting DVR is the
block-projected restriction to
\(\Sym_{n-k}\times\Sym_k\) followed by trivial
\(\Sym_k\)-coinvariants \cite[Theorem 2.147]{Eisele}.
Integral restriction admits a Specht filtration
\cite[Theorem 1.1.4]{Kochhar}, with factors
\(S_\nu\boxtimes S_{\lambda/\nu}\) over all
subpartitions \(\nu\) of size \(n-k\).
Because each removed rim \(p\)-hook removes one box of
each residue, the target block demands that the \(k\)
removed boxes all have the specified residue. These
boxes form a rook strip: two removed boxes in one row
or column would include adjacent unequal residues.
They are therefore precisely the \(k\) available
removable corners. Only this filtration factor survives
block projection. Its skew Specht is the regular
\(\Sym_k\)-lattice (both row and column stabilizers
are trivial), with trivial coinvariants one free copy
of the ground ring even when \(k!\) is not a unit.
Thus the equivalence takes the actual ordinary Specht
to the actual ordinary target Specht; no exactness of
coinvariants on an unrestricted filtration is assumed.
The Morita equivalence preserves actual extensions.
Faithfully flat completion and splitting extension
commute with the finite free bar complexes in each
degree and detect the primary invariant factors.
Iterating leaves charges with bounded differences.
For example the conservative bound
\[
 R_0=(p-1)w+1,\qquad
 K=pw+\left\lfloor
       \frac{p^2R_0^2+p(p-1)R_0}{2}\right\rfloor
\]
on the terminal degree suffices. Indeed write the zero-sum charges as \(c_i\). All forward
cyclic increases are at most \(w\), except the wrap
increase which is at most \(w+1\). A cyclic path
from a minimal charge to a maximal charge has at most
\(p-1\) edges, so their range is at most \(R_0\).
The formula \(|\kappa|=(p/2)\sum_i c_i^2+\sum_i i c_i\)
and \(|c_i|\le R_0\) give the bound. Equivalently one can use the finite
list of terminal Scopes cores in the fixed-weight
Scopes reduction, without a numerical bound.
In either case there are finitely many pairs to consider.

Here are explicit algorithmic details that do not require
computing the actual Serre differentials. Fix
\(e=w+v_p(w!)\) and \(a=e+1\).
The coefficient sequence for multiplication by \(p^a\)
injects \(H^j(D,L)\) into \(H^j(D,L/p^aL)\) for \(j>0\),
because \(p^e\) kills the first group.
For the finite set of reduced pairs, ranks of \(L\) are
bounded by \((K!)^2\) if the displayed terminal bound is used;
otherwise use the maximum rank in the finite list.
A finite triangulation of \(U(q)/D\) is effective:
the quotient is a compact semialgebraic set presented
by invariant orbit-polynomial coefficients
\(\prod_{g\in D}(t+\langle Xg,z\rangle)\), whose
unique factorization separates orbits. Effective semialgebraic
triangulation \cite{BPR} gives a cell bound; finite coefficients
then give a finite bound on the possible \(R/p^a\)-modules
in each fiber row. Enumerate these row module lists.
Over \((R/p^a)[c_1,\ldots,c_q]\) enumerate each possible
homogeneous page differential, using finite homogeneous
generators and the finite graded pieces available as their
targets. Retain maps respecting relations and squaring to
zero. Effective polynomial-module syzygies give the finite
presentations of the kernels and homologies on successive
pages \cite{EderHofmann}. There are finitely many choices and at most
\(q^2+2\) pages. The maximum generator total degree among
all terminal presentations is an effective uniform \(T\);
every actual spectral sequence is represented among the
choices. Generator lifting gives the required bound with
finite coefficients, and the injection above gives it
with integral coefficients. This algorithm is a
termination assertion, not a practical complexity estimate.

For the exact worst exponent, compute the finitely
many extensions on the reduced pairs in degrees
\(1,\ldots,T\), for example with integral bar matrices
and Smith form. Take the maximum of their valuation
exponents and \(r\), with zero counted as valuation zero.
The upper bound follows from the preceding proof.
For the lower bound \(r\), the trivial Specht on \(pw\)
letters has weight \(w\); Lemma~\ref{lem:extperm} and
its Chern powers achieve \(p^r\) in arbitrarily high degrees.
\end{proof}

\begin{remark}
The high-degree qualification is essential to this
argument. For an arbitrary lattice it cannot simply
be dropped: if \(D=C_p^2\) and \(I\) its augmentation
lattice, the exact sequence \(0\to I\to R[D]\to R\to0\)
gives \(H^1(D,I)=R/p^2\) whereas the positive scalar
cohomology of \(D\) is killed by \(p\). The endomorphism
lattice of \(R\oplus I\) includes \(I\) as a direct summand.
This is not a counterexample for any ordinary Specht lattice.
\end{remark}

\subsection{Actual self-extension lower bounds}
Positive weight always implies a genuine nonzero
self-extension in infinitely many degrees.
Indeed the hook-length dimension formula makes
\(S_\lambda/pS_\lambda\) nonprojective at \(p\) since
its dimension has smaller \(p\)-valuation than \(|G|\).
It remains nonprojective on \(D\) by relative projectivity.
The modular endomorphism coefficient is nonprojective:
if it were projective then its tensor product with the
module would be projective, but the latter contains
the module as a retract by coevaluation and evaluation
(the zigzag identity, not a division by its dimension).
Over the local selfinjective group algebra of \(D\), a
minimal free resolution of its dual has a nonzero free
term in every degree (otherwise selfinjectivity would
make the module projective). Applying the trivial
module gives zero differentials in this minimal resolution,
so duality gives nonzero cohomology in every degree.
The Chern finite-generation argument just proved shows
that the modular self-extension algebra cannot have
all scalar Chern images nilpotent. One \(c_i\),
\(1\le i\le q-1\), therefore has every power nonzero
(the permutation representation has a trivial line).
The same integral scalar powers on \(G\) restrict and
reduce to these powers. Hence actual integral
self-extensions are nonzero in all positive multiples
of some \(2i\). This only proves order at least \(p\).

Here is a quantitative refinement using character values.
Let \(g\) have order \(p^a\), with \(t\) cycles of that
length in its permutation action. The class \(c_{t\varphi(p^a)}\)
restricts to a unit times the corresponding cyclic
generator power. For any lattice \(X\) with character
\(\chi\), the scalar identity class in positive even
cyclic cohomology with coefficients \(\operatorname{End}X\)
is the class of \(1\) in
\[
 (\operatorname{End}X)^{\langle g\rangle}/
 N_{\langle g\rangle}(\operatorname{End}X).
\]
If \(p^b1=N_{\langle g\rangle}F\), taking the trace
after multiplication by \(g^u\) gives
\[
 p^b\chi(g^u)=p^a\operatorname{tr}(g^uF).
\]
Consequently each positive scalar Chern power has
order at least
\(p^{\max(0,a-\min_u v_p(\chi(g^u)))}\).
This estimate can be stronger than the dimension
trace alone (the case \(u=0\)).

For example, for every prime \(p\) and \(a\ge3\), take
\(n=p^{a+1}\), \(\lambda=(n-p,p)\). Removing the bottom
row as a rim \(p\)-hook and then the top row gives
weight \(p^a\) and empty core.
Use a permutation \(g\) with one \(p^a\)-cycle, \(p\)
cycles of length \(p\), and the rest cycles of length
\(p^2\). The character is the difference of the
numbers of fixed \(p\)- and \((p-1)\)-subsets, so
\(\chi^\lambda(g)=p\). The dimension
\(\binom np-\binom n{p-1}\) has valuation \(a\):
\(\binom np=(n/p)\binom{n-1}{p-1}\) with unit second
factor, while \(\binom n{p-1}\) has valuation \(a+1\)
by the corresponding identity and Lucas' theorem.
Thus there are actual classes of order at least
\(p^{a-1}\) in every positive multiple of
\(2\varphi(p^a)\), while the dimension certificate
alone gives only \(p\). For \(p=2,a=3\) this is
the shape \((14,2)\) of dimension \(104\), with
cycle type \((8,4,2,2)\), character value \(2\),
and lower bound \(4\).
The lower estimate is not asserted to give the exact
order of the classes. The general low-degree sharp
annihilator for arbitrary growing-Durfee Specht
pairs remains open in this work.

\section{Reproducibility and attribution}\label{sec:repro}

Version 3 adds five standalone exact control scripts in
\texttt{reproduction-v3}, with recorded replay outputs.
These test permutation-exponent arithmetic, root projectors,
signed mixed word actions, abacus/core reductions, coefficient
complexes and the standard-lattice ordered-pair model.
They are finite structural controls, not end-to-end proofs
of the full extension theorems or an implementation of
the general effective cutoff.

The proof is by exact integral and group-cohomological arguments.
The six standalone JavaScript controls and their recorded JSON outputs
are preserved in the published V1 reproduction archive
(Node.js 18 or later), DOI \href{https://doi.org/10.5281/zenodo.25867198}{10.5281/zenodo.25867198}. They are additional finite checks, not substitutes
for the proofs.
They use exact integer or residue arithmetic. The following
table summarizes their scope; the archived output files give
the exact values and parameters. Each checker can be run with
\texttt{node <filename>}, without external dependencies.
\begin{center}\small
\begin{tabular}{p{.39\textwidth}p{.51\textwidth}}
\hline
Checker & Example of recorded exact controls\\ \hline
\nolinkurl{hook-scalar-controls.js} &
198 explicit odd-modulus constructions, 1,400,520
singleton equations and 54,984 first-row equations.\\
\nolinkurl{full-hook-cohomology-controls.js} &
45 nontrivial hooks through \(n=10\), 37,721
Coxeter relation rows and 65,385 boundary target tests.\\
\nolinkurl{weber-prime-power-controls.js} &
Actual joint coefficient witnesses in four first-shape fixtures
and four second-shape prime-power lifts; the latter includes
\(p=5,N=25\), mod \(25\) and \(125\), with 98,280
target equations in each. 8,736 exact binomial valuations.\\
\nolinkurl{weber-branching-}\newline\nolinkurl{speciality-controls.js} &
Actual induced-kernel cohomology through \(n=9\),
136 corrected cocycle tests and 10,136 cyclic-pair identities.\\
\nolinkurl{weber-point-stabilizer-}\newline\nolinkurl{bieberbach-controls.js}&
22 fixed-label fibers, 18,256 path shapes,
8,597,028 unsigned induced-edge cocycle equations and
22,499 involution evaluations.\\
\nolinkurl{compressed-bieberbach-}\newline\nolinkurl{dimension-controls.js}&
773,166 cycle-count coverage checks, 5,016 literal
hook-formula checks, 598 dimension comparisons and
44 lower-subsequence inclusions.\\ \hline
\end{tabular}
\end{center}

For example, the compressed construction has rank \(4\) when
\(n=3\). For \(n=20\), the former one-path-per-count recipe
has 16 distinct Spechts and rank \(166{,}331{,}624\);
the compressed recipe uses 8 and rank \(2{,}152{,}967\).
For \(n=50\) its number of Specht choices drops from 52 to 19.
These are ranks of specified realizations, not known optimal
dimensions. The prime-power checker implements the proof of
Proposition~\ref{prop:forget} by successive harmonic cube
expansion. Its first-shape checks reconstruct a genuine vector
using the ordered tabloid reconstruction from adjacent scalar data:
at a first adjacent column inversion, include--exclude over
the preceding upper-row prefix to express the coefficient
as the prescribed transfer constants minus the earlier
row-shuffles. Standard tabloid coefficients are set to zero.
Every actual transfer equation is then recomputed from the
output vector. For these checks the scalar data's existence
is proved above; the finite reconstruction is an independent
certificate in the tested shapes.

The literature scope is as follows. The James kernel-intersection
theorem, the Bier unimodular basis and binary polytabloid cubes
are classical. Hemmer's field criterion and the general
odd-characteristic dimension classification of Donkin--Geranios
are explicitly used as prior results. Weber's 2011 dissertation
proves the two-singleton 2009 conjecture, as noted; our exterior
proof gives an alternative explanation and the actual connecting
maps. Weber's proved odd-prime path roots, cyclic-order
propagation and principal-block diagrams are integral inputs to
the crystallographic construction. The new proofs given here
address the exact all-power exponent formulas, the invariant
lift obstruction, the missing branching map, and their
consequences as stated. We have checked the numbered historical
statements against the original sources; this is not a
claim that no later proof exists or a claim of historical priority.
The minimal dimension problem for general flat-manifold holonomy
is a different question \cite{SzczProblems}. This revision establishes the stronger pure-Specht condition
5.2.3 for symmetric groups. It does not establish the general
finite-group Szczepa\'nski conjecture, a classification of all
\(2\)-special Specht lattices, a general efficient cyclic
restriction algorithm, the optimal dimension of a realization,
or a general all-degree closed partition formula. The exact
odd next-degree classification is restricted to the maximal
tail. The companion \texttt{REPRODUCIBILITY.md} gives immutable
research checkpoints for the newly integrated proofs, finite
controls and recorded outputs. These finite checks corroborate,
but do not replace, the mathematical arguments.

\subsection*{Disclosure}
The research and manuscript were developed with substantial
AI assistance, including mathematical exploration, writing,
computational control implementations and adversarial checking.
The statements are supported by the mathematical proofs and
cited prior theorems, with finite exact controls provided
for reproducibility. No independent human peer review or
formal proof-assistant verification is represented.
Weber's earlier 2009 Conjecture 6.2 was proved in his 2011 dissertation (Lemma 2.5.11, p.~69); it is not claimed as a new resolution here. The literature statements identify exact historical formulations
and dependencies; current-open status and priority are not claimed.


\begin{thebibliography}{99}

\bibitem{Bier}
T. Bier, Remarks on recent formulas of Wilson and Frankl,
\emph{European J. Combin.} \textbf{14} (1993).

\bibitem{Charlap}
L. S. Charlap, \emph{Bieberbach Groups and Flat Manifolds},
Springer, 1986.

\bibitem{DG}
S. Donkin and H. Geranios,
First degree cohomology of Specht modules and extensions of
symmetric powers,
\emph{Adv. Math.} \textbf{345} (2019), 618--701.
\href{https://doi.org/10.1016/j.aim.2019.01.022}{doi:10.1016/j.aim.2019.01.022}.
Numbering agrees with the accepted manuscript (printed pp.~86--87 (PDF pp.~88--89) for Theorem 12.30),
\href{https://eprints.whiterose.ac.uk/id/eprint/141247/1/First_degree_cohomology_of_Spechts_and_extensions_of_symmetric_powers.pdf}{full text},
and \href{https://arxiv.org/abs/1704.02417}{arXiv:1704.02417}.

\bibitem{Ducey}
J. E. Ducey, L. Engelthaler, J. Gathje, B. Jones, I. Pfaff, and J. Plute,
Integer diagonal forms for subset intersection relations,
\emph{Algebr. Comb.} \textbf{8} (2025), no. 1.
\href{https://doi.org/10.5802/alco.406}{doi:10.5802/alco.406}.
See Theorem 1.3 and the attribution to Bier.

\bibitem{Hemmer}
D. J. Hemmer,
A combinatorial approach to Specht module cohomology,
\href{https://arxiv.org/abs/0910.5229}{arXiv:0910.5229} (2009);
published 2012.

\bibitem{HissSzcz}
G. Hiss and A. Szczepański,
Holonomy groups of Bieberbach groups with finite outer automorphism
groups, \emph{Arch. Math.} \textbf{65} (1995), 8--14.

\bibitem{James}
G. D. James, \emph{The Representation Theory of the Symmetric Groups},
Lecture Notes in Mathematics, vol. 682, Springer, 1978.

\bibitem{Jolliffe}
L. Jolliffe, A combinatorial approach to first degree cohomology of
Specht modules, \href{https://arxiv.org/abs/2010.09796}{arXiv:2010.09796}.

\bibitem{SzczHol}
A. Szczepański, Holonomy groups of crystallographic groups with
finite outer automorphism groups,
\href{https://www.mat.ug.edu.pl/~aszczepa/holo2.pdf}{author text},
Conjecture and Theorem 1.

\bibitem{SzczOut}
A. Szczepański, Outer automorphism groups of Bieberbach groups,
\emph{Bull. Belg. Math. Soc. Simon Stevin} \textbf{3} (1996),
585--593.

\bibitem{SzczProblems}
A. Szczepański, Problems on Bieberbach groups and flat manifolds,
\href{https://arxiv.org/abs/math/0507355}{arXiv:math/0507355}.

\bibitem{Weber09}
C. Weber, Low-degree cohomology of integral Specht modules,
\emph{Exp. Math.} \textbf{18} (2009), 85--95.
\href{https://arxiv.org/abs/0905.4209}{arXiv:0905.4209}.

\bibitem{WeberThesis}
C. Weber, \emph{Über Struktur und Kohomologie von Moduln
symmetrischer Gruppen}, dissertation, RWTH Aachen, 2011.
\href{https://publications.rwth-aachen.de/record/64276/files/3764.pdf}{Full text}.
Cited numbering is that of this dissertation.


\bibitem{DayNakamura}
M. B. Day and T. Nakamura, Quotients of the braid group that are
extensions of the symmetric group, \emph{J. Pure Appl. Algebra}
\textbf{229} (2025), 108138.
\href{https://arxiv.org/abs/2401.00349}{arXiv:2401.00349}.

\bibitem{BH}
R. Boltje and R. Hartmann, Permutation resolutions for Specht
modules, \emph{J. Algebr. Comb.} \textbf{34} (2011), 141--162.
\href{https://doi.org/10.1007/s10801-010-0265-1}{DOI}.

\bibitem{SY}
A. P. Santana and I. Yudin, Characteristic-free resolutions of
Weyl and Specht modules, \emph{Adv. Math.} \textbf{229} (2012),
2578--2601; \href{https://arxiv.org/abs/1104.1959}{arXiv:1104.1959}.

\bibitem{Nakaoka}
M. Nakaoka, Decomposition theorem for homology groups of symmetric
groups, \emph{Ann. Math.} \textbf{71} (1960), 16--42.
\href{https://doi.org/10.2307/1969878}{DOI}.

\bibitem{RWW}
O. Randal-Williams and N. Wahl, Homological stability for
automorphism groups, \emph{Adv. Math.} \textbf{318} (2017),
534--626; \href{https://arxiv.org/abs/1409.3541}{arXiv:1409.3541}.

\bibitem{DotyGiaquinto}
S. Doty and A. Giaquinto, Presenting Schur algebras,
\emph{Int. Math. Res. Not.} (2002), 1907--1944.
\href{https://arxiv.org/abs/math/0108046}{arXiv:math/0108046}.

\bibitem{Dold}
A. Dold, Decomposition theorems for \(S(n)\)-complexes,
\emph{Ann. Math.} \textbf{75} (1962), 8--16.

\bibitem{JeddiV1}
S. Jeddi, Prime-power Specht cohomology and multiplicity-free
Bieberbach realizations of symmetric groups, first version,
January 1, 2027.
\href{https://doi.org/10.5281/zenodo.25867198}{doi:10.5281/zenodo.25867198}.


\bibitem{JamesKerber} G. James and A. Kerber, \emph{The Representation Theory of the Symmetric Group}, Addison--Wesley, 1981.
\bibitem{Benson} D. J. Benson, \emph{Representations and Cohomology I}, Cambridge University Press, 1991.
\bibitem{Tolstoy} V. N. Tolstoy, Extremal projectors for contragredient Lie (super)symmetries (short review), \href{https://arxiv.org/abs/1010.4054}{arXiv:1010.4054}, Section 3.
\bibitem{BereleRegev} A. Berele and A. Regev, Hook Young diagrams with applications to combinatorics and to representations of Lie superalgebras, \emph{Adv. Math.} \textbf{64} (1987), 118--175.
\bibitem{Molev} A. Molev, Representations of the super Yangians of types A and C, \href{https://arxiv.org/abs/2110.12784}{arXiv:2110.12784}, Appendix A.2.
\bibitem{Scopes} J. Scopes, Cartan matrices and Morita equivalence for blocks of the symmetric groups, \emph{J. Algebra} \textbf{142} (1991), 441--455.
\bibitem{Eisele} F. Eisele, \emph{Group Rings over the p-Adic Integers}, dissertation, RWTH Aachen, Remark 2.139 and Theorem 2.147. \href{https://www.math.rwth-aachen.de/~Gabriele.Nebe/diss/eisele.pdf}{Full text}.
\bibitem{Kochhar} J. Kochhar, \emph{Representation Theory of the Symmetric Group}, dissertation, Royal Holloway, 2019, Theorem 1.1.4; \href{https://pure.royalholloway.ac.uk/ws/portalfiles/portal/34695685/2019kochharjphd.pdf}{full text}.
\bibitem{Evens} L. Evens, The cohomology ring of a finite group, \emph{Trans. Amer. Math. Soc.} \textbf{101} (1961), 224--239.
\bibitem{BPR} S. Basu, R. Pollack and M.-F. Roy, \emph{Algorithms in Real Algebraic Geometry}, Springer, 2006.
\bibitem{EderHofmann} C. Eder and T. Hofmann, Efficient Gr\"obner bases computation over principal ideal rings, \emph{J. Symbolic Comput.} \textbf{103} (2021), 1--13.
\bibitem{JeddiV2} S. Jeddi, Prime-power Specht cohomology and multiplicity-free Bieberbach realizations of symmetric groups, version 2, January 1, 2027, \href{https://doi.org/10.5281/zenodo.25877721}{doi:10.5281/zenodo.25877721}.
\end{thebibliography}
\end{document}